\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The poles of the resolvent of the Feigenbaum linearization}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\KK}{\mathcal K}
\newcommand{\DD}{\mathcal D}
\newcommand{\EE}{\mathcal E}
\newcommand{\JJ}{\mathcal J}

\newcommand{\Ex}{\mathbb E}

\title[The poles of the resolvent of the Feigenbaum linearization]{The poles of the resolvent of the\\ Feigenbaum linearization}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 20, 2026}

\begin{document}
\begin{abstract}
Let \(T\) be the derivative of the period-doubling renormalization
operator at the quadratic Feigenbaum fixed point. It acts on even
functions, with the spatial scale held fixed.
Let \(R(z)=[(I-zT)^{-1}1](1)\), the generating function of the numbers
\(d_m=(T^m1)(1)\). We determine every pole of \(R\). All poles are
simple. They are the reciprocals of the expanding eigenvalue \(\delta\),
of the coordinate eigenvalues \(Q^j\) with \(Q=q^2\) and \(j\ge0\),
and of one negative eigenvalue \(\lambda_{2l}\) for each \(l\ge1\).
Every nonzero eigenvalue of \(T\) is real, algebraically simple and
visible in \(R\). The eigenvalue \(\lambda_m\) lies within a relative
distance \(.005\) of \(q^{m-1}\) for \(6\le m\le15\), and within \(.031\,(.823)^{m-16}\)
for \(m\ge16\). The amplitudes \(\mathbf a_m=\lim_{z\to1/\lambda_m}(1-\lambda_mz)R(z)\)
have the sign of \((-1)^m\) for every \(m\ge2\), and they
are asymptotic to an explicit constant times \(q^{m-1}m^{-3/2}\).
We give certified intervals for the negative eigenvalues
\(\lambda_2,\lambda_4,\lambda_6\) and compare them with the corresponding
entries in Varin's numerical table.
Christiansen, Cvitanovi\'c and Rugh predicted the geometric tail and tabulated
the leading negative modes numerically in 1990, so what is proved here is the
certified localization, the count and the visibility in \(R\).
Parts of the proof are computer assisted.
The census persists at real critical orders \(d\) near \(2\). For the
period-doubling fixed point of order \(d\), every nonzero eigenvalue of the
corresponding operator is real, algebraically simple and visible in the
resolvent function \(R_d\). The amplitudes decay like
\(q_d^{m-1}m^{-(2-1/d)}\), and at a rational order \(d=A/B\) the powers
\(q_d^{tj}\), with \(t=\operatorname{lcm}(2,A)\), are exact eigenvalues
(for an equivalent normalized derivative these coordinate eigenvalues are due
to Borzenkov; the new content is their realization at fixed scale, their indices and their visibility).
We also prove that the functions \(R(b_1z),\dots,R(b_nz)\) and all their
derivatives are algebraically independent over \(\mathbb{C}(z)\) for distinct
nonzero complex numbers \(b_i\). More generally, if \(w_1,\dots,w_n\) are
meromorphic functions on a connected Riemann surface, each with a pole there,
then the derivatives of order at most \(\ell\) of \(R\) at the \(s\) distinct
inputs have transcendence degree \(s(\ell+1)\) over the meromorphic functions on
the surface.
\end{abstract}
\maketitle

\section{Introduction}\label{se:intro}

Let \(g\) be the real analytic fixed point of period-doubling
renormalization with a quadratic critical point at zero. It satisfies
the equation of Cvitanovi\'c and Feigenbaum,
\begin{equation}\label{eq:feig}
       g(0)=1,\qquad -1<q=g(1)<0,\qquad
       g(g(qx))=qg(x).
\end{equation}
Write \(g(x)=f(x^2)\), \(Q=q^2\) and \(a=-q\).
The renormalization operator has one expanding direction at \(g\).
Its eigenvalue \(\delta=4.669\ldots\) is Feigenbaum's constant.
The rest of the spectrum of its derivative is smaller than one, and
this spectrum governs how fast a general map approaches \(g\).
In this paper we study the part of the spectrum that a single
scalar function can see.

\subsection{The results}\label{su:results}

Hold the scale \(q\) fixed while differentiating the return map.
In the coordinate obtained by dividing a variation by \(f'\), the
derivative becomes the operator
\begin{equation}\label{eq:T}
  A(t)=Qt,\qquad S(t)=f(Qt)^2,\qquad
  (Tw)(t)=\frac{w(A(t))}{Q}+\frac{w(S(t))}{S'(t)}
\end{equation}
on functions of \(t=x^2\) near \([0,1]\).
Section~\ref{se:setting} gives the space.
Let
\begin{equation}\label{eq:R}
 R(z)=\big[(I-zT)^{-1}1\big](1)=\sum_{m\ge0}d_mz^m,
 \qquad d_m=(T^m1)(1).
\end{equation}
Thus \(R\) is the generating function of the numbers obtained by
applying \(T\) repeatedly to the constant function \(1\) and evaluating
at the endpoint \(t=1\). The coefficients \(d_m\) are real and
\(d_0=1\).
An eigenvalue \(\lambda\ne0\) of \(T\) is \emph{visible} if \(R\) has a
pole at \(1/\lambda\).

Put \(\beta=-h'(1)\), where \(h\) is the branch of \(f^{-1}\) with
\(h(1)=0\). Let \(W_*\) be the germ at zero of the solution of
\begin{equation}\label{eq:Wstar}
 W_*(y)=-\varrho(y)\bigl(Q+2u(y)W_*(u(y))\bigr),\qquad
 u=\sqrt h,\quad \varrho=1/h',
\end{equation}
as defined in Section~\ref{se:inverse}.

\begin{theorem}\label{th:census}
The function \(R\) is meromorphic in the plane and has only simple
poles. Its set of poles is exactly
\begin{equation}\label{eq:poles}
 \{1/\delta\}\ \cup\ \{Q^{-j}:\ j=0,1,2,\ldots\}\ \cup\
 \{\lambda_{2l}^{-1}:\ l=1,2,\ldots\},
\end{equation}
where \(\lambda_2,\lambda_4,\ldots\) are the negative eigenvalues of
\(T\), ordered by decreasing modulus.
More precisely, the following hold.
\begin{enumerate}
\item[(a)] Every nonzero eigenvalue of \(T\) is real, algebraically simple
and visible. The nonzero spectrum of \(T\) is
\(\{\delta\}\cup\{Q^j:j\ge0\}\cup\{\lambda_{2l}:l\ge1\}\).
\item[(b)] The eigenvalues \(\lambda_2\) and \(\lambda_4\)
lie in the intervals of Table~\ref{ta:varin}. There are exactly ten
eigenvalues of modulus above \(1.6a^9\) and eleven above \((5/8)a^9\).
The extra one is \(\lambda_{10}\).
\item[(c)] For every integer \(m\ge6\), the closed annulus
\((5/8)a^{m-1}\le|\lambda|\le(8/5)a^{m-1}\) contains exactly one
eigenvalue \(\lambda_m\) of \(T\). It is real and
\[
 \bigl|\lambda_m/q^{m-1}-1\bigr|<
\begin{cases}.005&6\le m\le15,\\.0310\,(.823)^{m-16}&m\ge16.\end{cases}
\]
For odd \(m\) it equals \(Q^{(m-1)/2}\). For even \(m\) it is negative.
\item[(d)] For \(m\ge6\) let \(U_m\) be an eigenfunction of
\(\lambda_m\) in the inverse coordinate of Section~\ref{se:inverse},
normalized so that the coefficient of \(y^m\) is one. Then
\(U_m(y)=y^m+O(1.77^m\,.94^m)\) uniformly on \(|y|\le1.77\), with an
absolute implied constant. In the original variable the eigenfunction
is \(U_m(f(t))/f'(t)\).
\item[(e)] Let \(\mathbf a_m=\lim_{z\to1/\lambda_m}(1-\lambda_mz)R(z)\).
As \(m\to\infty\), for both parities of \(m\),
\[
 \mathbf a_m\ \sim\ \frac{2W_*(0)}{\sqrt{\pi\beta}}\;q^{m-1}\,m^{-3/2},
 \qquad -.10884<W_*(0)<-.10853 .
\]
For every \(m\ge2\) the amplitude \(\mathbf a_m\) has the sign of \((-1)^m\).
The amplitudes at \(1/\delta\) and at \(z=1\) are positive.
\end{enumerate}
\end{theorem}

The residue of \(R\) in the variable \(z\) at \(1/\lambda_m\) is
\(-\mathbf a_m/\lambda_m\).
The pole at \(z=1\) is the eigenvalue \(1\) that
comes from the freedom to rescale. We comment on it in
Section~\ref{se:setting}.

In Table~\ref{ta:varin} the index \(m\) is that of \(\lambda_m\) in
Theorem~\ref{th:census}, and the last column gives the label in Varin's table
\cite{Varin}. Varin computed the spectrum of the derivative numerically on bounded
analytic functions in an ellipse. His Table~1 lists the first eleven
eigenvalues. Apart from \(\delta_2=\delta\), he observes that the entries
\(\delta_6,\delta_8,\delta_{11}\) are not related to powers of
the scaling constant.
The first two certified centers differ from the corresponding displayed entries
by less than \(10^{-9}\). The third displayed entry lies in the certified
interval. The comparison is discussed in Section~\ref{su:varin}. The theorem also locates every eigenvalue after the eleventh.

\begin{table}[ht]
\centering
\caption{The negative eigenvalues of \(T\) that are not powers of \(q\)
and Varin's table \cite[Table~1]{Varin}. The first two intervals have the
stated center and radius. The third is the interval of
Proposition~\ref{pr:finite}. The last column gives Varin's displayed
approximations.}\label{ta:varin}
\small
\begin{tabular}{cccc}
\hline
\(m\) & enclosure of \(\lambda_m\) & radius & Varin's entry\\
\hline
2 & \(-0.123652712552687\) & \(10^{-12}\) & \(\delta_6=-0.123652712\)\\
4 & \(-0.0573070210666818\) & \(10^{-12}\) & \(\delta_8=-0.057307021\)\\
6 & \((-0.010222,\,-0.010139)\) & --- & \(\delta_{11}=-0.010145805\)\\
\hline
\end{tabular}
\end{table}

The pole set \eqref{eq:poles} has a simple structure.
There is one pole for each natural number \(m\ge1\)
near \(q^{1-m}\), apart from the expanding eigenvalue and the
eigenvalue \(1\). For odd \(m\) the pole is exactly \(Q^{-(m-1)/2}\).
For even \(m\) it is the reciprocal of the negative eigenvalue
\(\lambda_m\). The mechanism behind the even poles
is the subject of this paper.

The second result concerns arbitrary dilations of \(R\).
Put \(C(z)=(1-d_1z-1/R(z))/z^2\). Both \(R\) and \(C\) are regular at
zero, since \(d_0=1\).

\begin{theorem}\label{th:independence}
Let \(b_1,\ldots,b_n\) be distinct nonzero complex numbers.
For each \(i\) choose \(Y_i=R\) or \(Y_i=C\).
The functions \(Y_i(b_iz)\) and all their derivatives are
algebraically independent over \(\C(z)\).
Their jets through order \(\ell\) have transcendence degree \(n(\ell+1)\).
Taking both functions at every dilation gives the same transcendence degree.
\end{theorem}

There is no condition on the ratios of the \(b_i\).
For example \(R(z)\), \(R(-z)\) and \(C(Qz)\) are differentially
independent. Without the poles this could fail. The function
\(\sum_{j\ge0}Q^j/(1-Q^jz)\) has simple poles at every \(Q^{-j}\) and
satisfies a linear difference equation. Independence uses the finer
structure of \(R\) at its even poles.

The dilations \(b_iz\) all tend to infinity together with \(z\). The next
result allows arbitrary inputs, provided each has a pole. For a Riemann surface
\(\mathsf S\) write \(\mathrm{Mer}(\mathsf S)\) for its field of meromorphic
functions.

\begin{theorem}\label{th:inputs}
Let \(\mathsf S\) be a connected Riemann surface, and let \(w_1,\dots,w_n\) be
nonconstant meromorphic functions on \(\mathsf S\), each with at least one pole
in \(\mathsf S\). Let \(s\) be the number of distinct functions among them, and
\(r=\operatorname{trdeg}_\C\C(w_1,\dots,w_n)\). For each integer \(\ell\ge0\) take
germs at a point where all the inputs are finite and their evaluated jets through
order \(\ell\) are holomorphic. Then
\[
 \operatorname{trdeg}_{\mathrm{Mer}(\mathsf S)}\mathrm{Mer}(\mathsf S)
 \bigl(R^{(j)}(w_i):0\le j\le\ell,\ 1\le i\le n\bigr)=s(\ell+1),
\]
and the inputs together with these germs have transcendence degree
\(r+s(\ell+1)\) over \(\C\).
\end{theorem}

Here \(R^{(j)}\) is the \(j\)-th derivative of \(R\), evaluated at \(w_i\). The
poles of the inputs need not coincide. For example the jets of \(R(z)\),
\(R(-z)\) and \(R(z^2)\) are independent over \(\C(z)\), and so are those of
\(R(z)\), \(R(z+1)\) and \(R(z+1+z^{-8})\). Section~\ref{se:inputs} also proves
a local version at a pole, over the field of convergent Laurent series
(Proposition~\ref{pr:local}). For an irreducible algebraic curve in \(\C^n\), it
follows that the Zariski closure of its image under coordinatewise \(R\) on any
nonempty regular open piece has dimension equal to the number of distinct nonconstant coordinates
(Corollary~\ref{co:Rcurves}).

Theorems~\ref{th:independence} and~\ref{th:inputs} have a common shape. Ax's
theorem \cite{Ax} bounds from below the transcendence degree of the exponential
function at arbitrary inputs, and its analogues for other uniformizing functions
are called Ax--Schanuel theorems. For a nonexceptional polynomial, the author proved an inverse B\"ottcher-coordinate result for meromorphic inputs on a connected surface, with nonspecial outputs, a common point in the chart domain, and each input attaining modulus greater than one somewhere on the surface \cite[Theorem~1.1]{AxSchanuel}. In
Theorem~\ref{th:inputs} the inputs leave through a pole, where the poles of
\(R\) accumulate. The fixed dilations \(h(q^jz)\) were treated in \cite[Theorem~2]{Hyper}. The jets of \(h\) at the distinct nonconstant coordinates of an irreducible algebraic curve are treated in \cite[Theorem~8, Section~13]{Hyper}, at germs based where all coordinates are finite and in \(V\).
These results concern functions. They say nothing
about the arithmetic of \(\delta\) or of \(\alpha=1/q\).
The pole census of Theorem~\ref{th:census} and the amplitude asymptotics of
Theorem~\ref{th:census}\,(e) and Proposition~\ref{pr:amplitude} are used in
the author's paper on the Pad\'e table of functions with geometrically
receding poles \cite{PadeGeometric}, where \(R\) is the motivating example.

The last result extends Theorem~\ref{th:census} to real critical orders near
two. For real \(d>1\) consider even maps \(g_d(x)=f_d(|x|^d)\) normalized as in
\eqref{eq:feig}, with scale \(q_d=g_d(1)\in(-1,0)\). Put \(a_d=-q_d\),
\(Q_d=a_d^d\) and \(\sigma_d=2-1/d\). The operator \(T_d\) of
\eqref{o:eq:Td} is the derivative of the return at fixed scale, in the
coordinate in which a variation is divided by \(f_d'\). Written in the inverse
coordinate of Section~\ref{se:inverse}, it becomes an operator
\(\mathcal T_d\) on the disk algebra \(X_1\) of radius \(1.77\)
(Section~\ref{o:su:operator}). Let \(R_d(z)=\sum_{k\ge0}(T_d^k1)(1)\,z^k\), as
in \eqref{o:eq:RC}. Thus \(R_2=R\).

\begin{theorem}\label{th:orders}
There are open intervals \(J_0\subset J_1\) containing \(2\) with the
following properties. For each \(d\in J_1\) there is a fixed point \(g_d\) as
above, with \(g_2=g\), and \(f_d\to f\) uniformly near \([0,1]\) as \(d\to2\).
\begin{enumerate}
\item[(a)] For \(d\in J_1\) the function \(R_d\) is meromorphic in the plane.
For all large \(m\) the closed annulus
\((5/8)a_d^{m-1}\le|\lambda|\le(8/5)a_d^{m-1}\) contains exactly one eigenvalue
\(\lambda_m\) of \(\mathcal T_d\). It is real, \(|\lambda_m/q_d^{m-1}-1|\)
tends to zero geometrically, and \(1/\lambda_m\) is a simple pole of \(R_d\)
with amplitude
\[
 \mathbf a_{d,m}=C_{*,d}\,q_d^{m-1}m^{-\sigma_d}\bigl(1+O(m^{-1/d})\bigr),
 \qquad C_{*,d}\ne0 .
\]
The constant \(C_{*,d}\) is given in Lemma~\ref{o:le:slit}, and
\(C_{*,2}\) is the constant of Theorem~\ref{th:census}\,(e).
\item[(b)] For \(d\in J_0\) every nonzero eigenvalue of \(\mathcal T_d\) is
real, algebraically simple and visible. So \(R_d\) has only simple poles, and
they are exactly the reciprocals of the nonzero eigenvalues. For all large
\(m\), exactly \(m\) of them lie in the disk \(|z|<\tfrac56a_d^{1-m}\).
\item[(c)] Let \(d\in J_0\) be rational, \(d=A/B\) in lowest terms, and
\(t=\operatorname{lcm}(2,A)\). Then \(q_d^{tj}\) is an eigenvalue of
\(\mathcal T_d\) for every \(j\ge0\), with an explicit eigenfunction, and
\(q_d^{tj}=\lambda_{tj+1}\) for all large \(j\).
\end{enumerate}
\end{theorem}

The coordinate eigenvalues in part~(c) already occur for an equivalent
normalized derivative in Borzenkov \cite[Appendix~A.2, Corollary~4]{BorzenkovGauge2026},
and the geometric tail in part~(a) at \(d=2\) was predicted by Christiansen,
Cvitanovi\'c and Rugh \cite{CCR1990}. The new statements are the certified
localization, the indexing \(q_d^{tj}=\lambda_{tj+1}\) and the visibility in \(R_d\).

The fixed points come from Gorbovickis and Yampolsky \cite{GY} and from
Epstein \cite{Epstein}. At \(d=2\), part~(a) is Theorem~\ref{th:census}\,(c),(e)
for large \(m\), and part~(b) is Theorem~\ref{th:census}\,(a). The exponent
\(2-1/d\) in part~(a) determines \(d\). The intervals have no explicit
endpoints. Section~\ref{o:su:deficit} relates the number of poles of \(R_d\)
to the visibility of the spectrum on a larger interval, and
Remark~\ref{o:re:twomode} shows why a count of eigenvalues alone cannot settle
visibility.

\subsection{Earlier work}

Feigenbaum \cite{clFeigenbaum78,clFeigenbaum79} and
Coullet and Tresser \cite{clCoulletTresser} introduced renormalization
to explain the universal scaling at the accumulation of period doublings.
Feigenbaum credits Cvitanovi\'c for the functional equation
\eqref{eq:feig} \cite[p.~46]{clFeigenbaum78}.
Feigenbaum conjectured that the derivative of the renormalization
operator has a single eigenvalue outside the unit disk.
Collet, Eckmann and Lanford \cite{CEL} proved this for critical
exponents near one. Lanford \cite{clLanford} gave a computer-assisted
proof for the quadratic case in a normalized space. Epstein
\cite{clEpstein} gave an analytic construction.
Sullivan \cite[Theorem~2 and Corollary~1]{clSullivan} proved
convergence and uniqueness for the limiting map. McMullen
\cite[Theorems 7.16 and 9.21]{clMcMullen} proved rigidity and
exponential convergence in the stationary setting.
Lyubich \cite[Theorems 6.3 and 6.6]{clLyubich} established
hyperbolicity: modulo rescaling the derivative has one expanding
direction on quadratic-like germs.
Eckmann and Epstein \cite{EckmannEpstein} bounded \(\delta\) by means
of a cone of positive decreasing functions. Their coordinate is
the one in \eqref{eq:T}.
Epstein and Lascoux \cite{EpsteinLascoux} showed that the inverse of
the fixed point is a Herglotz function. Epstein later constructed
period-doubling fixed points at every real critical order \(d>1\), with an
inverse branch of the same anti-Herglotz type \cite{Epstein}. Levin and
\'Swi\k{a}tek studied the limit of infinite criticality \cite{LS}.
Gorbovickis and Yampolsky proved that renormalization is hyperbolic for
critical exponents in an open interval about each even integer, and that the
fixed point depends continuously on the exponent \cite{GY}. Buff \cite{Buff} described its
analytic continuation and the geometry of the maximal extension of the fixed
point.
Briggs \cite[Section~3 and Figure~1]{Briggs1994} numerically followed subleading modes of the fixed-scale derivative over noninteger critical orders. In a moving-scale normalization, Borzenkov \cite{BorzenkovHyperbolicity2026} reports computer-assisted existence and hyperbolicity on \([2,4]\). Theorem~\ref{th:orders} gives the nearby-order spectral census and scalar amplitude asymptotics.

Part of the spectrum is known in closed form.
Feigenbaum \cite[pp.~686--687]{clFeigenbaum79} noted that a change of
coordinate \(x\mapsto x+\epsilon x^m\) produces the infinitesimal
variations
\[
   g(x)^m-x^mg'(x).
\]
For \(m=2j+1\) such a variation is an eigenfunction of the derivative at
fixed scale, with eigenvalue \(q^{m-1}=Q^j\). For \(j=1\) the
eigenfunction is \(g^3-x^3g'\) and the eigenvalue is \(Q\).
The same coordinate changes appear in Varin \cite[Proposition~4]{Varin},
and Raju and Sethna \cite{RajuSethna} discuss their role.

Varin \cite{Varin} computed the spectrum numerically.
He found three eigenvalues in his first eleven that are not
related to powers of the scaling constant, and he observed that their
eigenfunctions are even. Thurlby \cite[Table~2.1]{Thurlby} also lists
the values \(-0.12365271\) and \(-0.05730702\) numerically.
His Table~2.2 gives \(-0.12365284\) and \(-0.05730720\) for the
exact derivative \(DR(g)\).
Christiansen, Cvitanovi\'c and Rugh computed the fixed-scale stability spectrum by cycle expansions and polynomial diagonalization \cite[eqs.~(4)--(8), Table~1]{CCR1990}. Their table includes the first three negative modes, and their piecewise-linear approximation predicts the geometric tail. Aurell \cite[Table~VI]{Aurell1990} tabulates the earlier Eckmann--Epstein numerical values for the first two negative modes. Theorem~\ref{th:census} gives certified localization and proves full visibility for the scalar resolvent \(R\).
We found no proof that these
eigenvalues exist, nor a rigorous description of the remaining ones.
Rigorous enclosures of the fixed point itself are due to Breden,
Gonzalez and Mireles James \cite{BGM}.
Burbanks, Osbaldestin and Thurlby \cite{BOT} enclose the fixed point,
the constants \(\delta\) and \(\alpha\), and the essential eigenvalues
and eigenfunctions of the derivative. Eaton \cite{EatonSpectrum}
reports a formal proof in Lean of existence and hyperbolicity in a
weighted Taylor space.

The scalar function \(R\) is built from one number per power of
\(T\), namely the value at \(1\) of \(T^m1\).
It sees exactly the eigenvalues along which the constant function has a
nonzero component, evaluated at \(1\).
Our companion \cite{Hyper} proves that \(f\) is hypertranscendental.
The present paper concerns the same operator and
proves the same kind of independence for the scalar function \(R\).
For powers of \(Q\), differential independence for \(f\) is proved in \cite[Theorem~2]{Hyper}. The same paper treats finite sets of distinct nonzero dilations of \(f\) and pairs of distinct nonzero dilations of its normalized variation \cite[Theorem~7]{Hyper}. Here Theorem~\ref{th:independence} proves the analogous independence for one choice of \(R\) or \(C\) at each of finitely many distinct nonzero dilations. Differential transcendence of dilates of other
functions was studied by Helminen \cite[Theorem~2]{Helminen}, for generic scale variation under a countable-carrier hypothesis, and, for
uniformizers, by Casale, Freitag and Nagloo \cite{CFN}.
Hypertranscendence results for conjugacies are due to Becker and
Bergweiler \cite{BeckerBergweiler}, and for solutions of linear
difference equations to Adamczewski, Dreyfus and Hardouin \cite{ADH}.

\subsection{What is needed beyond the existing method}

Two difficulties arise.
The first is that \(R\) sees an eigenvalue only if the constant
function has a nonzero component along it.
The coordinate eigenvalues have no reason to be visible, and
the eigenvalues that are not coordinate eigenvalues have no
closed form. For each of them the visibility is a nonvanishing
statement about a value of an eigenvector.
The second difficulty is that the eigenvalues \(q^{m-1}\) are
geometrically spaced and the operator \(T\) is not normal.
A perturbative argument locates the eigenvalue near \(q^{m-1}\)
only for \(m\) large. To finish the count one must make the argument
effective down to \(m=16\), treat the finitely many remaining modes, and
count what is left. For the remaining modes visibility is a sign, and it must
be read from a right and a left eigenvector at once.

For Theorem~\ref{th:inputs} the argument for Theorem~\ref{th:independence}
does not apply directly. It reads off a relation from singularities that all
inputs see at a common scale. Inputs with poles of different orders see the
singularities of \(R\) at different scales, and inputs with the same leading term
at a pole, such as \(z\) and \(z+1\), are not distinguished by any singularity.

For Theorem~\ref{th:orders} the finite certificates are not available, since
there is no enclosure of the fixed point of order \(d\). Perturbation from
\(d=2\) moves the poles of \(R_d\) continuously, but it does not keep them
visible, because a pole can split into two poles and a zero
(Remark~\ref{o:re:split}). A count of poles minus zeros does not see this.
One needs a count of the spectrum itself, with algebraic multiplicity, outside
every reciprocal circle at once.

\subsection{New ideas}

\begin{enumerate}
\item \emph{An inverse coordinate.} Pass to the variable \(y=f(t)\).
One of the two branches in \eqref{eq:T} becomes the dilation
\(y\mapsto qy\). The other becomes a composition with a square root
\(u=\sqrt h\). In this coordinate \(T=\DD(I+\KK)\) with \(\DD\)
diagonal on Taylor coefficients, with entries \(q^{j-1}\), and \(\KK\)
compact. The eigenvalue equation can be solved for all Taylor
coefficients except one. This leaves a scalar equation whose
solutions are the eigenvalues in a band around \(q^{m-1}\).
\item \emph{The slit gives the amplitude.} The operator \(\KK\) has a
square-root branch point at \(y=1\). The jump across the slit
contributes Taylor coefficients of order \(j^{-3/2}\). This produces the
factor \(m^{-3/2}\) in the amplitudes. The constant is \(W_*(0)\) times an
explicit factor, and the exponent is fixed by \(W_*(0)\ne0\).
\item \emph{A weighted contour estimate.} For \(m\ge16\) we estimate the
inverse of the elimination operator by a weighted integral over a
contour that includes the slit. The estimate is made before the solution
is extended from a local disk, which makes it possible to
control the solution on the whole contour at once. The leading term of the
scalar equation is then integrated with its sign on a deformed contour. This
gives the geometric rate \(.823^m\).
\item \emph{Opposite triangular sweeps and one count.} In the variable
\((\psi-t)/1.4\), centered at the zero of \(f\), the dilation branch of \(T\)
is upper triangular on Taylor coefficients and the other branch is lower
triangular. For \(2\le m\le15\) one sweep in each direction gives an
approximate inverse on the complement of the coordinate \(m\). A right and a
left eigenvector with that coordinate fixed then give the eigenvalue, its
simplicity, and the sign \((-1)^m\) of its amplitude, from one pair of
vectors. A winding-number argument on the circle \(|\lambda|=1.6a^{15}\)
shows that exactly sixteen eigenvalues lie outside this circle. Sixteen are
exhibited, so the finite list is complete, and every one of them is simple.
\item \emph{A paired forcing identity on the slit.} Two steps of the inverse
branch carry the whole slit into the local disk. Composing the equation for
\(W_*\) twice expresses its slit values through the local solution alone. The
sign of \(W_*\) on the slit, and in particular of \(W_*(0)\), then follows
from one polynomial comparison that uses all even coefficients together.
\item \emph{A real comparison at the eigenvalue \(1\).} For the eigenvalue
\(1\) the sign of the amplitude is opposite to the alternation of the other
modes. A Volterra equation for the second derivative, with a one-sided bound
for its positive operator, shows that the amplitude is positive.
\item \emph{Singularities along rays.} For Theorem~\ref{th:independence}
the Laplace-type integral that represents \(R\) near its poles has
singularities at the points \(m\log(1/a)+n\pi i\).
Their strengths distinguish arbitrary dilations, including derivatives.
\item \emph{Ordered blocks and translation at a pole.} For
Theorem~\ref{th:inputs}, inputs with poles of different orders sample the same
singularities at different scales. A relation is attacked in its first block of
pole order, the later blocks being regular at the relevant singularity. Inputs
with the same leading term at a pole differ by a multiplicative factor
\(\exp(\varkappa(\tau))\), where \(\tau\) is a local parameter and
\(\varkappa(0)=0\). Taylor translation in this
factor reduces them to derivatives at a common point, and Hermite interpolation
shows that no relation survives the translation.
\item \emph{Exterior multiplicity by finite sections with the full multiplier.}
For Theorem~\ref{th:orders}, restoring the middle row in the elimination
factors \(I-z\mathcal T_d\) into a diagonal operator, whose zeros are explicit,
and an operator homotopic to a constant. Finite sections then count the
spectrum with algebraic multiplicity outside each reciprocal circle: there are
exactly \(m\) eigenvalues of modulus above \(\tfrac65a_d^{m-1}\). At \(d=2\)
each of them is simple and visible. This saturation persists on one circle
for nearby \(d\), and the large-\(m\) analysis carries it to all larger
circles.
\end{enumerate}

\subsection{Computer assistance}

The proof uses the following computations.
Each is described where it is used, with the inequalities checked and
the margins.
\begin{itemize}
\item A rigorous enclosure of the fixed point, of the local inverse of
\(g\), of the local solution, and of the shifted inverses used in the
weighted estimate (Section~\ref{se:certificates}).
\item Newton proposals for the Taylor coefficients of the inverse \(h\),
validated by a contraction in a finite Taylor quotient
(Section~\ref{su:ca1}).
\item For the modes \(2\le m\le15\), the two triangular sweeps, the right and
left vectors and their pairings on a Taylor section of size \(96\)
(Section~\ref{se:finite}). This is the remaining finite spectral computation.
\item Finitely many scalar inequalities on the coefficients of the enclosed
polynomial and of the inverse, for Proposition~\ref{pr:numbers} and for the
geometry of the contour (Sections~\ref{se:setting} and~\ref{su:geomproof}).
\item Polynomial comparisons for the contour of the weighted estimate: one
Bernstein positivity test for \(|h'|\) on the circle, the paired forcing
comparison on the slit, the four returns from the circle, the mean square of
the circle weight and the four circle moments (Section~\ref{su:geomproof}).
\end{itemize}
No mesh, grid or search over the plane is used. The real geometry of the slit,
the first images on the slit and on the circle, and the sign at the
eigenvalue \(1\) are proved by convexity, the mixture representation and a
real comparison. The tail comparison evaluates closed inequalities using
rational constants and elementary functions, with the inputs above.
The enclosure, local solve and shifted inverses use \texttt{low5.js}. The inverse
proposals use \texttt{cones5.js}, and the finite-mode comparisons use
\texttt{sweeps.py}. The scalar and contour comparisons use
\texttt{reductions.py}, \texttt{comparisons.py} and \texttt{circle\_return.py}.
The earlier mesh and subdivision certificates, ten-row inverse with its two
majorants, shift at 15 and bordered systems are retained as cross-checks in the
ancillary files.
The scripts and their saved outputs are in the folder
\texttt{paper-resolvent/anc} of
\url{https://github.com/slitsey/catalan-irrationality-measure}.
The certificates verify their bounds by integer or rational comparisons. Some
implementations use floating-point proposals whose bounds are checked by integer
or rational arithmetic.
Section~\ref{se:orders} uses no further computation. It uses
Theorem~\ref{th:census} at \(d=2\) and the numerical bounds of
Proposition~\ref{pr:numbers}, Lemma~\ref{le:hbounds} and
Proposition~\ref{pr:W0}, which rest on the computations above.

\subsection{Organization and notation}

Section~\ref{se:setting} fixes the operator, recalls what we need from
\cite{Hyper}, and shows how visibility and pole order are read from
the spectral projections.
Section~\ref{se:inverse} introduces the inverse coordinate.
Section~\ref{se:elim} eliminates all Taylor coefficients but one and
gives the amplitude formula.
Section~\ref{se:asymptotic} treats large \(m\) and proves part (e).
Section~\ref{se:finite} treats the modes \(2\le m\le15\) by opposite
triangular sweeps, and Section~\ref{se:weighted} gives the two scalar tests
for \(m\ge16\) and proves the geometry of the contour.
Section~\ref{se:census} counts the eigenvalues and proves
Theorem~\ref{th:census}.
Section~\ref{se:certificates} describes the remaining finite
certificates, proves the sign of \(W_*(0)\), proves that the eigenvalue \(1\)
is visible with a positive amplitude, and compares with Varin.
Section~\ref{se:dilations} proves Theorem~\ref{th:independence}.
Section~\ref{se:inputs} proves Theorem~\ref{th:inputs}.
Section~\ref{se:orders} constructs the fixed points of critical order near
two, repeats the large-\(m\) analysis at that order, counts the exterior
spectrum and proves Theorem~\ref{th:orders}. It also treats rational orders
and the relation between the number of poles and the visibility of the
spectrum.

The following symbols keep one meaning.
\begin{center}
\small
\begin{tabular}{ll}
\(q,\ a=-q,\ Q=q^2\) & scale, its modulus and its square\\
\(\delta\) & expanding eigenvalue\\
\(\beta=-h'(1),\ \psi=h(0)\) & values of the inverse\\
\(A(t)=Qt,\ S(t)=f(Qt)^2\) & the two argument maps of \(T\)\\
 & (\(\lambda,\sigma\) in \cite{Hyper})\\
\(\alpha=1/q\) & Feigenbaum's constant, \(-2.5029\ldots\)\\
\(R(z)\) & the resolvent function\\
 & (\cite{Hyper} writes \(\mathcal R\) for the normalized derivative)\\
\(u=\sqrt h,\ \varrho=1/h'\) & inverse coordinate\\
\(\DD,\KK,\EE\) & dilation, square-root and evaluation operators\\
\([Y]_j\) & coefficient of \(y^j\)\\
\(\lambda_m=q^{m-1}\zeta_m\) & eigenvalue in the band of index \(m\)\\
\(P_m,\ p_j\) & multipliers of the elimination\\
\(U,\ W,\ W_*\) & solutions of the elimination equations\\
\(\kappa=9/5,\ M=1.77\) & radii of the disks used for \(h\) and for \(Y\)\\
\(V\) & slit plane on which \(h\) is univalent\\
\end{tabular}
\end{center}
In Section~\ref{se:orders} the letter \(d\) is the critical order, and an index
\(d\) marks the order-\(d\) analogue of a symbol above, as in \(q_d\), \(h_d\),
\(u_d=h_d^{1/d}\), \(T_d\), \(\mathcal T_d\) and \(R_d\).
\section{The operator and its resolvent}\label{se:setting}

This section fixes the operator \(T\), recalls the facts we take from the
companion paper \cite{Hyper}, and records how the principal part of
\(R\) at an eigenvalue is read from the spectral projection.
It then treats the two poles that come from outside the band analysis,
\(1/\delta\) and the pole at \(1\).

\subsection{The fixed point}

Let \(g,f,q,a,Q\) be as in \eqref{eq:feig}. We use the real analytic
period-doubling fixed point of quadratic type, whose existence and
hyperbolicity are due to Lyubich \cite[Theorem~6.6]{clLyubich}.
Let \(h\) be the branch of \(f^{-1}\) with \(h(1)=0\), continued along
\([0,1]\).
It is decreasing on \([-a,1]\), with
\[
        h(1)=0,\qquad h(-a)=1,\qquad h'(-a)=-2a .
\]
By the Herglotz representation of Epstein and Lascoux
\cite{EpsteinLascoux}, see \cite[Section~2]{Hyper}, there is a finite
positive measure \(\nu\) on \([-a,Q]\) with
\begin{equation}\label{eq:pick}
        h(y)=h(0)-\int\frac{y}{1-\xi y}\,d\nu(\xi).
\end{equation}
Since \(h(1)=0\), the function \(h\) is also a positive mixture
\begin{equation}\label{eq:mixture}
 h(y)=\int\frac{1-y}{1-\xi y}\,d\mu(\xi),\qquad
 d\mu=\frac{d\nu}{1-\xi},\qquad \mu([-a,Q])=h(0)=\psi .
\end{equation}
Indeed \(h(0)=\int(1-\xi)^{-1}d\nu\), and
\((1-\xi)^{-1}-y(1-\xi y)^{-1}=(1-y)(1-\xi)^{-1}(1-\xi y)^{-1}\).
Beyond the following, we use the domain \(\Omega\) of \cite[Section~3]{Hyper}
in Section~\ref{se:dilations}.
The properties of \(h\) that we use are these. The function \(h\) is univalent on
\(\C\setminus((-\infty,q^{-1}]\cup[q^{-2},\infty))\)
\cite[Theorems~3 and~4, Corollary~1]{Buff}, see \cite[Section~3]{Hyper}.
The two cuts begin at \(-1/a\) and \(1/Q\).

\begin{proposition}\label{pr:numbers}
The following inequalities hold:
\[
 .3995<a<.3996,\quad .1596<Q<.1597,\quad
 .69<\psi<.70,\quad .597<\beta<.70,\quad f(Q)>.75 .
\]
Hence \(S(1)=f(Q)^2>.56>a\). More precisely
\(.39953528<a<.39953529\), \(.69283521<\psi<.69283522\) and
\(.6544<\beta<.6549\). Moreover \(f'<-1\) on \([0,1]\).
\end{proposition}

\begin{proof}
All the quantities are values of \(f\) or \(f'\) at real points,
\(\psi\) being the zero of \(f\) and \(\beta=-1/f'(0)\). Let
\(P_f(t)=\sum_iP_it^i\) be the polynomial of degree \(53\) of
Proposition~\ref{pr:enclosure}, so that \(\|f-P_f\|\le10^{-15}\) in the
coefficient norm in \((t-1)/2.5\). For \(t\in[0,1]\) this gives
\(|f(t)-P_f(t)|\le10^{-15}\), and Cauchy's estimate on the disk
\(|t-1|\le2.5\) gives \(|f'(t)-P_f'(t)|\le10^{-15}/1.5\). The coefficients
satisfy \(P_0=1\), \(-1.528<P_1<-1.527\),
\[
 \sum_{i\ge2}i\,|P_i|<.305,\qquad
 \sum_{i\ge3}i(i-1)\,|P_i|<2P_2 .
\]
So on \([0,1]\) we have \(f'\le P_1+\sum_{i\ge2}i|P_i|+10^{-15}/1.5<-1\), and
\(P_f''>0\). Next \(P_f(1)\) and the profile allowance give the bracket for
\(a=-f(1)\), and squaring this positive bracket gives the bracket for \(Q\).
The signs of \(P_f\) at \(.69283521\) and \(.69283522\) exceed the allowance
in modulus and are opposite. Since \(f\) decreases, this gives the bracket for
\(\psi\). The bracket for \(-f'(0)\), namely \(-P_1\pm10^{-15}/1.5\), gives
the bracket for \(\beta\). Since \(P_f\) is convex on \([0,1]\) and \(Q<.1597\),
\[
 f(Q)\ge P_f(0)+P_1Q-10^{-15}>1-1.528(.1597)-10^{-15}>.75 .
\]
Finally \(f(Q)<f(0)=1\), so \(S(1)=f(Q)^2>.5625>a\). The finitely many
scalar inequalities on the coefficients of \(P_f\) are checked with exact
fractions by the script \texttt{reductions.py} in the ancillary folder of the
public repository named in Section~\ref{se:intro}.
\end{proof}

Proposition~\ref{pr:numbers} is the only place where the enclosure is
used for these constants. The bounds on \(a\) and \(\delta\) that we
need are also proved without computation in \cite{Hyper}, namely
\(a<11/25\) and \(1/a<\delta<1/Q\).

\subsection{The operator}

Let \(\Delta_0\) be a thin open neighborhood of \([0,1]\) of constant
width. Both \(A\) and \(S\) carry \(\overline{\Delta_0}\) into
\(\Delta_0\), because \(Q<|S'|<1\) on \([0,1]\) and \(|A'|=Q<1\)
\cite[Lemma~2.1]{Hyper}. We can also assume that \(f'\) and \(S'\) do
not vanish on \(\overline{\Delta_0}\).
Let \(X\) be the space of continuous functions on
\(\overline{\Delta_0}\) that are holomorphic in \(\Delta_0\), with the
uniform norm. The two summands of \(T\) in \eqref{eq:T} are compact on
\(X\), by Montel's theorem. Hence the resolvent \((I-zT)^{-1}\) is
meromorphic in \(z\in\C\), and so is \(R\).
The Taylor coefficients of \(R\) at zero are the numbers \(d_m\) of
\eqref{eq:R}.

The operator \(T\) is the derivative of the return at fixed scale in the
coordinate in which a variation is divided by \(f'\). Let \(\mathcal L\)
be the derivative of the profile return with \(q\) and \(Q\) held fixed,
\(\mathcal Lw=q^{-1}w(S)+f'(t)w(Qt)/(Qf'(Qt))\). Then
\(\mathcal L(f'v)=f'Tv\), because \(f'(S)S'=qf'\).
The family \(cf(t/c^2)\) solves the fixed-point equation at fixed \(q\).
Hence \(\mathcal L\omega=\omega\) for \(\omega=f-2tf'\), and
\(T\) has the eigenfunction \(\omega/f'\) with eigenvalue \(1\).

\begin{proposition}[{\cite[Proposition~2.2]{Hyper}}]\label{pr:spectral}
The only eigenvalues of \(T\) of modulus at least one are \(\delta\) and
\(1\). Both are simple. Moreover \(1/a<\delta<1/Q\).
\end{proposition}

This is where the hyperbolicity theorem of Lyubich enters.
We recall the argument for the part we use below in the proof of
Proposition~\ref{pr:expanding}.

\subsection{The coordinate eigenfunctions}

For a map \(B\) put \(B^*v=(v\circ B)/B'\), and let \(L(t)=f(t)^2\) and
\(\mathcal M_0=L^*\). Since \(S=L\circ A\) we have
\(T=A^*(I+\mathcal M_0)\).
The fixed-point equation gives \(f\circ S=qf\), hence
\(L\circ S=QL\) and \(L\circ L\circ A=A\circ L\).
This implies \(\mathcal M_0A^*=A^*\mathcal M_0^2\), and therefore
\[
 T(I-\mathcal M_0)=A^*(I-\mathcal M_0^2)=(I-\mathcal M_0)A^* .
\]
These identities hold first for meromorphic functions.
Apply the last one to \(t^{j+1}\). Since \(A^*t^{j+1}=Q^jt^{j+1}\),
the function
\begin{equation}\label{eq:modes}
 V_j(t)=-2(I-\mathcal M_0)t^{j+1}=\frac{f(t)^{2j+1}}{f'(t)}-2t^{j+1}
\end{equation}
satisfies \(TV_j=Q^jV_j\). It is holomorphic near \([0,1]\).
Differentiating \(f\circ S=qf\) at \(t=0\) gives \(2Qf'(1)=q\). Hence
\begin{equation}\label{eq:modeval}
 V_j(1)=2(Q^{j+1}-1).
\end{equation}
In the variable \(x\) with \(t=x^2\), the function \(f'V_j\) is
Feigenbaum's \(g^m-x^mg'\) up to a factor, with \(m=2j+1\)
\cite{clFeigenbaum79}.
For \(j=0\) we recover \(V_0=\omega/f'\).

\subsection{Principal parts}

Let \(\lambda\ne0\) be an eigenvalue of \(T\), let \(\Pi_\lambda\) be its
Riesz projection, and let \(N_\lambda=(T-\lambda I)\Pi_\lambda\).
The operator \(N_\lambda\) is nilpotent. Let \(d_\lambda\) be its
nilpotency index.

\begin{lemma}\label{le:principal}
The part of \((I-zT)^{-1}1\) that is singular at \(1/\lambda\) is
\[
\sum_{j=0}^{d_\lambda-1}\frac{z^jN_\lambda^j\Pi_\lambda1}{(1-\lambda z)^{j+1}}.
\]
Hence \(R\) has a pole at \(1/\lambda\) if and only if some
\([N_\lambda^j\Pi_\lambda1](1)\) is nonzero. The order of the pole is then
\(1+\max\{j:[N_\lambda^j\Pi_\lambda1](1)\ne0\}\).
If \(\lambda\) is algebraically simple, the pole is simple exactly when
\([\Pi_\lambda1](1)\ne0\), and \(\mathbf a=[\Pi_\lambda 1](1)\) is the
coefficient of \((1-\lambda z)^{-1}\).
\end{lemma}

\begin{proof}
On the range of \(\Pi_\lambda\) write \(T=\lambda+N_\lambda\).
Then \((I-zT)^{-1}=\sum_j z^jN_\lambda^j(1-\lambda z)^{-j-1}\) there.
The complement of the range is a spectral subspace on which
\(I-zT\) is invertible near \(1/\lambda\). The highest term that
remains has a numerator that does not vanish at \(1/\lambda\), which
gives the order.
\end{proof}

We call \(\mathbf a\) the \emph{amplitude} at a simple pole.
The residue in \(z\) is \(-\mathbf a/\lambda\).
We shall also use the following reading of visibility.
If \(\lambda\) is a simple eigenvalue with eigenfunction \(e\)
and \(\ell\) is a functional with \(\ell(e)=1\) that vanishes on the
other spectral subspaces, then \(\mathbf a=\ell(1)\,e(1)\).
The amplitude vanishes exactly when \(e(1)=0\) or
\(\ell(1)=0\).

\subsection{The expanding pole}

\begin{proposition}\label{pr:expanding}
The point \(1/\delta\) is a simple pole of \(R\) with positive amplitude.
It is the pole of smallest modulus.
\end{proposition}

\begin{proof}
Let \(\mathcal C\) be the cone of nonnegative nonincreasing real
functions on \([0,1]\) that extend to \(X\), as in Eckmann and Epstein
\cite{EckmannEpstein}. For \(w\in\mathcal C\) we have \(Tw\ge0\), since
\(S(t)>Qt\) and \(|S'(t)|>Q\) \cite[Lemma~2.1 and the proof of Proposition~2.2]{Hyper}. Also
\[
 (Tw)'(t)=w'(Qt)+w'(S(t))-\frac{S''(t)w(S(t))}{S'(t)^2}\le0,
\]
because \(S''>0\). So \(T\mathcal C\subset\mathcal C\).
At \(t=0\) we have \(S(0)=1\) and \(S'(0)=-2Q/\beta\). The values
\(A(0)=0\) and \(S(0)=1\) give
\[
 (Tw)(0)=\frac{w(0)-(\beta/2)w(1)}{Q}\ge\frac{1-\beta/2}{Q}\,w(0).
\]
By Proposition~\ref{pr:numbers}, \((1-\beta/2)/Q>4\). Iterating on the
constant function \(1\) gives \((T^j1)(0)\ge4^j\).
By Proposition~\ref{pr:spectral} all other spectral points have modulus
at most one and are simple or lie strictly inside the unit disk.
So \(T^j1-\delta^j\Pi_\delta1\) is bounded in \(j\). It follows that
\(\Pi_\delta1\ne0\). The function \(w_*=\Pi_\delta1=\lim\delta^{-j}T^j1\)
belongs to \(\mathcal C\). If \(w_*(1)=0\), then
\((Tw_*)(1)=0\), and the strict inequality \(|S'(1)|>Q\) forces
\(w_*(Q)=0\). Since \(w_*\) is nonincreasing and nonnegative, it
vanishes on \([Q,1]\), hence identically by analyticity.
This is a contradiction, so \(w_*(1)>0\).
By Lemma~\ref{le:principal} the amplitude at \(1/\delta\) is
\(w_*(1)>0\).
The pole of smallest modulus is \(1/\delta\) because \(\delta\) is the
spectral radius of \(T\).
\end{proof}

The eigenvalue \(1\) is simple by Proposition~\ref{pr:spectral}. It is
visible with a positive amplitude by Proposition~\ref{pr:one}, which is proved
by a comparison on the real interval.
All other poles come from the inverse coordinate of the next section.
\section{The inverse coordinate}\label{se:inverse}

The argument map \(A\) is a dilation. The map \(S\) is the one that
mixes scales. In the variable \(y=f(t)\) the roles are exchanged.
One branch of \(T\) becomes the dilation \(y\mapsto qy\) and the other
involves the square root \(u=\sqrt h\). This section sets up the
coordinate and the analytic spaces. We keep \(h\) as in
Section~\ref{se:setting}, and write
\[
 u(y)=\sqrt{h(y)},\qquad \varrho(y)=\frac1{h'(y)} .
\]
The root is positive on \([q,1)\). Univalence of \(h\) gives
\(h'\ne0\) on the slit plane, so \(\varrho\) is holomorphic on
\(|y|<1/a\).

\subsection{The operator in the inverse coordinate}

For a function \(v\) of \(t\) put \(Y(y)=\varrho(y)\,v(h(y))\).
Define
\begin{equation}\label{eq:inverse}
 \DD Y(y)=\frac{Y(qy)}q,\qquad
 \KK Y(y)=2u(y)\varrho(y)\,Y(u(y)),\qquad
 \EE Y=\frac{Y(q)}{\varrho(q)} .
\end{equation}

\begin{lemma}\label{le:conj}
Under \(v\mapsto Y\) the operator \(T\) becomes \(\DD(I+\KK)\).
The input \(1\) becomes \(\varrho\), and evaluation at \(t=1\) becomes
\(\EE\). Moreover, as germs at \(y=0\),
\begin{equation}\label{eq:source}
 \KK(Q\varrho)(y)=q\varrho(y/q).
\end{equation}
The eigenfunction \(V_j\) of \eqref{eq:modes} becomes
\((I-\KK)y^{2j+1}\).
\end{lemma}

\begin{proof}
Since \(f\circ S=qf\) we have \(S(h(y))=h(qy)\). Also
\(A(h(y))=Qh(y)\), and \(h(u(qy))=Qh(y)\) by the definition of \(u\)
and the fixed-point equation at \(qy\).
Differentiating the first relation gives \(S'(h(y))=qh'(qy)/h'(y)\).
Differentiating the second, \(h'(u(qy))=Qh'(y)/(qu'(qy))\).
Hence
\[
 \varrho(y)\,(Tv)(h(y))
 =\frac{\varrho(y)}{Q}\frac{Y(u(qy))}{\varrho(u(qy))}
 +\varrho(y)\frac{Y(qy)}{\varrho(qy)S'(h(y))}
 =\frac{Y(u(qy))}{qu'(qy)}+\frac{Y(qy)}{q}.
\]
Since \(u'=h'/(2u)\), the first term is
\(q^{-1}\cdot2u(qy)\varrho(qy)Y(u(qy))=\DD\KK Y\).
The input and the evaluation are immediate from
\(f(1)=q\) and \(h'(q)=1/f'(1)\).
For \eqref{eq:source}, differentiate \(h(u(y))=Qh(y/q)\) to get
\(h'(u)u'(y)=Qh'(y/q)/q\). With \(1/u'=2u\varrho\) this reads
\(2u\varrho(y)\varrho(u(y))=q\varrho(y/q)/Q\).
Finally \(V_j\) has \(f^{2j+1}/f'=y^{2j+1}/\varrho\) at \(t=h(y)\),
and \(\varrho h^{j+1}\cdot2=\KK y^{2j+1}\).
\end{proof}

On Taylor coefficients, \(\DD\) is diagonal:
\([\DD Y]_j=q^{j-1}[Y]_j\). Here \([Y]_j\) is the coefficient of \(y^j\).
For \(\lambda=q^{m-1}\zeta\) the equation \((T-\lambda)Y=\varrho\) becomes,
after division of the coefficient of index \(j\) by \(q^{j-1}\) and
use of \eqref{eq:source},
\begin{equation}\label{eq:rows}
 (1-\zeta q^{m-j})[Y]_j+[\KK Y]_j=[\KK(Q\varrho)]_j .
\end{equation}
We call \eqref{eq:rows} the \emph{row equations}. Row \(j\) is
diagonally dominant for \(j\) far from \(m\).
This is the mechanism that isolates one coefficient.

\subsection{Bounds for \(h\)}

Recall \(\kappa=9/5\).

\begin{lemma}\label{le:hbounds}
\begin{enumerate}
\item[(i)] \(|h(y)|<3.045\) for \(|y|\le\kappa\).
\item[(ii)] \(h(s)<0\) for \(s>1\), and \(-h(s)<.91\) for \(1\le s\le\kappa\).
\item[(iii)] \(\operatorname{Re}h(y)>0\) for \(|y|<1\), so that \(u\)
maps the open unit disk into the sector \(|\arg y|<\pi/4\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Each fraction \((1-y)/(1-\xi y)\) in \eqref{eq:mixture} has squared
modulus \((1-2x+\kappa^2)/(1-2\xi x+\xi^2\kappa^2)\) for \(y=x+iw\) on
the circle \(|y|=\kappa\). The derivative in \(x\) has the sign of
\(-2(1-\xi)(1-\xi\kappa^2)<0\), since \(\xi\le Q<1/\kappa^2\).
So the modulus is largest at \(y=-\kappa\), and by the maximum
principle \(|h|\le h(-\kappa)\) on \(|y|\le\kappa\).
By Proposition~\ref{pr:numbers}, \(f(Q)>.75>a\kappa\), hence
\(h(a\kappa)>Q\) and \(u(a\kappa)>a>.39\).
The identity \(h(u(qy))=Qh(y)\), continued along \([-\kappa,0]\)
since \(a\kappa<1\), gives \(Qh(-\kappa)=h(u(a\kappa))<h(.39)\).
By \eqref{eq:mixture} and \(\xi\le Q\),
\(h(.39)\le.61\psi/(1-.39Q)\), so
\(h(-\kappa)<.61\cdot.715/(.937\cdot.1596)<3.045\).
(ii) For \(s>1\) we have \(-h(s)=(s-1)\int d\mu/(1-\xi s)\), which
increases in \(s\) because \((s-1)/(1-\xi s)\) has derivative
\((1-\xi)/(1-\xi s)^2\). At \(s=\kappa\) it is at most
\(.8\psi/(1-Q\kappa)<.81\).
(iii) The real part of \((1-y)/(1-\xi y)\) is a positive multiple of
\(1-(1+\xi)\operatorname{Re}y+\xi|y|^2\). For \(|y|<1\) and
\(-a\le\xi\le Q\) this is at least \((1-|y|)(1-Q|y|)>0\).
So \(\operatorname{Re}h>0\), and \(u\) is the root with positive real
part.
\end{proof}

\subsection{The disk algebra and the spectra}

Let \(M=1.77\) and let \(X_1\) be the disk algebra of radius \(M\).
By Lemma~\ref{le:hbounds}\,(i), \(|u(y)|<\sqrt{3.045}<1.745<M\) for
\(|y|\le\kappa\). Hence \(\KK Y\) is defined for \(Y\in X_1\) as a
function holomorphic on \(|y|<\kappa\) slit along \([1,\kappa)\).
Its Taylor series at zero has radius of convergence at least one.
Since \(aM<1\), the series of \(\DD\KK Y\) has radius at least
\(1/a>M\), and we shall see in Section~\ref{se:asymptotic} that its
coefficients are bounded by \(\mathrm{const}\,a^j\|Y\|\).
Thus \(\mathcal T=\DD(I+\KK)\) maps \(X_1\) compactly into itself.

\begin{lemma}\label{le:spaces}
The generating series \(\sum(\EE\mathcal T^m\varrho)z^m\) equals \(R\).
Moreover the nonzero generalized eigenspaces of \(\mathcal T\) on
\(X_1\) are the restrictions of those of \(T\) on \(X\), with the same
dimensions.
\end{lemma}

\begin{proof}
The first assertion holds because \(\mathcal T^m\varrho\) and
\(T^m1\) correspond as germs at \(y=0\), which is the point
\(t=\psi\) of the interval. Both sides are meromorphic and share the
Taylor series at \(z=0\).

Both maps \(y\mapsto qy\) and \(y\mapsto u(qy)\) carry the closed disk
of radius \(M\) strictly into itself and preserve \([q,1]\). Their
weights are holomorphic. After one step all images lie in a smaller
concentric disk. By Schwarz's lemma in the disk metric,
both maps are uniform contractions on that smaller disk. Comparison
with the orbit of a real point shows that for each neighborhood of
\([q,1]\) there is \(n\) such that every word of length \(n\) in the two
maps carries the disk of radius \(M\) into that neighborhood.
On a generalized eigenspace \(E\) of \(T\) for a nonzero eigenvalue,
\(T^n\) is invertible. So each \(v\in E\) equals \(T^nw\) with \(w\in E\).
The finite sum over words that defines \(T^nw\) extends to the disk,
since \(w\) is defined on the image of every word. Thus \(v\) extends to
an element of \(X_1\) which lies in the generalized eigenspace of
\(\mathcal T\). Conversely restriction is injective by the identity
theorem. The two operators are compact, so the dimensions agree.
\end{proof}

By Lemma~\ref{le:spaces} we may work on \(X_1\), or on the space of
Taylor series with \(\sum|c_j|1.7^j<\infty\), which is the same by the
nesting \(X_1\subset\ell^1(1.7)\) and the fact that \(\mathcal T\)
maps \(\ell^1(1.7)\) into \(X_1\).
We use the second space in Sections~\ref{se:weighted}
and~\ref{se:census}. On it the coefficients of \(\DD Y\) and
\(\DD\KK Y\) are bounded by \(\mathrm{const}\,a^j\|Y\|\).
Both operators are then compact, and a nonzero eigenvector or Jordan
chain in the larger space lies in the smaller one.

\subsection{An inner domain and the solution \(W_*\)}

\begin{lemma}\label{le:inner}
There is a connected open set \(V_*\) containing the segment
\([-i\sqrt{.91},i\sqrt{.91}]\) and \([0,\sqrt\psi]\), with
\(\overline{V_*}\subset\{|y|<1\}\) and \(u(\overline{V_*})\subset V_*\).
The set can be taken star-shaped about zero. On the algebra of
functions holomorphic in \(V_*\) and continuous on its closure, \(\KK\)
is compact, and \(I+\KK\) is invertible.
\end{lemma}

\begin{proof}
The images of \([1,\kappa]\) under the two roots of \(h\) lie on the
imaginary segment. On it, \(|h(it)|\le.715\sqrt{1+.91}<1\).
By Lemma~\ref{le:hbounds}\,(iii), \(u\) maps the unit disk into the
sector \(|\arg y|<\pi/4\), and on that sector \(|1-y|\le1\) when
\(|y|\le1\), so \(|h|\le\psi/(1-Q)<1\).
Take a closed sector of this angle with radius less than one but
larger than both bounds for \(|u|\). The union of the sector and the
segment maps into the interior of the sector.
A small open thickening gives \(V_*\).
The map \(u\) has a fixed point \(p\in(0,\sqrt\psi)\) by monotonicity.
Its multiplier \(\rho_0\) satisfies \(-1<\rho_0<0\), by strict
containment and Schwarz's lemma. A solution of \(\KK Y=-Y\) of order
\(j\) at \(p\) would satisfy \(\rho_0^{j-1}=-1\), which is impossible.
Hence \(I+\KK\) is injective, and invertible by compactness.
\end{proof}

Put \(W_*=(I+\KK)^{-1}(-Q\varrho)\) on \(V_*\).
It satisfies \eqref{eq:Wstar}, and is real on the real axis.
Its germ at zero does not depend on the choice of \(V_*\).
This is the function whose value at zero fixes the constant in
Theorem~\ref{th:census}\,(e).
\section{Elimination of all Taylor coefficients but one}\label{se:elim}

Fix an integer \(m\ge1\). We write the eigenvalue parameter as
\(\lambda=q^{m-1}\zeta\) and consider the band
\begin{equation}\label{eq:band}
 \tfrac58\le|\zeta|\le\tfrac85 .
\end{equation}
Consecutive bands overlap, since \((5/8)^2<a\).
Let \(P=P_m\) be the diagonal operator on Taylor coefficients with
multipliers
\[
 p_m=0,\qquad p_j=(1-\zeta q^{m-j})^{-1}\quad(j\ne m).
\]
Let \(P^0\) be the projection that keeps the coefficients \(j<m\) and
kills the others. Thus \(P^0\) has \(p_j^0=1\) for \(j<m\) and \(0\)
for \(j\ge m\).

\begin{lemma}\label{le:mult}
For \(l=|j-m|>0\) and \(\zeta\) in the band,
\[
 |p_j-p^0_j|\le d_l=\frac{1.6(.4)^l}{1-1.6(.4)^l}\le4.45(.4)^l .
\]
Also \(p_m-p^0_m=0\).
\end{lemma}

\begin{proof}
For \(j<m\), \(p_j-1=\zeta q^{m-j}/(1-\zeta q^{m-j})\), and
\(|\zeta q^{m-j}|\le1.6a^l<1.6(.4)^l\). For \(j>m\),
\(p_j=-\zeta^{-1}q^{l}/(1-\zeta^{-1}q^{l})\), and
\(|\zeta^{-1}|\le1.6\). The function \(x\mapsto x/(1-x)\) increases,
and \(a<.4\). The maximum of \(d_l/(.4)^l\) is at \(l=1\).
\end{proof}

\subsection{The scalar equation}

Put \(\JJ=\JJ_m=I+P\KK\), and, when it is invertible,
\[
 U=\JJ^{-1}y^m,\qquad W=\JJ^{-1}(-Q\varrho),\qquad
 s(\zeta)=1-\zeta+[\KK U]_m,\qquad
 d_m^*=[\KK W]_m .
\]
All depend holomorphically on \(\zeta\).
Here \([U]_m=1\) since \((\JJ U)_m=[U]_m\) and \(p_m=0\). Similarly
\([W]_m=-Q[\varrho]_m\).

We shall prove, for every \(m\ge16\), that on the whole band
\begin{equation}\tag{A}\label{eq:A}
 \JJ_m\text{ is invertible},\qquad
 |[\KK U]_m|<\min(.2,\,.90^m),
\end{equation}
and that at the zero \(\zeta_m\) of \(s\) the two numbers
\begin{equation}\label{eq:scalar}
 U(q)\ne0,\qquad d_m^*=[\KK W]_m\ne0 .
\end{equation}
We call \eqref{eq:scalar} the \emph{two scalar tests}.
The first is visibility of the eigenfunction at the endpoint.
The second is nonvanishing of the projection of the constant function.

\begin{proposition}\label{pr:elim}
Let \(m\ge1\) and suppose \eqref{eq:A} holds on the band. Then:
\begin{enumerate}
\item[(a)] The function \(s\) has exactly one zero \(\zeta_m\) in the band.
It is simple and real, and \(|\zeta_m-1|<\min(.2,.90^m)\).
\item[(b)] The number \(\lambda_m=q^{m-1}\zeta_m\) is the only
eigenvalue of \(T\) in the annulus
\((5/8)a^{m-1}\le|\lambda|\le(8/5)a^{m-1}\). It is real and
algebraically simple, with eigenfunction \(U(\zeta_m)\) in the inverse
coordinate. In particular \(|\lambda_m/q^{m-1}-1|<\min(.2,.90^m)\).
\item[(c)] For \(\lambda=q^{m-1}\zeta\) in the band and
\(z=1/\lambda\),
\begin{equation}\label{eq:exact}
 zR(z)=-\EE Y_m+d_m^*\,\frac{\EE U}{s(\zeta)},\qquad
 Y_m=Q\varrho+W .
\end{equation}
\item[(d)] If \eqref{eq:scalar} holds, then \(\lambda_m\) is visible,
\(1/\lambda_m\) is a simple pole of \(R\) and its amplitude is
\begin{equation}\label{eq:amp}
 \mathbf a_m=q^{m-1}\,\frac{d_m^*\,\EE U}{s'(\zeta_m)}\ne0 .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
We use the row equations \eqref{eq:rows}.

\emph{Eigenvalues.} If \((T-\lambda)Y=0\), then rows \(j\ne m\) of the
homogeneous version of \eqref{eq:rows} say that \((\JJ Y)_j=0\)
for \(j\ne m\), while \((\JJ Y)_m=[Y]_m\). So \(\JJ Y=cy^m\)
with \(c=[Y]_m\), and \(Y=cU\). Row \(m\) then reads \(cs(\zeta)=0\).
Hence \(\lambda\) in the band is an eigenvalue exactly when
\(s(\zeta)=0\).

\emph{Zeros of \(s\).} On \(|\zeta-1|=.2\), \(|1-\zeta|=.2>|[\KK U]_m|\).
By Rouch\'e, \(s\) has exactly one zero in \(|\zeta-1|<.2\).
On the rest of the band \(|1-\zeta|\ge.2>|[\KK U]_m|\), so there is no zero.
At the zero, \(|1-\zeta_m|=|[\KK U]_m|<\min(.2,.90^m)\).
Because \(\KK\) and \(\varrho\) are real, \(s(\bar\zeta)=\overline{s(\zeta)}\).
The zero is unique, hence real. It is simple by Rouch\'e.
This proves (a) and the location in (b).

\emph{The resolvent.} Let \(G\) be a right side. Row \(j\) of
\((T-\lambda)Y=G\) is
\((1-\zeta q^{m-j})[Y]_j+[\KK Y]_j=q^{1-j}[G]_j\).
For \(j\ne m\) multiply by \(p_j\). The multipliers
\(p_jq^{1-j}=1/(q^{j-1}-\zeta q^{m-1})\) tend to \(-1/\lambda\) as
\(j\to\infty\), so \(G\mapsto(p_jq^{1-j}[G]_j)_j\) is bounded on
our spaces for fixed \(m\). Thus rows \(j\ne m\) read
\(\JJ Y=\tilde G+cy^m\) with \(c=[Y]_m\) a free scalar
and \(\tilde G\) depending holomorphically and boundedly on \(G\) and
\(\zeta\). So \(Y=\JJ^{-1}\tilde G+cU\), and row \(m\) is one scalar
equation with the coefficient \(s(\zeta)\) in front of \(c\).
Hence the resolvent of \(T\) has at most a simple pole of rank one
at \(\zeta_m\), which proves algebraic simplicity.
The eigenfunction is \(U(\zeta_m)\). The eigenvalue is real, and it
is the only one in the annulus.

\emph{The input.} Let \((T-\lambda)Y=\varrho\). By \eqref{eq:source},
\(q^{1-j}[\varrho]_j=[\KK(Q\varrho)]_j\), so the rows are
\((1-\zeta q^{m-j})[Y]_j+[\KK Y]_j=[\KK(Q\varrho)]_j\).
Put \(Y=Q\varrho+\tilde Y\). Then
\((1-\zeta q^{m-j})[\tilde Y]_j+[\KK\tilde Y]_j=-(1-\zeta q^{m-j})Q[\varrho]_j\).
For \(j\ne m\), multiplication by \(p_j\) gives
\([\tilde Y]_j+p_j[\KK\tilde Y]_j=-Q[\varrho]_j\), which says that
\(\JJ\tilde Y\) and \(-Q\varrho\) agree in every coefficient but the
\(m\)th. So \(\tilde Y=W+cU\) with \(c=[\tilde Y]_m-[W]_m\).
Put \(Y_m=Q\varrho+W\). Then \([Y_m]_m=Q[\varrho]_m+[W]_m=0\) and
\([Y]_m=c\). Row \(m\) becomes \((1-\zeta)c+[\KK Y_m]_m-[\KK(Q\varrho)]_m+c[\KK U]_m=0\),
that is \(d_m^*+cs(\zeta)=0\), since \([\KK Y_m]_m=[\KK(Q\varrho)]_m+d_m^*\).
Therefore \(Y=Y_m-d_m^*U/s\) and \(\EE Y=\EE Y_m-d_m^*\EE U/s\).
Now \(v=-\lambda Y\) solves \((I-zT)v=1\), so
\(zR(z)=z\EE v=-\EE Y\), which is \eqref{eq:exact}.

\emph{The amplitude.} We have \(z=q^{1-m}/\zeta\) and
\(1-\lambda_mz=(\zeta-\zeta_m)/\zeta\). Multiply \eqref{eq:exact} by
\(1/z=q^{m-1}\zeta\) and by \((\zeta-\zeta_m)/\zeta\), and let
\(\zeta\to\zeta_m\). This gives \eqref{eq:amp}. It is nonzero when both
scalar tests hold, since \(\EE U=U(q)/\varrho(q)\).
\end{proof}

The proof used \(\KK(Q\varrho)\) only through \eqref{eq:source}.
This is why the source term in \(W\) is \(-Q\varrho\).

\subsection{What remains}

Everything is reduced to \eqref{eq:A} and \eqref{eq:scalar}.
In Section~\ref{se:weighted} we verify them for \(m\ge16\) by a weighted
contour estimate. For \(2\le m\le15\) the elimination is not used.
Section~\ref{se:finite} finds the eigenvalue and the sign of its amplitude
directly, by two triangular sweeps in a coordinate centered at the zero of
\(f\). In Section~\ref{se:census} a count of eigenvalues above the radius
\(1.6a^{15}\) shows that nothing else exists.
Section~\ref{se:asymptotic} treats \(m\to\infty\) by a perturbation argument,
which gives the asymptotics of \(\mathbf a_m\) and the regular part of
\(R\) away from the poles.
\section{Large \(m\): amplitudes and the regular part}\label{se:asymptotic}

In this section \(m\) is large. The argument is a perturbation of the
limit \(m=\infty\), in which the elimination reduces to the single
equation \((I+\KK)W_*=-Q\varrho\) on the inner domain \(V_*\).
It gives the asymptotics of the amplitudes, which prove
Theorem~\ref{th:census}\,(e) once the sign of \(W_*(0)\) is known.
It also gives the full expression of \(R\) between the poles, which is
what Theorem~\ref{th:independence} needs.
The constants are not explicit. Explicit constants for the two scalar
tests are the subject of Section~\ref{se:weighted}, and the finitely many
remaining modes are treated in Section~\ref{se:finite}.

\subsection{The slit}

The function \(\KK Y\), for \(Y\in X_1\), is holomorphic on the disk
\(|y|<\kappa\) slit along \([1,\kappa)\), and continuous on both banks.
Cauchy's formula on the boundary of the slit disk gives
\(\KK=\mathcal A+\mathcal B\) on Taylor coefficients, where \(\mathcal AY\)
comes from the circle \(|y|=\kappa\) and \(\mathcal BY\) from the jump
across the slit. On the upper bank put \(s=e^x\) and
\(\varepsilon=\log\kappa\).
There \(u(s)=-i\sqrt{-h(s)}\), and the lower bank has the opposite root.
Define
\begin{equation}\label{eq:jump}
 J(x)=\frac{2u(e^x)\varrho(e^x)}{2\pi i}
 \bigl(W_*(u(e^x))+W_*(-u(e^x))\bigr),\qquad
 c_j=\int_0^\varepsilon e^{-jx}J(x)\,dx .
\end{equation}
Then \(c_j=[\mathcal BW_*]_j\) is the jump contribution for \(W_*\).
Let \(\|\cdot\|_M\) and \(\|\cdot\|_*\) be the sup norms on the disk of
radius \(M\) and on \(\overline{V_*}\).

\begin{lemma}\label{le:slit}
There is an absolute constant \(C\) with
\[
 |[\mathcal AY]_j|\le C\kappa^{-j}\|Y\|_M,\qquad
 |[\mathcal BY]_j|\le C(j+1)^{-3/2}\|Y\|_* .
\]
\end{lemma}

\begin{proof}
The circle has \(|\KK Y|\le2\sqrt{3.045}\sup|\varrho|\,\|Y\|_M\) by
Lemma~\ref{le:hbounds}. Cauchy's estimate gives the first bound.
On the banks the two values \(\pm u(s)\) lie on the imaginary
segment, hence in \(V_*\). Moreover \(|u|=\sqrt{-h(s)}=O(\sqrt{x})\)
since \(h(1)=0\), \(h'(1)\ne0\).
So the jump density is \(O(\sqrt x)\|Y\|_*\), and
\(\int_0^\infty\sqrt x\,e^{-jx}dx=\Gamma(3/2)j^{-3/2}\).
\end{proof}

The conversion of a local algebraic singularity into a coefficient exponent is the usual singularity-analysis transfer \cite[Proposition~1 and Section~2]{FO1990}. Here the jump coefficient and its nonvanishing come from the resolvent forcing equation.

\subsection{The inverse of the elimination operator}

Put \(\rho=\max_{\overline{V_*}}|y|<1\), and choose \(\theta\) with
\(\max(aM,\,M/\kappa,\,\rho)<\theta<1\).
All constants below depend on \(\theta\) only.

\begin{lemma}\label{le:large}
There is \(m_1\) such that for \(m\ge m_1\) and \(\zeta\) in the band
\eqref{eq:band} the operator \(\JJ_m\) is invertible on \(X_1\), with
inverse holomorphic in \(\zeta\). For \(U=\JJ_m^{-1}y^m\) and
\(W=\JJ_m^{-1}(-Q\varrho)\),
\begin{align*}
 \|U\|_M+\|W\|_M&=O(M^m),\\
 \|U\|_*+\|W-W_*\|_*&=O(\theta^m),
\end{align*}
and for all \(j\ge0\)
\begin{equation}\label{eq:uniform}
 |[\KK U]_j|+|[\KK W]_j-c_j|\ \ll\ M^m\kappa^{-j}+\theta^m(j+1)^{-3/2}.
\end{equation}
\end{lemma}

\begin{proof}
The operator \(P_m\KK\) is compact on \(X_1\). Indeed \(\KK Y\) has
radius at least one, and \(|p_j|\ll a^{j-m}\) above \(m\), so
\(P_m\KK Y\) has radius at least \(1/a>M\), with norm bounds that are
uniform on bounded sets. By Fredholm theory it suffices to prove
injectivity with bounds.

Let \(\JJ_mY=Y_1\). We first claim
\begin{equation}\label{eq:outer}
 \|Y\|_M\ll\|Y_1\|_M+M^m\|Y\|_* .
\end{equation}
Otherwise there are \(m\to\infty\) and \(Y\) with \(\|Y\|_M=1\) and
\(\|Y_1\|_M+M^m\|Y\|_*\to0\).
Write \(Y=Y_1-P\mathcal AY-P\mathcal BY\). Then
\((P_m-I)\mathcal A\to0\) in operator norm on \(X_1\), because
by Lemma~\ref{le:slit} and the multiplier bounds
\(\sum_j|p_j-1|\kappa^{-j}M^j\ll m\max(a,M/\kappa)^m+(M/\kappa)^m\to0\).
Also \(\|P_m\mathcal BY\|_M\ll M^m\|Y\|_*\to0\) by summing \(M^j\) for
\(j\le m\) and \(M^m(aM)^{j-m}\) above. Hence
\(Y=-\mathcal AY+o(1)\) in \(X_1\). Since \(\mathcal A\) is compact into
\(X_1\), a subsequence converges to a limit \(Y_0\) of norm one. The limit
vanishes on \(V_*\) because \(\|Y\|_*\to0\). By the identity theorem
\(Y_0=0\), a contradiction.

Next, on \(V_*\),
\[
 \|(P_m-I)\KK Y\|_*\ll\theta^m\bigl(M^{-m}\|Y\|_M+\|Y\|_*\bigr).
\]
Indeed below \(m\) sum \(a^{m-j}(\rho/\kappa)^j\) for \(\mathcal A\) and
\(a^{m-j}\rho^j\) for \(\mathcal B\), and the other terms form
geometric tails. The strict choice of \(\theta\) absorbs the
factor \(m\).
Write \(Y+\KK Y=Y_1-(P_m-I)\KK Y\) and apply \((I+\KK)^{-1}\)
on \(V_*\) (Lemma~\ref{le:inner}). For large \(m\) the term
\(\theta^m\|Y\|_*\) is absorbed, and \eqref{eq:outer} gives
\begin{equation}\label{eq:inner-est}
 \|Y\|_*\ll\|Y_1\|_*+\theta^mM^{-m}\|Y_1\|_M .
\end{equation}
So \(\JJ_m\) is injective, hence invertible. Holomorphy in \(\zeta\)
follows from the local uniform convergence of the multipliers.
Apply \eqref{eq:outer} and \eqref{eq:inner-est} to \(Y_1=y^m\) and
\(Y_1=-Q\varrho\) to get the first two bounds.
For \(W-W_*\), apply \((I+\KK)^{-1}\) on \(V_*\) to
\(-(P_m-I)\KK W\), using the previous display.
Finally \eqref{eq:uniform} follows from Lemma~\ref{le:slit}, since
\(c_j=[\mathcal BW_*]_j\) and
\([\mathcal B(W-W_*)]_j\ll(j+1)^{-3/2}\theta^m\).
\end{proof}

\begin{corollary}\label{co:large}
For \(m\ge m_1\), \(s_m=1-\zeta+O(\theta^m)\), \(d_m^*=c_m+O(\theta^m)\)
and \(s_m'=-1+O(\theta^m)\) on the band. The function \(s_m\) has a single
zero \(\zeta_m=1+O(\theta^m)\), which is simple and real.
Moreover, uniformly in \(\zeta\) in the band,
\begin{align}
 U(1)&=1+O(\theta^m), & \EE U&=-2+O(\theta^m),\notag\\
 W(1)&=-Q\varrho(1)+\sum_{j\ge0}(1-p_j)c_j+O(\theta^m), &
 \EE Y_m&=-2W(1)+O(\theta^m).\label{eq:read}
\end{align}
\end{corollary}

\begin{proof}
The first bounds follow from \eqref{eq:uniform} with \(j=m\), since
\(M\theta^{-1}\kappa^{-1}<1\). The derivative bound follows by
Cauchy's estimate on a circle of radius \(1/10\).
For \eqref{eq:read}, write
\(U=y^m-\KK U-F\) with \(F=(P_m-I)\KK U\), and similarly for \(W\).
We have \(\KK Z(1)=0\) because \(u(1)=0\), and \(\KK Z(q)=2\varrho(q)Z(1)\)
because \(u(q)=1\). Evaluate at \(1\) and at \(q\).
By \eqref{eq:uniform} the sums
\(F(1)=\sum_j(p_j-1)[\KK U]_j\) and \(F(q)\) are \(O(\theta^m)\).
For this use \(a|p_j-1|\le a^{m-j+1}\) for \(j<m\)
and \(M\kappa^{-1}<\theta\).
At \(q\) the entire difference is \(O(\theta^m)\) since
\(a^j|p_j-1|\ll a^m\) and \(aM<1\).
For \(W\) the same computation gives the sum \(\sum(1-p_j)c_j\), which
converges absolutely because \(c_j=O(j^{-3/2})\).
\end{proof}

\subsection{The constant}

\begin{lemma}\label{le:jump}
Assume \(W_*(0)\ne0\). Then \(J(x)=\sqrt x\,j_0(x)\) with \(j_0\)
holomorphic at \(x=0\) and
\[
 j_0(0)=\frac{2W_*(0)}{\pi\sqrt\beta}\ne0 .
\]
Consequently \(c_m=\tfrac12C_*m^{-3/2}(1+O(1/m))\) with
\(C_*=2W_*(0)/\sqrt{\pi\beta}\).
\end{lemma}

\begin{proof}
On the upper bank \(u(e^x)=-i\tau\) with \(\tau=\sqrt{-h(e^x)}\).
Since \(h(1)=0\) and \(h'(1)=-\beta\), \(-h(e^x)=x\,g(x)\) with \(g\)
holomorphic and \(g(0)=\beta\). So \(\tau=\sqrt x\,\sqrt{g(x)}\).
The sum \(W_*(u)+W_*(-u)\) is an even holomorphic function of \(u\),
hence a holomorphic function of \(u^2=h(e^x)\), hence of \(x\).
Its value at \(x=0\) is \(2W_*(0)\).
Therefore \(J(x)=-\frac2\pi\tau\varrho(e^x)W_e\), with
\(W_e=\tfrac12(W_*(u)+W_*(-u))\), and at leading order
\(J(x)\sim-\frac2\pi\sqrt{\beta x}\,(-1/\beta)W_*(0)\).
This is the value of \(j_0(0)\).
Watson's lemma gives \(c_m=\Gamma(3/2)j_0(0)m^{-3/2}(1+O(1/m))\),
since the integral over \([\epsilon_0,\varepsilon]\) is exponentially
small. And \(2\Gamma(3/2)j_0(0)=C_*\).
\end{proof}

\begin{proposition}\label{pr:amplitude}
If \(W_*(0)\ne0\), then for all large \(m\) the amplitude defined by
\eqref{eq:amp} satisfies
\[
 \mathbf a_m=C_*\,q^{m-1}m^{-3/2}\bigl(1+O(1/m)\bigr),
\]
for both parities of \(m\). In particular \(\mathbf a_m\ne0\).
\end{proposition}

\begin{proof}
Insert Corollary~\ref{co:large} and Lemma~\ref{le:jump} in \eqref{eq:amp}:
\(d_m^*\EE U/s'=(c_m+O(\theta^m))(-2+O(\theta^m))/(-1+O(\theta^m))
=2c_m(1+O(1/m))\), because \(\theta^m=o(m^{-5/2})\).
\end{proof}

\subsection{The regular part}

The locations of the poles alone do not suffice for independence.
The function \(P_*(z)=\sum_{j\ge0}Q^j/(1-Q^jz)\) has simple poles at
all \(Q^{-j}\) and satisfies \(P_*(z)-QP_*(Qz)=1/(1-z)\).
We use the exact expression \eqref{eq:exact} away from the poles.
Put \(B_*=2Q\varrho(1)\ne0\) and
\[
 \mathcal L(x,\zeta)=\sum_{j\in\mathbb Z}\frac{e^{-jx}}{1-q^j/\zeta},
 \qquad 0<\operatorname{Re}x<\log(1/a).
\]

\begin{proposition}\label{pr:full}
Put \(\mathcal F(z)=zR(z)\). On each compact subset of
\(\{5/8<|\zeta|<8/5,\ \zeta\ne1\}\), uniformly as \(m\to\infty\),
\begin{equation}\label{eq:Lap}
 \mathcal F\bigl(q^{1-m}/\zeta\bigr)
 =-B_*+2\int_0^\varepsilon e^{-mx}J(x)\,\mathcal L(x,\zeta)\,dx+O(\theta^m).
\end{equation}
The estimate holds after any fixed number of \(\zeta\)-derivatives.
\end{proposition}

\begin{proof}
By \eqref{eq:exact}, \eqref{eq:read} and Corollary~\ref{co:large},
\[
 \mathcal F=2W(1)-2\frac{c_m}{1-\zeta}+O(\theta^m)
 =-B_*+2\sum_{j\ge0}(1-p_j)c_j-\frac{2c_m}{1-\zeta}+O(\theta^m),
\]
since \(\zeta\) stays at a positive distance from \(1\).
For \(j\ne m\), \(1-p_j=1/(1-q^{j-m}/\zeta)\). At \(j=m\) we have
\(1-p_m=1\), and \(1-1/(1-\zeta)=1/(1-1/\zeta)\).
So the \(j=m\) term also has the form \(1/(1-q^{j-m}/\zeta)\).
Insert \eqref{eq:jump} and shift the index by \(m\).
The jump integrals have summable bounds \(O((j+1)^{-3/2})\).
Adding the indices \(-i<-m\) to the shifted sum contributes
\(O(\sum_{i>m}a^i\kappa^{i-m})=O(a^m)\). This is \eqref{eq:Lap}.
Cauchy's formula on a slightly larger compact set gives the derivative
bounds.
\end{proof}
\section{The modes \(2\le m\le15\) by opposite triangular sweeps}\label{se:finite}

The contour estimate of Section~\ref{se:weighted} starts at \(m=16\). This
section treats the fourteen modes \(2\le m\le15\) together. For each of them
we find a real, algebraically simple eigenvalue in a short window and
determine the sign of its amplitude. That nothing else lies outside the
circle \(|\lambda|=1.6a^{15}\) is proved by counting in
Section~\ref{se:census}.

The idea is a choice of coordinate. Centered at the zero \(\psi\) of \(f\),
the two branches of \(T\) act on Taylor coefficients by triangular matrices
that point in opposite directions. One sweep in each direction gives an
approximate inverse of \(T-\lambda\) on the complement of one coordinate.
We then solve for a right and a left eigenvector with that coordinate fixed,
and read off three signs from the same pair of vectors.

\subsection{A coordinate in which the branches are triangular}

Put
\[
 x=\frac{\psi-t}{1.4},\qquad
 a(x)=\frac{(1-Q)\psi}{1.4}+Qx,\qquad
 b(x)=\frac{\psi-f(Q(\psi-1.4x))^2}{1.4} .
\]
These are the maps \(A\) and \(S\) of \eqref{eq:T} in the variable \(x\).
Since \(f(\psi)=0\) and \(f\circ S=qf\), the point \(\psi\) is fixed by
\(S\), so \(b(0)=0\). The two changes of sign cancel in the derivative, and
\(b'(x)=S'(t)\). Hence, for a function \(v\) of \(x\),
\begin{equation}\label{eq:Tx}
 (Tv)(x)=\frac{v(a(x))}{Q}+\frac{v(b(x))}{b'(x)} .
\end{equation}
The first summand maps \(x^j\) to a polynomial of degree \(j\), and the
second maps it to a series that starts at \(x^j\). In the monomial basis the
first summand is upper triangular and the second lower triangular. The input
\(1\) is the first basis vector \(e_0\), and evaluation at \(t=1\) is the row
\(h_e\) with entries \(((\psi-1)/1.4)^j\). By Proposition~\ref{pr:numbers},
\(|(\psi-1)/1.4|<.22\).

Let \(\mathcal A\) be the algebra of series \(v=\sum_jv_jx^j\) with
\(\|v\|=\sum_j|v_j|<\infty\). It consists of functions of \(t\) on the disk
\(|t-\psi|\le1.4\), which contains \([0,1]\) in its interior. Operators on
\(\mathcal A\) are measured by the largest column sum, rows by the largest
entry. We shall see in Section~\ref{su:sweepdata} that the coefficient sums of
\(a\) and \(b\) are below \(.577\).

\begin{lemma}\label{le:triangular}
The operator \eqref{eq:Tx} is compact on \(\mathcal A\). Restriction to
the smaller domain of \(X\) identifies the nonzero generalized eigenspaces of
\(T\) on \(\mathcal A\) with those of \(T\) on \(X\), and \(R(z)=h_e(I-zT)^{-1}e_0\).
\end{lemma}

\begin{proof}
Both \(a\) and \(b\) map the closed unit disk in \(x\) into the disk of
radius \(.577\). So the \(j\)th column of each summand has coefficient sum
at most a constant times \(.577^j\), and truncation after finitely many
columns converges in operator norm. This gives compactness. Both maps
preserve the real interval corresponding to \([0,1]\), since \(A\) and \(S\)
preserve \([0,1]\). By Schwarz's lemma in the hyperbolic metric of the unit
disk both maps are uniform contractions. As in the proof of
Lemma~\ref{le:spaces}, every word of length \(n\) in the two maps carries the
disk into a given neighborhood of \([0,1]\) once \(n\) is large. The argument
of that proof, with the invertible power \(T^n\) on each nonzero generalized
eigenspace, extends the generalized eigenvectors of \(T\) on \(X\) to
\(\mathcal A\). Restriction is injective by the identity theorem, and both
operators are compact, so the dimensions agree. Finally \(T^m1\) is the same
function in both spaces, so the two generating series of the values at
\(t=1\) agree near \(z=0\). Both sides are meromorphic in \(z\).
\end{proof}

\subsection{Polynomial approximations}\label{su:sweepdata}

The rest of the section works with explicit polynomials. Let \(P_f\) be the
profile polynomial of Proposition~\ref{pr:enclosure}. The contraction in the
proof of that proposition moves \(P_f\) by less than \(2.62\cdot10^{-24}\)
and has Lipschitz constant below \(4\cdot10^{-7}\). Since \(f\) is its fixed
point,
\[
 \|f-P_f\|_{\mathcal L(1,2.5)}<\frac{2.62\cdot10^{-24}}{1-4\cdot10^{-7}}<3\cdot10^{-24}.
\]
Let \(q_0\) be \(P_f(1)\) rounded to \(30\) decimal places, put
\(Q_0=q_0^2\), and let
\[
 c=.69283521707339115733368 .
\]
Direct substitution
gives \(|P_f(c)|<10^{-21}\). Since \(f'<-1\) on \([0,1]\), this gives
\(|\psi-c|<2\cdot10^{-21}\). Also \(|q-q_0|<4\cdot10^{-24}\).

All coefficients below are integers in units of \(10^{-38}\). Let \(a_0\) be
the polynomial \(a\) with \(c,Q_0\) in place of \(\psi,Q\). Let \(b_0\) be
\(-1/1.4\) times the square of \(P_f(Q_0(c-1.4x))\), with its constant term
removed, the inner and final coefficients being rounded. Put \(d_0=b_0'\),
and let \(M_0\) be the polynomial of degree \(95\) obtained by formal division
of \(1\) by \(d_0\). The computation of Section~\ref{su:ca1} checks
\begin{equation}\label{eq:branchdata}
 \|a_0\|<.576,\qquad \|b_0\|<.49,\qquad \|M_0\|<4.31,\qquad \|M_0d_0-1\|<10^{-34}.
\end{equation}

These polynomials are close to the true functions. The argument of \(f\) in
\(b\) has norm \(Q(\psi+1.4)<.34\), and its distance from \(Q_0(c-1.4x)\) is
below \(4\cdot10^{-22}\). The absolute coefficient sums of
\(P_f,P_f',P_f''\) at radius \(.34\) are below \(2,2,1\). The normalized
argument \((Q(\psi-1.4x)-1)/2.5\) of the profile error has norm below
\(.54\), so the derivative of the error contributes less than
\(3\cdot10^{-24}/(2.5\cdot.46^2)\). Hence \(f\) and \(f'\) composed with the
argument differ from their polynomial substitutes by less than \(10^{-21}\).
Squaring, and differentiating with \(b'=2Qf(Qt)f'(Qt)\), gives errors below
\(10^{-20}\) in \(a\), \(b\) and \(b'\). The true \(b\) has constant term zero,
so removing the constant term costs no more. Rounding costs less than
\(10^{-32}\). Since \(\|M_0b'-1\|<10^{-34}+4.31\cdot10^{-20}\), geometric
inversion gives \(\|1/b'-M_0\|<3\cdot10^{-19}\).

Let \(T_0\) be the matrix of the first \(96\) rows and columns of the
polynomial pullbacks \(Q_0^{-1}a_0^j\) and \(M_0b_0^j\), extended by zero. The
computation floors each coefficient after each multiplication in the quotient
by \(x^{96}\). Each column error from this flooring is below \(10^{-34}\). The
omitted high columns, and the omitted parts of the low columns, cost less than
\(10^{-22}\) per branch. For the low columns the computation compares the
total mass of the product of the absolute polynomials with the retained mass.
A difference of composed powers costs at most \(j(.577)^{j-1}\le1/(1-.577)\)
times the argument error. So
\begin{equation}\label{eq:TT0}
 \|T-T_0\|<10^{-17}.
\end{equation}

For the normalization of Theorem~\ref{th:census}\,(d) we also need the row
\(\chi_m\) that sends \(v\) to the coefficient of \(y^m\) in
\(\varrho(y)\,v((\psi-h(y))/1.4)\). By Lemma~\ref{le:conj} this is the
coefficient of \(y^m\) of \(v\) in the inverse coordinate. The row has
entries only in the columns \(j\le m\). It is computed from the first \(16\)
coefficients of the saved inverse proposal \(\hat h\) of
Section~\ref{su:ca1}. There the saved derivative has constant term exceeding
the sum of its other coefficients by more than \(.5\), and the normalized
argument with constant term removed has norm below \(.61\). The coefficient
error \(1.1\cdot10^{-15}\) of \(\hat h\) gives a derivative error below
\(16\cdot1.1\cdot10^{-15}\), and the formal reciprocal has residual below
\(10^{-34}\). By geometric division and differencing of powers, the entries of
the computed row differ from those of \(\chi_m\) by less than \(10^{-12}\).
The computed readout row agrees with \(h_e\) in its first \(96\) entries to
within \(10^{-19}\), by the bound on \(\psi-c\), and is zero beyond.

\subsection{The two-sided comparison}

Fix \(2\le m\le15\). Let \(t_0\) be the center of Table~\ref{ta:varin} for
\(m=2,4\), and \(q_0^{m-1}\) for the other \(m\), rounded to units of
\(10^{-38}\). Let \(\Pi^\perp\) delete the coordinate \(m\), and use it also
as the projection onto the other coordinates. Put \(\mathsf L=T_0-t_0\) and
\(\mathsf D=\Pi^\perp\mathsf L\Pi^\perp\) on the complement. On its finite
block write \(\mathsf D=\mathsf A+\mathsf B-\mathsf D_d\), with \(\mathsf A\)
lower triangular, \(\mathsf B\) upper triangular, and \(\mathsf D_d\) their
common diagonal. One sweep in each direction gives the trial inverse
\[
 \mathsf Z_0=\mathsf A^{-1}\mathsf D_d\mathsf B^{-1},\qquad
 \mathsf Z_{k+1}=\mathsf Z_k(2I-\mathsf D\mathsf Z_k).
\]
The defect of \(\mathsf Z_0\) is the cross term, because
\(\mathsf B\mathsf D_d^{-1}\mathsf A-\mathsf D=(\mathsf B-\mathsf D_d)\mathsf D_d^{-1}(\mathsf A-\mathsf D_d)\),
and each further step squares the defect. The computation takes eight steps
and floors the coefficients. Only the final tests below matter. On the tail
the complement of \(\mathsf L\) is \(-t_0I\), and we extend the trial inverse
\(\mathsf Z\) by \(-1/t_0\) there and by zero in row and column \(m\). Put
\(\mathsf P=t_0\mathsf Z\).

Let \(\mathbf v\) be the column with \(\mathbf v_m=1\) and
\(\Pi^\perp\mathbf v=-\mathsf Z\Pi^\perp T_0e_m\), and let \(\mathbf u\) be
the row with \(\mathbf u_m=1\) and \(\mathbf u\Pi^\perp=-e_m^tT_0\Pi^\perp\mathsf Z\),
both floored to the same units. Write \(\mathbf u_0\) for the first entry of
\(\mathbf u\) and \(f_0=(\mathsf L\mathbf v)_m\). The computation of
Section~\ref{su:ca1} checks the following comparisons, with the computed rows
in place of \(\chi_m\) and \(h_e\):
\begin{equation}\label{eq:sweepchecks}
\begin{gathered}
 |t_0|>10^{-6},\qquad
 \max(\|\mathsf D\mathsf Z-I\|,\|\mathsf Z\mathsf D-I\|)<10^{-18},\qquad
 \|\mathsf P\|<14,\\
 \|\Pi^\perp\mathsf L\mathbf v\|,\ \|\mathbf u\mathsf L\Pi^\perp\|<10^{-24},\qquad
 \|\mathbf v\|<6,\quad\|\mathbf u\|<3,\quad \mathbf u\mathbf v>.88,\\
 (-1)^m\mathbf u_0>7\cdot10^{-5},\qquad h_e\mathbf v>.00019,\qquad
 \|\mathsf Pe_0\|<14|\mathbf u_0|,\\
 \chi_m\mathbf v<-.00009,\qquad \|\chi_m\|<2.2|\chi_m\mathbf v| .
\end{gathered}
\end{equation}
For \(m\le5\) also \(|f_0|<10^{-14}\). For \(m\ge6\),
\begin{equation}\label{eq:sweepchecks2}
 |f_0/t_0|<.0034,\quad \mathbf u\mathbf v>.989,\quad
 \|\mathsf P\Pi^\perp\mathbf v\|<8,\quad
 \|\mathbf u\Pi^\perp\mathsf P\|<1.31,\quad
 \|h_e\Pi^\perp\mathsf P\|<2h_e\mathbf v .
\end{equation}
No proximity of a true eigenvalue to \(t_0\) is assumed in these tests.

\begin{proposition}\label{pr:finite}
Let \(2\le m\le15\). Let \(I_m\) be the real interval
\(|\lambda-t_0|\le10^{-12}\) for \(m\le5\), and
\(|\lambda-t_0|\le.004|t_0|\) for \(m\ge6\). Then \(I_m\) contains an
eigenvalue \(\lambda_m\) of \(T\). It is algebraically simple, and its
amplitude \(\mathbf a_m=[\Pi_{\lambda_m}1](1)\) is nonzero with the sign of
\((-1)^m\). For odd \(m\) the interval contains \(Q^{(m-1)/2}\). The
eigenfunction in the inverse coordinate can be normalized so that its
coefficient of \(y^m\) is one. The fourteen intervals are disjoint, and they
lie outside the circle \(|\lambda|=1.6a^{15}\).
\end{proposition}

\begin{proof}
Let \(\lambda\in I_m\). Put \(\alpha=(\lambda-t_0)/t_0\), \(\mathsf E=(T-T_0)/t_0\) and
\(\mathsf\Delta=\mathsf E-\alpha I\). By \eqref{eq:TT0} and
\(|t_0|>10^{-6}\), \(\|\mathsf E\|<10^{-11}\). For \(m\le5\) we have
\(|t_0|>.025\), so \(\|\mathsf E\|<4\cdot10^{-16}\) and
\(|\alpha|<4\cdot10^{-11}\).

\emph{The complement.} On the complement,
\(\Pi^\perp(T-\lambda)\Pi^\perp/t_0=\mathsf D/t_0+\Pi^\perp\mathsf\Delta\Pi^\perp\).
Both defects of \(\mathsf P\) against this operator are at most
\(10^{-18}+14\|\mathsf\Delta\|<.057\). So the compression is invertible, and
its inverse is \((I+\mathsf K_1)^{-1}\mathsf P\) or
\(\mathsf P(I+\mathsf K_2)^{-1}\) with \(\|\mathsf K_i\|<.057\). Solve for a
column \(\mathbf v+\delta\mathbf v\) and a row \(\mathbf u+\delta\mathbf u\),
with \(\delta\mathbf v\) and \(\delta\mathbf u\) zero in the coordinate \(m\),
such that \(\Pi^\perp(T-\lambda)(\mathbf v+\delta\mathbf v)=0\) and
\((\mathbf u+\delta\mathbf u)(T-\lambda)\Pi^\perp=0\). With
\(\mathbf r=\Pi^\perp\mathsf L\mathbf v/t_0\) and
\(\mathbf s=\mathbf u\mathsf L\Pi^\perp/t_0\) this means
\[
 \frac{\Pi^\perp(T-\lambda)\Pi^\perp}{t_0}\,\delta\mathbf v=-\mathbf r-\Pi^\perp\mathsf\Delta\mathbf v,\qquad
 \delta\mathbf u\,\frac{\Pi^\perp(T-\lambda)\Pi^\perp}{t_0}=-\mathbf s-\mathbf u\mathsf\Delta\Pi^\perp .
\]
Both are real for real \(\lambda\) and depend continuously on \(\lambda\).
By \eqref{eq:sweepchecks}, \(\|\mathbf r\|,\|\mathbf s\|<10^{-18}\). For
\(m\ge6\), splitting \(\mathsf\Delta=\mathsf E-\alpha I\) before applying
\(\mathsf P\), and using \eqref{eq:sweepchecks2},
\begin{gather*}
 \|\delta\mathbf v\|<\frac{.004\cdot8+14(10^{-18}+6\cdot10^{-11})}{.943}<.034,\\
 \|\delta\mathbf u\|<\frac{.004\cdot1.31+14(10^{-18}+3\cdot10^{-11})}{.943}<.0056 .
\end{gather*}
For \(m\le5\) the same inequalities with \(|\alpha|<4\cdot10^{-11}\) give
\(\|\delta\mathbf v\|,\|\delta\mathbf u\|<10^{-8}\). In both groups
\[
 (\mathbf u+\delta\mathbf u)(\mathbf v+\delta\mathbf v)\ge
 \mathbf u\mathbf v-3\|\delta\mathbf v\|-\|\delta\mathbf u\|(6+\|\delta\mathbf v\|)>.85 .
\]

\emph{Three signs.} Take \(m\ge6\). With the inverse in the order
\((I+\mathsf K_1)^{-1}\mathsf P\),
\[
 |\delta\mathbf u\,e_0|\le\frac{(\|\mathbf s\|+\|\mathbf u\|\|\mathsf\Delta\|)\|\mathsf Pe_0\|}{.943}
 <.18\,|\mathbf u_0| .
\]
With the inverse in the other order,
\(|h_e\delta\mathbf v|\le2h_e\mathbf v\cdot(10^{-18}+6\cdot.00400000001)/.943<.052\,h_e\mathbf v\).
The true readout row differs from the computed one by less than \(10^{-19}\)
in each entry, which is negligible against \(h_e\mathbf v>.00019\). Also
\(|\chi_m\delta\mathbf v|\le2.2\cdot.034\,|\chi_m\mathbf v|\), and the error of
the computed row costs at most \(10^{-12}\cdot6.034\), against
\(|\chi_m\mathbf v|>.00009\). For \(m\le5\) the corrections are below
\(10^{-8}\) and the same conclusions hold with room to spare. Hence, for
every \(\lambda\in I_m\),
\[
 (-1)^m(\mathbf u+\delta\mathbf u)e_0>0,\qquad
 h_e(\mathbf v+\delta\mathbf v)>0,\qquad
 \chi_m(\mathbf v+\delta\mathbf v)<0 .
\]

\emph{The eigenvalue.} Since \(\Pi^\perp(T-\lambda)(\mathbf v+\delta\mathbf v)=0\),
we have \((T-\lambda)(\mathbf v+\delta\mathbf v)=g\,e_m\) with
\[
 g=\mathbf u(T-\lambda)(\mathbf v+\delta\mathbf v)
 =f_0+\mathbf u\Pi^\perp\mathsf L\mathbf v+\mathbf u\mathsf L\Pi^\perp\delta\mathbf v
 +t_0\mathbf u\mathsf\Delta(\mathbf v+\delta\mathbf v).
\]
Let \(\lambda\) be an endpoint of \(I_m\). For \(m\ge6\) we have
\(\alpha=\pm.004\), and the term
\(-t_0\alpha\,\mathbf u(\mathbf v+\delta\mathbf v)\) has modulus above
\(.004(.989-3\cdot.034)|t_0|>.00354|t_0|\). The other terms, divided by
\(|t_0|\), total less than \(.0034+3\cdot10^{-18}+10^{-18}+3\cdot10^{-11}\cdot6.034<.003401\).
For \(m\le5\) the main term has modulus above \(.87\cdot10^{-12}\), and the
others total less than \(1.1\cdot10^{-14}\). So \(g\) is real on \(I_m\) and
changes sign between its endpoints. At a zero \(\lambda_m\) of \(g\), the
vector \(\mathbf v+\delta\mathbf v\) is an eigenvector. The row
\((\mathbf u+\delta\mathbf u)(T-\lambda_m)\) vanishes off the coordinate
\(m\), and its value there is zero, by testing against
\(\mathbf v+\delta\mathbf v\), whose coordinate \(m\) is one. So
\(\mathbf u+\delta\mathbf u\) is a left eigenvector.

\emph{Simplicity and the amplitude.} An eigenvector is determined by its
coordinate \(m\), since the compression to the complement is invertible. So
the kernel has dimension one. If \((T-\lambda_m)y=\mathbf v+\delta\mathbf v\),
then \((\mathbf u+\delta\mathbf u)(\mathbf v+\delta\mathbf v)=0\), which is
false. So there is no Jordan chain, and \(\lambda_m\) is algebraically simple
on \(\mathcal A\), hence on \(X\) by Lemma~\ref{le:triangular}. The Riesz
projection is the rank-one operator built from the two eigenvectors, and
the input is \(e_0\). By Lemma~\ref{le:principal} and
Lemma~\ref{le:triangular},
\[
 \mathbf a_m=\frac{(\mathbf u+\delta\mathbf u)e_0\cdot h_e(\mathbf v+\delta\mathbf v)}
 {(\mathbf u+\delta\mathbf u)(\mathbf v+\delta\mathbf v)} ,
\]
which has the sign of \((-1)^m\). The eigenfunction in the inverse coordinate
has coefficient \(\chi_m(\mathbf v+\delta\mathbf v)\ne0\) at \(y^m\), and we
divide by it.

\emph{The intervals.} For odd \(m\), \(Q^{(m-1)/2}\) lies in \(I_m\), because
\(|q-q_0|<4\cdot10^{-24}\). The intervals are disjoint, and the smallest
modulus is above \(.995a^{14}>1.6a^{15}\), by \(.3995<a<.3996\), the two
centers of Table~\ref{ta:varin}, and \(1.004a<.996\).
\end{proof}

The proof gives a uniform sign rule for the fourteen modes, and it does not
search for zeros of a projection. It still uses a finite spectral computation:
the two trial inverses, the two vectors and their pairings are checked on a
Taylor section of size \(96\). Neither the diagonal entries nor an abstract
invertibility statement controls these pairings, because the two triangular
flags point in opposite directions.

\subsection{Computer-assisted: the inverse of the profile and the sweeps}\label{su:ca1}

We describe what is checked and why it suffices. Two programs are used. The
program \texttt{cones5.js} computes the Taylor coefficients of the inverse
\(h\), of the slope \(\varrho\) and of the root \(u\), and writes the inverse
proposal \(\hat h\) to the file \texttt{tmp120.json} at scale \(10^{94}\). The
other numerical statements of Sections~\ref{se:finite} and~\ref{se:weighted}
read this file. The program \texttt{sweeps.py} checks
\eqref{eq:branchdata}, the polynomial column-tail bounds used in \eqref{eq:TT0}, and the tests \eqref{eq:sweepchecks},
\eqref{eq:sweepchecks2} for \(m=2,\dots,15\), with integers in units of
\(10^{-38}\) and exact fractions.

\emph{The inverse of the profile.} Let \(P_f\) be the 54-term profile
polynomial in Proposition~\ref{pr:enclosure}, and let
\(\hat h,\hat\varrho,\hat u\) be the inverse, slope and square-root proposals
obtained from it by the finite Newton calculations. Work in
\(A_r=\C[y]/(y^{120})\) with \(\|\sum c_jy^j\|_r=\sum_{j=0}^{119}|c_j|r^j\),
for \(r=1,7/4\). The checked bounds for \(\|\hat h\|_r\) are \(1.52,2.5\) and
for \(\|\hat h-1\|_r\) are \(1.2,2\), respectively. The residual
\(\|P_f(\hat h)-y\|_r\) is below \(10^{-50},10^{-35}\), respectively, and
\(\|1+.7P_f'(\hat h)\|_r\) is below \(.3,.6\).

Put \(\varepsilon=10^{-15}\) and take balls about \(\hat h\) of radii
\(\delta_1=1.1\cdot10^{-15}\) and \(\delta_{7/4}=2\cdot10^{-15}\). The
normalized argument \((Z-1)/2.5\) has norm below \(.81\) on both balls. The
profile coefficient bound gives \(\|(f-P_f)(Z)\|_r\le\varepsilon\) and
\(\|(f'-P_f')(Z)\|_r<4\varepsilon\), using \(j(.81)^{j-1}\le1/(1-.81)\). The
absolute-coefficient majorant of \(P_f''\) is below \(3\) at \(1.52+\delta_1\)
and below \(10\) at \(2.5+\delta_{7/4}\). Therefore the map
\(Z\mapsto Z+.7(f(Z)-y)\) has derivative norm below \(.31,.61\) on the
respective balls. Its displacement of \(\hat h\) is bounded by
\(.7(\varepsilon+\|P_f(\hat h)-y\|_r)\), which is below \((1-.31)\delta_1\) or
\((1-.61)\delta_{7/4}\), respectively. The fixed point is real by conjugation
and uniqueness, and its constant coefficient is the real zero \(\psi\). Formal
inversion at \(f'(\psi)\ne0\) identifies its coefficients through degree
\(119\) with those of \(h\). Thus the two inverse errors are at most
\(\delta_1,\delta_{7/4}\) in their respective quotient norms.

In the unit quotient \(\|\hat\varrho-P_f'(\hat h)\|_1<10^{-50}\), so the error
for \(\varrho=f'(h)\) is at most \(10^{-50}+3\delta_1+4\varepsilon<10^{-14}\).
The proposal \(\hat u\) has constant term above \(.83\),
\(\|\hat u^{-1}\|_1<16\) and \(\|\hat u^2-\hat h\|_1<10^{-50}\). On the ball
\(\|\mathsf w\|_1\le10^{-14}\), the correction map
\(\mathsf w\mapsto(2\hat u)^{-1}(h-\hat u^2-\mathsf w^2)\) maps the ball into
itself and has Lipschitz constant at most \(16\cdot10^{-14}\). The corrected
square root is real with positive constant coefficient, so the error for
\(u\) through degree \(119\) is at most \(10^{-14}\). The signed scale
\(q=f(1)\) differs from the computed center \(P_f(1)\) by at most
\(2\cdot10^{-15}\). Finally \(\|\hat h\|_1<1.517\), and the mixture gives the
full unit coefficient norm of \(h\) at most
\(1.517+\delta_1+.98(.4)^{119}/(1-.4)<1.52\).

For the coefficients from degree \(120\) on we use the mixture
\eqref{eq:mixture}. For \(n\ge1\) it gives
\(h_n=\int(\xi-1)\xi^{n-1}\,d\mu\), and since the support lies in
\((-.4,.4)\) and \(\mu\) has mass \(\psi<.7\),
\begin{equation}\label{eq:htail}
 |h_n|\le.98\,(.4)^{n-1}\qquad(n\ge1).
\end{equation}
On \(|y|\le1\) the full norm bound gives \(|u|<\sqrt{1.52}<1.24\).

\emph{The sweeps.} The program \texttt{sweeps.py} reads \(P_f\) from
\texttt{low5.js} and \(\hat h\) from \texttt{tmp120.json}. It forms
\(a_0,b_0,M_0\) and the columns of \(T_0\) in integer arithmetic, with the
tail masses of the columns computed by comparing the total and retained
absolute masses. It then forms the two triangular sweeps and the eight
squaring steps for each \(m\). The floating notation of the printed lines is
diagnostic. Every inequality of \eqref{eq:branchdata},
\eqref{eq:sweepchecks} and \eqref{eq:sweepchecks2} is an assertion on
integers. Among the printed values, the sign margin of \(\mathbf u_0\) is
smallest at \(m=15\), where \(|\mathbf u_0|\approx7.25\cdot10^{-5}\) against
the threshold \(7\cdot10^{-5}\). The saved output is
\texttt{sweeps.out}.
This ends the computer-assisted part of this section.
\section{The scalar tests for \(m\ge16\)}\label{se:weighted}

For large \(m\) the two scalar tests can be proved for all rows at once.
The multipliers \(P\) cannot see the part \((I-P)\KK Y\) of the equation.
We bound this part by an integral of \(\KK Y\) over a contour.
The bound is made \emph{before} the solution is extended from a local disk.
The same integral then bounds the solution on the contour itself.
The integral is split into three masses, and the three bounds are compared by a
\(3\times3\) matrix inequality. A dual vector of this matrix controls the sum
of the masses. This gives invertibility, the first decay rate in \(m\) and the
two tests. The leading term of \([\KK U]_m\) has a larger base than its
feedback. We integrate this term with its sign on a deformed contour. This
gives the final rate \(.823^m\).

\begin{proposition}\label{pr:weighted}
Let \(m\ge16\) and \(k=m-16\). For every \(\zeta\) in the band, \(\JJ_m\) is
invertible, and its inverse is holomorphic in \(\zeta\). On the band
\[
 |[\KK U]_m|<.0381\,(.823)^{k}.
\]
In particular \eqref{eq:A} holds. The zero \(\zeta_m\) of \(s\) is real and
satisfies \(|\zeta_m-1|<.0310\,(.823)^{k}\). The two scalar tests
\eqref{eq:scalar} hold, in the form \(U(q)>0\) and \([\KK W]_m<0\) at
\(\zeta_m\). The operator \(\JJ_m(t)=I+(P^0+t(P-P^0))\KK\) is invertible on the
band for every \(0\le t\le1\). Finally
\(\sup_{|y|\le1.77}|U(y)-y^m|=O(1.77^m\,.94^m)\) uniformly on the band, with an
absolute implied constant.
\end{proposition}

For \(m\ge16\) the real zero belongs to the real window
\(1/1.05\le\zeta\le1.05\), by \eqref{eq:zeta} and the band bound. So the real
line of \eqref{eq:dual} applies at the real zero. Section~\ref{se:finite}
treats every \(m\le15\).

The proof uses numerical inequalities of three kinds. The first kind concerns
the geometry of \(h\) and of the continued local solution. It is collected in
Lemma~\ref{le:geometry} and proved in Section~\ref{su:geomproof}, by real
convexity, the mixture, a two-step return on the slit and global polynomial
comparisons on the circle. The second kind is the local inverse and the
shifted inverses, certified in Section~\ref{su:ca4}. The third kind are closed
inequalities among rational numbers and elementary exponentials. Each is the
evaluation of a displayed formula at the stated constants. No mesh or search
enters any of them.

\subsection{Three masses and the kernel}\label{su:masses}

Let \(\Gamma\) consist of the circle \(|t|=2\) and the two banks of the slit
\([1,2]\), traversed as the boundary of the slit disk. The function \(h\)
continues to the slit disk by \eqref{eq:mixture}, since its singularities lie
outside the disk of radius \(2\). By the maximum principle \(|u|<1.65\) on the
slit disk, so \(\KK Y\) is analytic off the slit for \(Y\) in our space.
Split \(\Gamma\) into three pieces: the slit \(1\le s\le1.3\), the rest of
the slit \(1.3\le s\le2\), and the circle. Write \(n=(n_1,n_2,n_3)^t\) for the
integrals
\[
 n_i=\int_{\Gamma_i}|\KK Y(t)|\,|t|^{-m}\frac{|dt|}{2\pi|t|},
\]
with the following convention on the slit. The two banks carry the same
weight. So we take the difference of the values of \(\KK Y\) on the two banks
\emph{before} taking the absolute value. The difference is
\(\KK Y(s+i0)-\KK Y(s-i0)=2\varrho(s)\,u\,(Y(u)+Y(-u))\) with
\(u=u(s+i0)\), by \eqref{eq:jump}. Then \(|[\KK Y]_m|\le n_1+n_2+n_3\).

Let \(\JJ Y=\alpha y^m-\delta_{\rm src} Q\varrho\) with \(\alpha,\delta_{\rm src}\in\{0,1\}\). Put
\(F=(I-P)\KK Y\) and \(D=Y-\delta_{\rm src} W_*\), where the local solution \(W_*\) has been
continued by its equation along the inverse orbits that we use. Since
\((I+\KK)W_*=-Q\varrho\), we have
\begin{equation}\label{eq:YF}
 D+\KK D=\alpha y^m+F .
\end{equation}
We bound the contributions of \(D\) in terms of
\(z=(\alpha,n_1,n_2,n_3)^t\). Let \(\widetilde n_i\) be the masses of the
difference from the baseline \(\delta_{\rm src}W_*\), using paired jumps on the
slit and bounding the circle difference under the area mean below.

\emph{The multipliers.} Let \(D_l\) be a number that majorizes both
\(|1-p_{m-l}|\) and \(|p_{m+l}|\), for \(l\ge1\). On the band we take
\[
 D_l=\frac{1.6\,(.4)^l}{1-1.6\,(.4)^l}\quad(1\le l\le4),\qquad
 D_l=1.627\,(.4)^l\quad(l\ge5).
\]
On the real interval \(1/1.05\le\zeta\le1.05\) we take
\[
 D_l=\frac{1.05\,(.4)^l}{1-(-1)^l\,1.05\,(.4)^l}\quad(1\le l\le4),\qquad
 D_l=1.062\,(.4)^l\quad(l\ge5).
\]
These follow from Lemma~\ref{le:mult}. For \(l\ge5\) they use
\(1.6/(1-1.6(.4)^5)<1.627\) and \(1.05/(1-1.05(.4)^5)<1.062\). For real
\(\zeta\) the sign \((-1)^l\) appears because \(q^l\) has the sign of \((-1)^l\).
The multipliers of \(P^0+t(P-P^0)\) differ from those of \(P^0\) by at most
the same numbers, for every \(0\le t\le1\). So everything below applies to
\(\JJ_m(t)\) as well. The proof uses the multipliers only through \(D_l\).

Put
\[
 \Xi_{\rm ker}(w)=\sum_{l=1}^4D_lw^l+1.627\,\frac{(.4w)^5}{1-.4w}
\]
in the band, with \(1.062\) in place of \(1.627\) in the real case. Let
\(s_i=(1,1.3,2)\) and \(t_i=(1.3,2,2)\), so that \(s_i\le|t|\le t_i\) on the
piece \(i\).

\begin{lemma}\label{le:kernel}
Let \(L=(L_j)\) be a sequence of positive numbers that does not increase. For
\(0<x<1\) define the row \(\Phi^{(m)}(x;L)=(\Phi_0,\Phi_1,\Phi_2,\Phi_3)\) by
\begin{equation}\label{eq:Phi}
 \Phi_0=x^mL_m,\qquad
 \Phi_i=x^mL_m\Bigl(\frac1{1-x/s_i}+\Xi_{\rm ker}(x/s_i)\Bigr)
 +\sum_{l=1}^mD_l\,t_i^{\,l}\,x^{m-l}L_{m-l}.
\end{equation}
For \(|y|\le x\) we have \(|\alpha y^m+F(y)|\le\Phi^{(m)}(x;\mathbf1)\,z\), where
\(\mathbf1\) means \(L_j=1\) for all \(j\).
\end{lemma}

\begin{proof}
The coefficient \([\KK Y]_j\) is the integral of \(\KK Y(t)\,t^{-j-1}dt/2\pi i\)
over a small circle. Deform it to \(\Gamma\). Then
\(F=\sum_j(1-p_j)[\KK Y]_jy^j\) equals
\(\frac1{2\pi i}\int_\Gamma\KK Y(t)\,k(y/t)\,dt/t\), where with \(w=y/t\),
\[
 k(w)=\sum_{l=1}^m(1-p_{m-l})w^{m-l}
 +w^m\Bigl(\frac1{1-w}-\sum_{l\ge1}p_{m+l}w^l\Bigr).
\]
This holds first for \(|y|<1\). The integral continues \(F\) off the slit in
\(|y|<1.65\), as used below.
The coefficient of \(\alpha\) is \(|y|^m\le x^m\).
On the piece \(i\) we have \(|w|\le x/s_i\). The weight \(|t|^{-m}\) in the
definition of \(n_i\) turns \(|w|^{m-l}\) into \(|y|^{m-l}|t|^l\le x^{m-l}t_i^l\).
The first sum of \(k\) is then at most the sum in \eqref{eq:Phi}. The bracket
gives \(x^m(1/(1-x/s_i)+\sum_{l\ge1}D_l(x/s_i)^l)\). The sum of the
\(D_l(x/s_i)^l\) is at most \(\Xi_{\rm ker}(x/s_i)\). \end{proof}

The lower terms of \eqref{eq:Phi} are kept at their true lengths. For
\(l\ge5\) the sum is geometric. A block \(j=m-l\) from \(j_0\) to \(j_1\)
with constant \(L_j=L'\) contributes
\(c_*(.4t_i)^mL'\sum_{j=j_0}^{j_1}(x/(.4t_i))^j\), where \(c_*=1.627\) on the
band and \(c_*=1.062\) on the real window. This holds also when the ratio is one.
Write \(S_m\) for the sum in \eqref{eq:Phi}. We use it in the following
form.

\begin{lemma}\label{le:mono}
Let \(m\ge15\) and \(0<x<1\), and let \(L\) be one of the sequences of
Lemma~\ref{le:local} or \(\mathbf1\). Suppose that
\begin{equation}\label{eq:mono}
 (\theta-x)\sum_{j=0}^{10}L_j(x/.8)^j\ge.8\,L_0
\end{equation}
for some \(\theta\le1\). Then \(S_{m+1}\le\theta S_m\), and the row
\(\Phi^{(m)}(x;L)\) does not increase with \(m\). The condition holds with
\(\theta=1\) and also with \(\theta=.98\) for the following.
\begin{itemize}
\item \(L=\mathbf1\) and \(x=.36\), \(.4\), \(.8\), \(.94\). The left sides
with \(\theta=.98\) are \(1.1271\), \(1.1594\), \(1.98\) and \(1.1186\), against
\(.8\). These four values are rounded to four decimal places.
\item \(L\) the shifted bounds of Lemma~\ref{le:local} and \(x=.89\). Here the
terms \(j=0,\dots,9\) alone give more than \(3\) with \(\theta=1\) and more
than \(3.3\) with \(\theta=.98\), against \(.8L_0=2.48\).
\end{itemize}
\end{lemma}

\begin{proof}
For \(l\ge5\) we have \(D_l=1.627(.4)^l\) or \(1.062(.4)^l\). Since \(L\) does not
increase, \(S_{m+1}\le xS_m+L_0D_{m+1}t_i^{m+1}\). With \(c_*\) equal to the
constant \(1.627\) or \(1.062\), the last term is \(L_0c_*(.4t_i)^{m+1}\).
Further \(S_m\ge c_*(.4t_i)^m\sum_{j=0}^{10}L_j(x/.8)^j\). Indeed the terms
\(j=m-l\le10\) have \(l\ge5\) since \(m\ge15\), and \(x/(.4t_i)\ge x/.8\). So
\(S_{m+1}\le\theta S_m\) as soon as \(.4t_i\,L_0\le(\theta-x)\sum_{j\le10}L_j(x/.8)^j\),
and \(.4t_i\le.8\). The two statements about the values are evaluations of the
geometric sums. The other terms of \eqref{eq:Phi} decrease directly. The implication from
\eqref{eq:mono} to \(S_{m+1}\le\theta S_m\) is algebraic and holds for every
nonincreasing sequence \(L\) that satisfies \eqref{eq:mono}.
\end{proof}

\subsection{The local bound and the first return}

Let \(D_0=\{|y-.56|\le.33\}\) and let \(Z_0=(I+\KK)^{-1}\) on its coefficient
algebra. Put \(b=.89\) and \(c=.94\). In the variable \(X=(y-.56)/.33\)
multiplication by \(y/b=(56+33X)/89\) is a contraction. For \(j\ge0\) let
\(L_j\) be the norm of \(Z_0\) after multiplication by \((y/b)^j\),
restricted to elements of norm at most one. Section~\ref{su:ca4} verifies
\[
 L_j\le3.1,\ 1.62,\ 1.22,\ 1.06\quad\text{for } 0\le j<5,\ 5\le j<10,\
 10\le j<16,\ j\ge16 .
\]
It also verifies \(\|(u-.56)/.33\|_1<.882\), and that \(D_0\) is carried into
itself by \(u\).

\begin{lemma}\label{le:local}
For \(m\ge15\), on \(D_0\) the coefficient norm of \(D=Y-\delta_{\rm src} W_*\) is at
most \(Vz\), where \(V=\Phi^{(m)}(b;L)\) for the piecewise constant upper-bound
sequence \(L_j=3.1,\,1.62,\,1.22,\,1.06\) on the four ranges above. This is also
the sequence used in the monotonicity check of Lemma~\ref{le:mono}.
\end{lemma}

\begin{proof}
By \eqref{eq:YF} we have \(D=Z_0(\alpha y^m+F)\) on \(D_0\). Apply the proof of
Lemma~\ref{le:kernel} term by term in the coefficient norm. The coefficient norm
of \(y\) on \(D_0\) is \(b\). So \(y^{m-l}=b^{m-l}(y/b)^{m-l}\), and the
shifted inverse costs \(L_{m-l}\). The powers above \(m\) cost at most
\(L_m\), since \(L_j\) does not increase. The singular term is expanded in
nonnegative powers, and \(b/s_i<1\).
\end{proof}

Write \(\tau=\sqrt{-h(s)}\) for \(1\le s\le2\), so that \(u(s\pm i0)=\mp i\tau\).
The next lemma collects the geometric facts that we use. It is proved in
Section~\ref{su:geomproof}.

\begin{lemma}\label{le:geometry}
\begin{enumerate}
\item[(G1)] \(|\varrho|\le1/.599\) on \(|y|\le2\). On the slit
\(.61<-h'(s)<.66\) and \(\tau<.8\).
\item[(G2)] At the points \(y=\pm i\tau\) the image \(u(y)\) has modulus below
\(c=.94\). Either \(u(y)\in D_0\), or \(u(u(y))\in D_0\) and has modulus below
\(.55\).
\item[(G3)] For \(|t|=2\), the disk of radius \(.004\) about \(u(t)\) has
modulus below \(1.646\). From every point of this disk the next image has
modulus below \(.94\), and within two further images, each of modulus below
\(.94\), one reaches \(D_0\).
\item[(G4)] On the whole slit, with \(y=\pm i\tau\),
\[
 .105<-\operatorname{Re}W_*(y)<.12+1.7\tau^2 .
\]
\item[(G5)] The integrated absolute weight of the continued \(W_*\) on the
circle, in the sense used below, is at most \(5.3\).
\end{enumerate}
\end{lemma}

The first return of the slit is better than (G2) near the endpoint \(s=1\).
Put \(r=.178\), \(x=\log s\) and \(d\nu=(1-\xi)\,d\mu\).

\begin{lemma}\label{le:return}
For \(0\le x\le r\) we have \(\tau<.36\), \(u(\pm i\tau)\in D_0\) and
\(|2u\varrho|(\pm i\tau)<2.35\). For \(0\le x\le\log2\) we have
\(|2u\varrho|(\pm i\tau)<2.68\) and
\begin{equation}\label{eq:dens}
 \frac{2\tau\,|\varrho(s)|}{\pi}\le.85\,e^{.27x}\sqrt{x}.
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
 d_0=\int\frac{-\xi}{1+a\xi}\,d\mu=\frac{(1+a)^{-1}-\psi}{a},\qquad
 d_2=\int\frac{\xi^2}{(1+a\xi)^2}\,d\mu
 =\frac{2a-(1+a)^{-1}-(1+a)d_0}{a(1+a)} .
\]
The first identity is \(h(-a)=1\). For the second integrate
\((1-\xi)/(1+a\xi)^2=(1+a\xi)^{-1}-(1+a)\xi/(1+a\xi)^2\) against \(\mu\) and use
\(-h'(-a)=2a\). With the values of \(a\) and \(\psi\) of
Proposition~\ref{pr:numbers} this gives \(.05427<d_0<.05430\) and \(d_2<.0154\).
For the moments \(\nu_j=\int\xi^j\,d\nu\) we get
\[
 \nu_0=\psi+d_0-a\!\int\frac{\xi^2}{1+a\xi}\,d\mu>.740,\quad
 -\nu_1=d_0+\!\int\frac{\xi^2(1-a+a\xi)}{1+a\xi}\,d\mu<.066,\quad
 \nu_2<.016 .
\]
Indeed \(1+a\xi\le1.064\), \(1-a+a\xi<.665\), and
\((1-\xi)(1+a\xi)^2<1.03\) on the support, because the interior maximum of this
polynomial in \(\xi\) is at \((2a-1)/(3a)\). Since \(h'(y)=-\int(1-\xi y)^{-2}\,d\nu\)
and \((1-v)/(1+v)^2\ge1-3v\) for \(v\ge0\),
\[
 \operatorname{Re}(-h'(i\tau))\ge\nu_0-3\tau^2\nu_2>.740-.048\tau^2 .
\]
For \(x\le r\) we have \(\tau^2\le.66(e^r-1)<.129\) by \((G1)\), so \(\tau<.36\).
The mixture gives \(|h(i\tau)|\le\psi\sqrt{1+\tau^2}<.737\). From
\(h(y)=\psi-\int y/(1-\xi y)\,d\nu\) and one expansion of
\(\xi/(1+\xi^2\tau^2)\),
\[
 \operatorname{Re}h(i\tau)\ge\psi-.066\tau^2-.4\nu_2\tau^4>.684 .
\]
For \(v=|h(i\tau)|\) the squared distance of \(u(i\tau)\) to \(.56\) is
\(v+.56^2-1.12\sqrt{(v+\operatorname{Re}h(i\tau))/2}\), and this increases in
\(v\) in the range at hand. Substituting \(.737\) and \(.684\) gives a value
below \(.33^2\). So \(u(\pm i\tau)\in D_0\). The two weights follow from
\(|2u\varrho|=2|u|/|h'|\). For \(x\le r\) use \(|u|<\sqrt{.737}\) and
\(|h'|>.740-.048(.129)\). For all \(x\) use \(|u|<.94\) from (G2) and
\(|h'|>.740-.048(.64)\). This gives \(2.35\) and \(2.68\).

For \eqref{eq:dens} write \(\tau^2=-h(s)\le.66(e^x-1)\) and
\((e^x-1)/x\le e^{x/2+x^2/24}\le e^{.54x}\) for \(0\le x\le\log2\). The first
inequality compares the series for \(\sinh v/v\) and \(e^{v^2/6}\) at
\(v=x/2\), using \((2j+1)!\ge6^jj!\). Now \(2\sqrt{.66}/(.61\pi)<.85\) and
\(|\varrho|<1/.61\) on the slit.
\end{proof}

\subsection{The rows \(E\), \(N\) and the comparison matrix}\label{su:comparison}

Put \(G=\Phi^{(m)}(c;\mathbf1)\) and define two rows
\[
 E=\Phi^{(m)}(.36;\mathbf1)+2.35\,V,\qquad
 N=\Phi^{(m)}(.8;\mathbf1)+2.68\,(G+1.84\,V).
\]

\begin{lemma}\label{le:propagate}
For \(x\le r\) we have \(|D(\pm i\tau)|\le Ez\). For \(r<x\le\log2\) we have
\(|D(\pm i\tau)|\le Nz\).
\end{lemma}

\begin{proof}
At \(y=\pm i\tau\), \eqref{eq:YF} gives
\(D(y)=\alpha y^m+F(y)-2u(y)\varrho(y)D(u(y))\). The first two terms are at
most \(\Phi^{(m)}(\tau;\mathbf1)z\) by Lemma~\ref{le:kernel}, and
\(\tau<.36\), respectively \(\tau<.8\). For \(x\le r\) the point \(u(y)\) lies in
\(D_0\) by Lemma~\ref{le:return}. So \(|D(u(y))|\le Vz\) by Lemma~\ref{le:local}.
The weight is below \(2.35\). For \(x>r\), by (G2), either \(u(y)\in D_0\), or
\(u(y)\) has modulus below \(c\) and \(D(u(y))=\alpha u^m+F(u)-\KK D(u)\). The
first two terms are at most \(Gz\) by Lemma~\ref{le:kernel}. The last term has
weight \(2|u\varrho|<2(.55)/.599<1.84\) on a point of \(D_0\), so costs
at most \(1.84\,Vz\). The weight at \(y\) is below \(2.68\).
\end{proof}

From now on a row without an argument is evaluated at the cutoff
\(m_{\rm cut}=16\). We write \(\varpi=m_{\rm cut}-.27\), \(x_0=r=.178\), \(x_1=\log1.3\) and
\(x_2=\log2\). Note that \(.262<x_1<.2624\). Put
\[
 \omega^+(v)=.85\,\frac{e^{-\varpi v}}{\varpi}\Bigl(\sqrt v+\frac1{2\varpi\sqrt v}\Bigr),
 \qquad
 \omega^-(v)=.85\,\frac{e^{-\varpi v}}{\varpi}\sqrt v .
\]
The tangent line and the constant to the square root show that
\(\omega^-(v)\le\int_v^\infty.85e^{-\varpi x}\sqrt x\,dx\le\omega^+(v)\).
Both functions decrease for \(v\ge.262\). The integral of
\(.85\,e^{-\varpi x}\sqrt x\) over \([0,\infty)\) is at most
\(.85(.887)\varpi^{-3/2}\). So the integrals over \([0,x_0]\), \([x_0,x_1]\) and
\([x_1,x_2]\) are at most
\[
 .85(.887)\varpi^{-3/2}-\omega^-(x_0),\qquad
 \omega^+(x_0)-\omega^-(.2624),\qquad
 \omega^+(.262).
\]
They are bounds on disjoint intervals, and both subtractions use lower bounds
for the integrals that are removed. Let \(\ell_0,\ell_1,\ell_2\) be upper bounds
for these three expressions. Their values are in \eqref{eq:tab}.

The jump of \(\KK D\) is \(2\varrho(s)u(s+i0)(D(i\tau)+D(-i\tau))\). The measure
in \(n_i\) is \(e^{-mx}dx/2\pi\) at \(t=e^x\). So by \eqref{eq:dens} and
Lemma~\ref{le:propagate} the slit masses \(\widetilde n_1,\widetilde n_2\)
satisfy, for \(m\ge m_{\rm cut}\),
\begin{equation}\label{eq:slitrows}
 \widetilde n_1\le(\ell_0E+\ell_1N)z,\qquad \widetilde n_2\le\ell_2Nz .
\end{equation}

\emph{The circle.} By (G3) the disk of radius \(.004\) about \(u(t)\), for
\(|t|=2\), lies in \(|y|<1.646\). Replace \(Y(u(t))\) by its area mean over
this disk. This is legitimate because \(Y\) is analytic. Off the slit the
kernel formula continues to the disk by the identity theorem on the slit
domain, since \(.4(1.65)<1\). Let \(B_t\) be the larger of \(1.1\) and the upper
modulus in the disk. Use the angular weight
\(|2u(t)\varrho(t)|\,|dt|/(2\pi|t|)\). Let \(\iota_{\rm circ}\) be an upper bound for the
weighted integral of \((B_t/2)^{m_{\rm cut}}\). For the singular term of the kernel let
\(\iota_{{\rm circ},i}\) be the corresponding bound with the extra factor given by the disk
average of \(|1-y/t'|^{-1}\), uniformly in the source point \(t'\) of the piece
\(i\). The singularity is simple, so it is area integrable. At
\(m_{\rm cut}=16\) we may take \(\iota_{\rm circ}=.01571\),
\(\iota_{{\rm circ},1}=.060\), \(\iota_{{\rm circ},2}=.521\) and
\(\iota_{{\rm circ},3}=.074\), by Lemma~\ref{le:moments}. Since
\(B_t\le1.646\), every one of these integrals decreases at least by the factor
\(.823\) when the exponent increases by one.

The regular terms of the kernel on the disk have the majorant
\(B_t^m(1,X_1^{\rm circ},X_2^{\rm circ},X_3^{\rm circ})z\), where
\[
 X_i^{\rm circ}=\max_{x\in\{1.1,\,1.65\}}\{\Xi_{\rm ker}(t_i/x)+\Xi_{\rm ker}(x/s_i)\}.
\]
These two evaluations suffice, since the expression is convex in \(\log x\).
For the term \(\KK D\) of \eqref{eq:YF} at a point of the disk, the next
point has modulus below \(c\), and at most two more passages reach \(D_0\) by
(G3). The weight of each passage is at most \(2c/.599<3.15\). The outer weight
is at most \(2(1.65)/.599<5.52\). Hence the circle mass of the difference satisfies
\begin{equation}\label{eq:circrow}
 \begin{split}
 \widetilde n_3\le\Bigl[&\iota_{\rm circ}(1,X_1^{\rm circ},X_2^{\rm circ},X_3^{\rm circ})
 +(0,\iota_{{\rm circ},1},\iota_{{\rm circ},2},\iota_{{\rm circ},3})\\
 &+5.52\,(3.15)\,2^{-m_{\rm cut}}\{4.15\,G+3.15^2\,V\}\Bigr]z .
 \end{split}
\end{equation}
For \(\delta_{\rm src}=1\) the baseline on the circle is defined with the same area mean
of the continued \(W_*\), separately on each side of the cut. Only \(Y\) needs
the analytic mean value identity.

\emph{Constants.} At the cutoff \(16\), the constants of the slit integrals
and of the circle are as follows.
\begin{equation}\label{eq:tab}
\begin{array}{c|ccc|rrrr}
m_{\rm cut}&\ell_0&\ell_1&\ell_2&\iota_{\rm circ}&\iota_{{\rm circ},1}&\iota_{{\rm circ},2}&\iota_{{\rm circ},3}\\ \hline
16&.01070&.00119&.000504&.01571&.060&.521&.074
\end{array}
\end{equation}
At \(m_{\rm cut}=16\) the numbers \(E_0,N_0\) are below \(.3861\) and \(1.835\). As a
sample, the real rows at \(m_{\rm cut}=16\) are
\begin{gather*}
 V<(.16427,\,1.836,\,2.482,\,2.233),\quad
 G<(.37158,\,6.836,\,3.495,\,2.794),\\
 (X_1^{\rm circ},X_2^{\rm circ},X_3^{\rm circ})<(2.322,\,3.133,\,2.916).
\end{gather*}
In the band they are
\begin{gather*}
 V<(.16427,\,2.609,\,4.313,\,3.997),\quad
 G<(.37158,\,8.381,\,6.177,\,5.314),\\
 (X_1^{\rm circ},X_2^{\rm circ},X_3^{\rm circ})<(6.993,\,8.589,\,7.842).
\end{gather*}

\emph{The comparison.} Stack the right-hand row coefficients as
\([\mathbf p\mid M_{\rm cmp}]\). Here \(\mathbf p\) is the column of the
coefficients of \(\alpha\) and \(M_{\rm cmp}\) is the \(3\times3\) matrix of the
coefficients of \(n\). For \(\delta_{\rm src}=0\) this gives
\begin{equation}\label{eq:comp}
 n\le\alpha\,\mathbf p+M_{\rm cmp}n
\end{equation}
for \(n\). For \(\delta_{\rm src}=1\) the same right-hand side bounds
\(\widetilde n\), with \(n=n(W)\) on the right. The entries of \(M_{\rm cmp}\)
do not increase with \(m\ge m_{\rm cut}\). This is Lemma~\ref{le:mono} for the
slit rows with \(\theta=1\), and for the integrals in \eqref{eq:slitrows}, which
decrease with \(m\). In the circle row, \(\iota_{\rm circ}\) and \(\iota_{{\rm circ},i}\) decrease by the
factor \(.823\) and the last term has the factor \(2^{-m}\) with \(G,V\)
decreasing. The column \(\mathbf p\) can be multiplied by
\(.89^{m-m_{\rm cut}}\). Indeed the early powers have base at most \(.89\), the
late powers gain \(e^{-r(m-m_{\rm cut})}\) so that their base is at most
\(.94e^{-r}<.89\), and the circle bases are at most \(.823\). Write
\(\mathbf p_{\rm cut},M_{\rm cut}\) for the rows evaluated at the cutoff. At
\(m\ge m_{\rm cut}\) the comparison uses \(M_{\rm cmp}(m)\le M_{\rm cut}\) and
\(\mathbf p(m)\le.89^{m-m_{\rm cut}}\mathbf p_{\rm cut}\).

The comparisons that we need are the following. Let \(\mathbf e\) be a positive
row vector. The numbers in \eqref{eq:dual} are strict upper bounds for
\(\mathbf e\mathbf p_{\rm cut}\) and for the entries of
\(\mathbf eM_{\rm cut}\).
\begin{equation}\label{eq:dual}
\begin{array}{c|c|c|rrrr}
 m_{\rm cut}&\text{domain}&\mathbf e&\mathbf e\mathbf p_{\rm cut}&(\mathbf eM_{\rm cut})_1&(\mathbf eM_{\rm cut})_2&(\mathbf eM_{\rm cut})_3\\ \hline
 16&\text{band}&(1.5017,2.3565,1.5972)&.0381&.5016&1.3562&.5971\\
 16&\text{real}&(1.266,1.880,1.284)&.0310&.2659&.8796&.2838
\end{array}
\end{equation}
The real rows use the real interval \(1/1.05\le\zeta\le1.05\). These are
closed inequalities in the constants above. One way to reproduce each line
without forming a matrix is to evaluate
\[
 \begin{split}
 &e_1\ell_0E+(e_1\ell_1+e_2\ell_2)N\\
 &+e_3\Bigl[\iota_{\rm circ}(1,X_1^{\rm circ},X_2^{\rm circ},X_3^{\rm circ})
 +(0,\iota_{{\rm circ},1},\iota_{{\rm circ},2},\iota_{{\rm circ},3})\\
 &\qquad+5.52(3.15)2^{-m_{\rm cut}}(4.15G+3.15^2V)\Bigr]
 \end{split}
\]
for \(\mathbf e\mathbf p_{\rm cut}\), and the same expression with the \(i\)-th
column for \((\mathbf eM_{\rm cut})_i\), using \eqref{eq:Phi} with the four initial terms and the
geometric blocks. All decimals in the formulas are rational numbers. The
elementary exponential inequalities, here and below, may be checked for
\(0\le t\le5\) by bounding \(e^t\) between \(\sum_{j\le24}t^j/j!\) and this sum
plus \(t^{25}/(25!(1-t/26))\), and by taking reciprocals for negative exponents.
In each line of \eqref{eq:dual}
\begin{equation}\label{eq:supers}
 \mathbf eM_{\rm cut}+\mathbf1^t\le\mathbf e .
\end{equation}
The smallest slack in \eqref{eq:supers} exceeds \(.00012\) and occurs in the
first entry of the band line at \(16\).

\subsection{Invertibility and the first decay rate}\label{su:invert}

\emph{Invertibility.} Let \(m\ge16\) and let \(\zeta\) be in the band. Take
\(\alpha=\delta_{\rm src}=0\) and \(\JJ Y=0\). Then \(n\le M_{\rm cmp}n\le M_{\rm cut}n\) by \eqref{eq:comp},
with the band line of \eqref{eq:dual}. By \eqref{eq:supers}
\[
 \mathbf e n\le\mathbf eM_{\rm cut}n\le(\mathbf e-\mathbf1^t)n,
\]
so \(\mathbf1^tn\le0\) and \(n=0\). By the contour formula all Taylor
coefficients of \(\KK Y\) vanish. So \(\KK Y=0\), \(F=0\) and \(Y=0\) by
\eqref{eq:YF}. The same argument applies to \(\JJ_m(t)\). Hence \(\JJ_m(t)\)
is injective for every \(0\le t\le1\).

The operator \(P\KK\) is compact. Indeed the coefficients of \(\KK Y\) are
bounded for \(Y\) in the unit ball of the space of absolutely summable
Taylor series of radius \(1.7\). The multipliers \(p_j\) for \(j>m\) are
\(O(.4^{\,j-m})\), and \(.4(1.7)<1\). So the truncations of \(P\KK\) to
finitely many rows converge in operator norm. By the Fredholm alternative
\(\JJ_m(t)\) is invertible. The family is holomorphic in \(\zeta\) on a
neighborhood of the closed band, because the multipliers have no poles there.
Invertibility is an open condition, so \(\JJ_m^{-1}\) is holomorphic on the
band.

\emph{The first bound.} For \(U\) take \(\alpha=1\), \(\delta_{\rm src}=0\). The matrix
\(M_{\rm cut}\) is nonnegative and \eqref{eq:supers} shows that
\(I-M_{\rm cut}\) has a nonnegative inverse with
\(\mathbf1^t(I-M_{\rm cut})^{-1}\le\mathbf e\). Since
\(M_{\rm cmp}(m)\le M_{\rm cut}\), we get
\(n\le(I-M_{\rm cut})^{-1}\mathbf p(m)\), and
\begin{equation}\label{eq:first}
 |[\KK U]_m|\le\mathbf1^tn\le\mathbf e\mathbf p(m)
 \le\mathbf e\mathbf p_{\rm cut}\,(.89)^{m-m_{\rm cut}}.
\end{equation}
With the band line of \eqref{eq:dual} this gives
\(|[\KK U]_m|<.0381(.89)^{k}\) for \(m\ge16\). Since \(.0381<.9^{16}\) and \(.89<.9\),
\[
 .0381\,(.89)^{m-16}<\min(.2,\,.9^m),
\]
and \eqref{eq:A} holds. By Proposition~\ref{pr:elim}, \(s\) has exactly one
zero \(\zeta_m\) in the band. It is simple and real. At the zero
\(s(\zeta_m)=0\) means
\begin{equation}\label{eq:zeta}
 \zeta_m-1=[\KK U]_m(\zeta_m)
\end{equation}
exactly. So \(|\zeta_m-1|<.0381\), and \(1/1.05<\zeta_m<1.05\) for
\(m\ge16\). The real lines of \eqref{eq:dual} now apply to \([\KK U]_m(\zeta_m)\).
They give the weaker bound \(|\zeta_m-1|<.0310\,(.89)^k\) at once.
We sharpen the base from \(.89\) to \(.823\) in Section~\ref{su:signed}.

\subsection{The endpoint test \(U(q)>0\)}\label{su:endpoint}

Let \(m\ge16\). The zero \(\zeta_m\) is real and in the real window, by the
remark after Proposition~\ref{pr:weighted}. We use the real line of
\eqref{eq:dual}. As in \eqref{eq:first}, \(n=n(U)\le(I-M_{\rm cut})^{-1}\mathbf p(m)\),
and so \(\mathbf1^tn\le\mathbf e\mathbf p_{\rm cut}<.0310\). The rows at
\(m\) are bounded by the rows at the cutoff, by Lemma~\ref{le:mono}. Direct
substitution in \eqref{eq:Phi} at \(m=16\), with the real multipliers, gives
\begin{gather*}
 E_0<.3861,\quad \max_iE_i<5.89,\qquad N_0<1.835,\quad \max_iN_i<27.6,\\
 \Phi^{(16)}_0(.4;\mathbf1)<5\cdot10^{-7},\qquad \max_i\Phi^{(16)}_i(.4;\mathbf1)<.0598 .
\end{gather*}
Hence, with \(z=(1,n)^t\),
\[
 Ez<.3861+5.89(.0310)<.5687,\quad Nz<1.835+27.6(.0310)<2.69,\quad
 \Phi^{(16)}(.4;\mathbf1)z<.0019 .
\]
In particular \(|q^m+F(q)|<.0019\), since \(|q|<.4\).

At \(y=1\) we have \(\KK U(1)=0\), since \(u(1)=0\). So \(U(1)-1=F(1)\).
The regular factors of the kernel at \(y=1\) are at most \(\Xi_{\rm ker}(t_i)+\Xi_{\rm ker}(1/s_i)\),
and the singular factor on the circle is at most \(2\). Their combined cost is
below \((1.64,4.48,6.30)n\le6.30(.0310)<.1954\). On the slit the singular factor is
\((1-e^{-x})^{-1}\), which is at most \(1+1/x\), and at most \(7\) for
\(x\ge r\). With \(\varpi=15.73\), that is \(m_{\rm cut}=16\), the integrable
majorant gives
\[
 |U(1)-1|\le.1954
 +.85(.5687)\Bigl(\frac{1.773}{\sqrt\varpi}+\frac{.887}{\varpi^{3/2}}\Bigr)
 +7(2.69)\,\omega^+(r)<.45 .
\]
Here the second term is below \(.2230\) and the third below \(.0308\). The
majorant is integrable, so \(F(y)\to F(1)\) as \(y\to1\) radially. Hence
\(U(1)>.55\). At \(y=q\) we have \(u(q)=1\) and \(2\varrho(q)=-1/a\). So
\eqref{eq:YF} gives \(U(q)=q^m+F(q)+U(1)/a>.55/a-.0019>0\).

\subsection{The forcing test \([\KK W]_m<0\)}\label{su:forcing}

Take \(\alpha=0\) and \(\delta_{\rm src}=1\) at the real zero. Let \(b_1,b_2,b_3\) be the
absolute masses of the baseline contributions of \(W_*\), on the slit pieces
and on the circle with the averaged continuation, and put \(S=b_1+b_2\). On the
upper bank \(u=-i\tau\). Dividing the jump by \(2\pi i\) gives the signed density
\(-2\tau\varrho(s)\operatorname{Re}W_*(i\tau)/\pi\), and it is negative for
\(s>1\), by (G4) and \(\varrho<0\). So the baseline slit contributes exactly
\(-S\) to \([\KK W_*]_m\). Pairing the two banks is essential here.

In units of \(m^{-3/2}\), the following hold for every \(m\ge15\).
\begin{equation}\label{eq:forcing}
 m^{3/2}b_1>.066,\qquad m^{3/2}b_2<.024,\qquad m^{3/2}b_3<.0094 .
\end{equation}
Let \(T(\varpi)=e^{-.262\varpi}(.512+.98/\varpi)/\varpi\), the tangent bound for
the integral of \(e^{-\varpi x}\sqrt x\) over \([.262,\infty)\). For the first
piece use \(\tau\ge\sqrt{.61x}\), the lower envelope in (G4) and \(-h'<.66\).
This gives
\[
 m^{3/2}b_1\ge\frac{2(.105)\sqrt{.61}}{\pi(.66)}
 \bigl(.886-15^{3/2}\,T(15)\bigr)>.066 .
\]
For the second piece, \eqref{eq:dens} and the upper envelope give the
majorant \(.85\sqrt xe^{-(m-.27)x}(.12+1.122(e^x-1))\). After multiplication
by \(m^{3/2}\) this decreases pointwise for \(x\ge.262\) and \(m\ge15\), because
\(3/(2m)<.262\). It is enough to take \(m=15\). There we replace \(\sqrt x\) in
the positive integrand by the upper line \(.512+.98(x-.262)\) before
integrating. This gives
\[
 m^{3/2}b_2\le.85\,(15)^{3/2}\bigl\{1.122\,T(13.73)-1.002\,T(14.73)\bigr\}<.024 .
\]
For the circle \(b_3\le5.3\cdot2^{-m}\) by (G5), and \(m^{3/2}2^{-m}\)
decreases. Hence \(b_2/S<.024/(.066+.024)\) and \(b_3/S<.0094/.066\).

Let \(v'\) denote the three absolute masses of the difference of \(\KK W\) from
the baseline, with the circle difference bounded under the area mean. Then
\(n(W)\le b+v'\), with \(b=(b_1,b_2,b_3)^t\), and
\(v'\le M_{\rm cmp}(b+v')\le M_{\rm cut}(b+v')\) by \eqref{eq:comp}. Here
\(m\ge16\), and \(M_{\rm cut}\) and \(\mathbf e=(1.266,1.880,1.284)\) are the
real ones at \(m_{\rm cut}=16\). By \eqref{eq:supers}
\[
 \mathbf1^tv'\le\mathbf eM_{\rm cut}b\le(\mathbf e-\mathbf1^t)b,
\]
so
\[
 \mathbf1^tv'+b_3\le\mathbf eb-S=\Bigl(.266+.614\,\frac{b_2}S+1.284\,\frac{b_3}S\Bigr)S
 <\Bigl(.266+.614\,\frac{.024}{.090}+1.284\,\frac{.0094}{.066}\Bigr)S<S .
\]
The signed coefficient is therefore at most \(-S+b_3+\mathbf1^tv'<0\). So
\([\KK W]_m<0\). Together with \(U(q)>0\), the scalar tests \eqref{eq:scalar}
hold, since the numerator of the pole in \eqref{eq:exact} is
\([\KK W]_mU(q)/\varrho(q)\).

\subsection{The signed estimate and the rate \(.823^m\)}\label{su:signed}

The bound \eqref{eq:first} has the base \(.89\). The early slit incident term
has the larger base \(\eta=\sqrt{h(0)}=\sqrt\psi\), where \(.832<\eta<.8324\).
We bound its absolute mass first. Then we integrate it with its sign.

\emph{The incident term.} Let \(Z_0=(I+\KK)^{-1}\) on the local algebra, as
above. Since \(h(.56)=\int(1-.56)(1-.56\xi)^{-1}d\mu\) and
\(\int\xi\,d\mu=\psi-\nu_0<-.047\), \(\int\xi^2\,d\mu\le1.064^2d_2<.0175\), we get
\[
 h(.56)\le.44\Bigl(.69284-.56(.047)+\frac{.56^2(.0175)}{.91}\Bigr)<.545^2 .
\]
So \(u(.56)<.545\), and \(u(.56)-.56\) has a known sign. Therefore
\(\|u\|_1=\|u-.56\|_1+2u(.56)-.56<.33(.882)+1.09-.56<.822\).
The disk of radius \(1.44\) about \(.56\) lies in \(|y|\le2\). By
Cauchy's estimate \(\|\varrho\|_1\le1/[.599(1-.33/1.44)]\). Now
\(Z_0y^m=y^m-Z_0\KK y^m\), whence for \(v\in D_0\)
\[
 |(Z_0y^m)(v)|\le|v|^m+3.1\cdot2\|\varrho\|_1\|u\|_1^{m+1}\le|v|^m+11.1\,(.822)^m .
\]
For \(x\le r\) take \(v=u(\pm i\tau)\). By the mixture
\(|v|\le\eta(1+\tau^2)^{1/4}\le\eta e^{x/4}\). So for \(U\) the incident part
of \(U(\pm i\tau)\) is at most
\(.36^m+2.35\,(\eta^me^{mx/4}+11.1\,(.822)^m)\). Integrating against the density
\eqref{eq:dens}, up to infinity, shows that the part of \(n_1\) due to the
driving term is at most
\begin{equation}\label{eq:inc}
 \mathcal E(m)=.85(.887)\Bigl\{\frac{.36^m+2.35(11.1)(.822)^m}{(m-.27)^{3/2}}
 +\frac{2.35\,\eta^m}{(.75m-.27)^{3/2}}\Bigr\}.
\end{equation}
Only the response to \(\alpha y^m\) changes. We keep the matrix \(M_{\rm cmp}\) for all
feedback, including the part of \(F\) due to \(U\). All other terms of
\(\mathbf p\) have bases strictly below \(\eta\). So the sum of the absolute
masses of \(\KK U\) is \(O(\eta^m m^{-3/2})\) uniformly on the band.

For \(m=16+k\) put
\begin{equation}\label{eq:pk}
 \begin{aligned}
 \mathbf p_1(k)&=\mathcal E(m)+1.835(.00119)(.94e^{-r})^k,\\
 \mathbf p_2(k)&=1.835(.000504)(.94e^{-.262})^k,\\
 \mathbf p_3(k)&=.01571\,(.823)^k+.000842\,(.47)^k .
 \end{aligned}
\end{equation}
This is a valid driving column for \eqref{eq:comp}, using the early response
\eqref{eq:inc} and the original feedback. The late terms use \(N_0<1.835\) at
\(m_{\rm cut}=16\). The late slit integrals gain \(e^{-rk}\) and \(e^{-x_1k}\),
and the late rows gain \(.94^k\). In the third entry the extra term of
\eqref{eq:circrow} is below \(.000842\) at \(16\), and it gains at least
\(.47^k\). The estimate \(E_0<.3861\) is used in the convexity step below.

\emph{The feedback decays faster.} By Lemma~\ref{le:mono} with \(\theta=.98\),
the matrix of \eqref{eq:comp} at \(m=16+k\) is bounded entrywise by
\(.98^kM_{\rm cut}\), with \(M_{\rm cut}\) at \(m_{\rm cut}=16\). The circle
entries decay at least by \(.823\), and the slit integrals decrease. So
\(n\le\mathbf p(k)+.98^kM_{\rm cut}n\), and
\begin{equation}\label{eq:fb}
 \begin{split}
 .98^k\mathbf1^tM_{\rm cut}n&\le.98^k\mathbf1^tM_{\rm cut}(I-M_{\rm cut})^{-1}\mathbf p(k)\\
 &\le.98^k(\mathbf e-\mathbf1^t)\mathbf p(k).
 \end{split}
\end{equation}
The last step uses \(\mathbf1^t(I-M_{\rm cut})^{-1}\le\mathbf e\).

\emph{The signed integral.} On \(D_0\) write \(U=Z_0y^m+Z_0F\), and substitute
this at the first return in \eqref{eq:YF}. All contributions of \(F\) are
bounded by \eqref{eq:fb}. On the circle we keep \eqref{eq:circrow} unchanged,
with its driving column and its feedback separated. On the early banks
\(y=\pm i\tau\), \(x\le r\), the incident part of \(U(y)\) is
\[
 y^m-2u(y)\varrho(y)(Z_0y^m)(u(y)).
\]
By the identity for \(Z_0y^m\), the only term whose absolute bound in
\eqref{eq:inc} has a base above \(.823\) is \(-2u(y)\varrho(y)u(y)^m\). Let
\(S_m\) be its signed contribution to the coefficient \([\KK U]_m\). We
estimate \(S_m\) by deformation.

Let \(\vartheta(y)\) be the analytic function with \(h(\vartheta(y))=y^2\) and
\(\vartheta(0)=1\). It exists for \(|y|<.37\). Indeed the local inverse of \(h\)
continues along radial segments of length at most \(.37^2\) from \(0\), since
its derivative is at most \(1/.599<1.67\) as long as \(|\vartheta|<2\). The
displacement from \(1\) is less than \(.23\), so the continuation does not
stop, and univalence makes the branches agree. Moreover
\(\vartheta'(y)=2y\varrho(\vartheta(y))\). Let \(v_0=\sqrt{-h(e^r)}<.36\). The two
banks together run from \(iv_0\) to \(-iv_0\) in the \(y\)-plane. Substituting
\(t=\vartheta(y)\) in the contour integral gives
\begin{equation}\label{eq:S}
 S_m=-\frac4{\pi i}\int_{iv_0}^{-iv_0}
 y^2\varrho(\vartheta(y))^2\,\frac{u(y)\varrho(y)}{\vartheta(y)}
 \Bigl(\frac{u(y)}{\vartheta(y)}\Bigr)^m dy .
\end{equation}
There is no endpoint at \(0\). Replace the segment by the other three sides of
the rectangle with vertical side on \(\operatorname{Re}y=.06\). The integrand is
holomorphic on and inside the rectangle, because \(\operatorname{Re}h>0\) for
\(|y|<1\) and \(|y|<\sqrt{.06^2+.36^2}<.37\).

For \(y=z+iv\) with \(0\le z\le.06\) and \(|v|\le v_0\), put \(w=|v|\). Since
\(|1-\xi y|\ge1-.16z\), the mixture gives
\[
 |u(y)|\le.8324\,\frac{((1-z)^2+w^2)^{1/4}}{\sqrt{1-.16z}}<.865 .
\]
To compare \(\vartheta(y)\) with \(\vartheta(iv)\), join \(-v^2\) to \(y^2\) by a
segment in the inverse disk. This gives
\(|\vartheta(y)-\vartheta(iv)|\le1.67(z^2+2zw)\). Since
\(\vartheta(iv)\ge1+w^2/.66\), we have
\[
 .987<1+\frac{w^2}{.66}-.006012-.2004\,w\le|\vartheta(y)|
 \le1+1.67(.06^2+.36^2).
\]
On the horizontal sides \(\vartheta(iv)=e^r\), so \(|\vartheta(y)|>1.116\) and
\(|u/\vartheta|<.78\). On the vertical side, with \(\gamma_{\rm tail}=.823\),
\[
 |u(y)|\le.811+.230\,w^2,\qquad
 \gamma_{\rm tail}|\vartheta(y)|-|u(y)|\ge(w-.083)^2 .
\]
The first bound uses \((1+x)^{1/4}\le1+x/4\). The second follows by comparing the
three coefficients of the two quadratics in \(w\ge0\), which are all positive.
Since \(.98\,\gamma_{\rm tail}|\vartheta|<1\), the quotient is bounded on this side by
\(\gamma_{\rm tail}\exp(-.98(w-.083)^2)\).

The prefactor of \(y^2(u/\vartheta)^m\) in \eqref{eq:S} is at most
\(4(.865)/(\pi(.599)^3(.987))<5.3\). We extend the Gaussian on each half of the
vertical side to the whole real line. The horizontal sides have total length
\(.12\). This gives
\begin{equation}\label{eq:Sbound}
 |S_m|\le5.3\Bigl[2\gamma_{\rm tail}^m\sqrt{\frac\pi{.98\,m}}
 \Bigl(.06^2+.083^2+\frac1{1.96\,m}\Bigr)+.12\,(.36^2+.06^2)(.78)^m\Bigr].
\end{equation}

Let \(\mathbf p'(k)\) be \(\mathbf p(k)\) with the last summand of
\eqref{eq:inc}, namely \(.85(.887)\,2.35\,\eta^m/(.75m-.27)^{3/2}\), replaced by
the right side of \eqref{eq:Sbound}. The terms of the coefficient integral that
do not involve \(n\) are then bounded by \(\mathbf1^t\mathbf p'(k)\), and the
terms proportional to \(n\) by \eqref{eq:fb}. So
\begin{equation}\label{eq:final}
 |[\KK U]_m|\le\mathbf1^t\mathbf p'(k)+.98^k(\mathbf e-\mathbf1^t)\mathbf p(k).
\end{equation}
Here \eqref{eq:fb} still uses the unmodified column \(\mathbf p(k)\).

\emph{The constants.} For \(k\ge0\) put
\[
 \begin{aligned}
 \mathbf p^*_1(k)&=E_0(.89)^k\int_0^r.85\sqrt x\,e^{-(15.73+k)x}\,dx
 +N_0\ell_1(.94e^{-r})^k,\\
 \mathbf p^*_2(k)&=N_0\ell_2(.94e^{-.262})^k,\\
 \mathbf p^*_3(k)&=.01571\,\gamma_{\rm tail}^k+.000842\,(.47)^k .
 \end{aligned}
\]
Here \(E_0,N_0,\ell_1,\ell_2\) are the evaluated numbers at \(m_{\rm cut}=16\).
The column uses the evaluated \(E_0\) and \(N_0\), which are below \(.3861\) and
\(1.835\). By \eqref{eq:first}
we have \(|[\KK U]_m|\le\mathbf e\mathbf p^*(k)\) at integer \(k\). Every entry of
\(\gamma_{\rm tail}^{-k}\mathbf p^*(k)\) is convex in \(k\), being a positive sum or
integral of exponentials. At \(k=0\), the early integral is at most \(\ell_0\). Substitution with the
rounded circle entry \(.01571+.000842\) gives dual products below \(.038096\) on
the band and \(.030983\) on the real interval. At
\(k=20\), using the full gamma integral for the first integral, the four
normalized quantities
\[
 \gamma_{\rm tail}^{-20}\times(\text{the early term, the first late term, the second entry,
 the circle entry})
\]
are at most \(.00653\), \(.000887\), \(.000071\) and \(.015711\). For example
the first is at most \(.3861(.89/\gamma_{\rm tail})^{20}(.85)(.887)/(35.73)^{3/2}\). So the
dual product is below \(.0365\) on the band and \(.0298\) on the real interval.
By convexity
\[
 |[\KK U]_m|<.0381\,\gamma_{\rm tail}^k\ \text{(band)},\qquad
 \mathbf e_{\rm real}\mathbf p^*(k)<.0310\,\gamma_{\rm tail}^k\quad(0\le k\le20).
\]

For \(k\ge20\) we use \eqref{eq:final}. Divide it by \(\gamma_{\rm tail}^k\). Every summand
decreases or is constant, because \(.822<\gamma_{\rm tail}\) and \(.98\eta<.816<\gamma_{\rm tail}\),
and the other bases \(.36\), \(.94e^{-r}\), \(.94e^{-.262}\), \(.47\) and
\(.98\gamma_{\rm tail}\) are smaller. So it is enough to bound the normalized quantities at
\(k=20\), that is \(m=36\). There
\[
 \gamma_{\rm tail}^{-20}\mathcal E(36)<.00476,\qquad
 \frac{.85(.887)(.36^{36}+2.35(11.1)(.822)^{36})}{\gamma_{\rm tail}^{20}(35.73)^{3/2}}<.00391,
\]
and \(\gamma_{\rm tail}^{-20}|S_{36}|<.00346+.00055\). The normalized vertical and
horizontal bounds in \eqref{eq:Sbound} are below \(.00346\) and \(.00055\),
respectively. The bound \(\eta<.8324\) enters the calculation of
\(\mathcal E\) and of the feedback. With the last three quantities above they give
\(\gamma_{\rm tail}^{-20}\mathbf1^t\mathbf p'(20)<.0246\). The normalized feedback
\(\gamma_{\rm tail}^{-20}.98^{20}(\mathbf e-\mathbf1^t)\mathbf p(20)\) is below \(.0083\) on
the band and \(.0041\) on the real interval. Both totals are below the
constants in the proposition.

This proves \(|[\KK U]_m|<.0381\,\gamma_{\rm tail}^k\) on the band. The bound at the zero
now follows from \eqref{eq:zeta} and its real analogue. Indeed
\(\zeta_m\) is real and in the window, and at the zero
\(|\zeta_m-1|=|[\KK U]_m(\zeta_m)|<.0310\,\gamma_{\rm tail}^k\), by the real line at \(16\)
for \(k\le20\) and by \(.0246+.0041<.0310\) for \(k\ge20\).

\subsection{The eigenfunction}

We have \(U-y^m=-P\KK U\), so \([U-y^m]_j=-p_j[\KK U]_j\), and
\([\KK U]_j\) is the contour integral of \(\KK U\,t^{-j-1}dt/2\pi i\) over
\(\Gamma\). The multipliers satisfy \(|p_j|\le1/(1-.64)\) for \(j<m\) and
\(|p_{m+l}|\le(1.6/.36)(.4)^l\). So the sum of \(|p_j|(1.77/|t|)^j\)
is at most \(10(m+1)\max(1,(1.77/|t|)^m)\), by the geometric upper tail at the
ratio \(.4(1.77)=.708\). Hence
\[
 \sup_{|y|\le1.77}|U-y^m|\le10(m+1)\int_\Gamma|\KK U|\,
 \max\bigl(1,(1.77/|t|)^m\bigr)\frac{|dt|}{2\pi|t|}.
\]
On the slit the jump is taken before the absolute value, by the convention of
Subsection~\ref{su:masses}. We divide by \(1.77^m\) and estimate the three
pieces.

On the circle, \(n_3\) is bounded by the row \eqref{eq:circrow}. Its terms
\(\iota_{\rm circ}\) and \(\iota_{{\rm circ},i}\) scale by \(.823^{m-m_{\rm cut}}\), and its last term
has the factor \(2^{-m}\), with the other factors bounded. With
\(n=O(.89^m)\) from \eqref{eq:first} this gives \(n_3=O(.823^m)\). The weight
on the circle is \((2/1.77)^m\). So the circle contributes
\(O((m+1)(1.646/1.77)^m)\) after division by \(1.77^m\).
On the slit the weight is at most \(e^{-rm}\) for \(x\ge r\), and at most one
for \(x\le r\). By Lemma~\ref{le:propagate} the pointwise bounds of
\(D(\pm i\tau)\) are \(O(.89^m)\) for \(x\le r\), and \(O(.94^m)\) for \(x>r\)
since \(N\) has the base \(.94\). The paired-jump density is bounded by
\eqref{eq:dens}, and the feedback rows remain bounded. So the early and late bank terms are
\(O((m+1)(.89^m+(.94e^{-r})^m))\). All bases are strictly below \(.94\), and
they absorb the factor \(m+1\). The sum of the three pieces is \(O(.94^m)\)
with an absolute implied constant. This proves the last statement of
Proposition~\ref{pr:weighted}, and with it the proposition. \qed

\subsection{Proof of the geometry lemma}\label{su:geomproof}

We now prove Lemma~\ref{le:geometry}. Each part combines a structural
argument with finitely many inequalities among the saved coefficients
\(\hat h_j\) of the inverse (Section~\ref{su:ca1}), the saved polynomial of the
local solution (Section~\ref{su:ca4}) and explicit trial polynomials. These
inequalities are checked in exact rational arithmetic by the programs listed
in Section~\ref{su:ca2}.

\emph{Profile data.} The true coefficients \(h_j\) satisfy
\(\sum_{j<120}|h_j-\hat h_j|(7/4)^j\le2\cdot10^{-15}\) and
\(|h_j-\hat h_j|\le1.1\cdot10^{-15}\), by Section~\ref{su:ca1}. By
\eqref{eq:pick}, \(h_n=-\int\xi^{n-1}\,d\nu\) for \(n\ge1\). Since the support
lies in \([-a,Q]\subset(-.4,.4)\), this gives
\begin{equation}\label{eq:htail2}
 |h_{n+k}|\le.4^k\,|h_n|\quad(n\text{ odd}),\qquad
 |h_n|\le.4^{n-1}\nu_0,\quad \nu_0=-h_1<.75 .
\end{equation}
For odd \(n\) the coefficient \(h_n\) is minus an even moment, which is why the
first bound holds. For the polynomial \(h_{\le99}\) formed by the first \(100\)
saved coefficients, and for \(|t|\le2\), the derivatives of order
\(j=0,1,2\) of \(h-h_{\le99}\) are below \(10^{-6}\), \(10^{-5}\) and \(.01\).
Indeed the retained modes cost at most \(2\cdot10^{-15}(8/7)^{99}50^j\), and
by \eqref{eq:htail} the omitted ones cost at most
\(2.45\sum_{n\ge100}(n)_j(.8)^n/2^j\), where \((n)_j\) is the falling
factorial.

\emph{(G1) on the slit.} Put \(g=-h'\) on \([1,2]\). By \eqref{eq:pick},
\[
 g(s)=\int\frac{d\nu(\xi)}{(1-\xi s)^2},\qquad
 g''(s)=6\int\frac{\xi^2\,d\nu(\xi)}{(1-\xi s)^4}\ge0,
\]
and the denominators are positive since \(\xi\le Q<1/2\). The polynomial
gives \(g(2)>.6155-10^{-5}>.615\) and \(g'(2)<-.021+.01<0\). Since \(g'\) does
not decrease, \(g'<0\) on \([1,2]\), and \(g\) decreases. So
\(.615<g(s)\le g(1)=\beta<.655\) by Proposition~\ref{pr:numbers}. Also \(h\)
decreases on \([1,2]\), so \(\tau^2=-h(s)\le-h(2)<.63199+10^{-6}<.632<.8^2\).

\emph{(G1) on the circle.} Let \(D_j=(j+1)2^j\hat h_{j+1}\) for \(j<44\). On
\(|y|=2\), with \(y=2e^{i\theta}\) and \(x=(1+\cos\theta)/2\), the squared
modulus of \(\sum_jD_je^{ij\theta}\) is the polynomial
\[
 P_{\rm G1}(x)=\sum_{k=0}^{43}(2-\mathbf1_{k=0})\,T_k(2x-1)\sum_{j<44-k}D_jD_{j+k},
\]
where \(T_k\) are the Chebyshev polynomials of the first kind. Its Bernstein
coefficients of degree \(176\),
\(\sum_{j\le\min(i,43)}[x^j]P_{\rm G1}\binom ij/\binom{176}j\) for
\(0\le i\le176\), all exceed \(.36012\). Since the Bernstein basis polynomials
are nonnegative and sum to one, \(P_{\rm G1}>.36012\) on \([0,1]\), so the
truncated derivative has modulus above \(.60009\) on the circle. The retained
coefficient errors cost at most \(2\cdot10^{-15}\cdot44\cdot2^{43}/(7/4)^{44}<10^{-9}\).
By \eqref{eq:htail2} with \(n=45\), the omitted part of \(h'\) is at most
\[
 \bigl(|\hat h_{45}|+2\cdot10^{-15}(4/7)^{45}\bigr)2^{44}\sum_{k\ge0}(45+k)(.8)^k<.000018,
\]
the sum being \(245\). So \(|h'|>.60007\) on \(|y|=2\). The function \(h'\) has
no zeros in the disk, by univalence, and the maximum principle for \(1/h'\)
gives \(|\varrho|<1/.599\) on \(|y|\le2\).

\emph{(G2), the first image.} For \(y=\pm i\tau\) put \(v=\tau^2<.632\). The
mixture \eqref{eq:mixture} gives
\(|h(y)|\le\sqrt{1+v}\int(1+v\xi^2)^{-1/2}\,d\mu\), and \(v\xi^2<.632(.4)^2<.102\).
On \([0,.102]\) we have \((1+x)^{-1/2}\le1-.45x\), since after squaring this is
\(x(.1-.6975x+.2025x^2)\ge0\). Expanding the mixture,
\(h_0=\int d\mu\), \(h_1=\int(\xi-1)\,d\mu\) and \(h_2=\int(\xi^2-\xi)\,d\mu\),
so \(\int\xi^2\,d\mu=h_0+h_1+h_2>.012\). Hence
\(|h(y)|\le\sqrt{1+v}\,(.69284-.0054v)\). The square of this bound has
derivative with the sign of \(.69284-.0108-.0162v>0\), and at \(v=.632\) the
square is below \(.94^4\). So \(|u(y)|<.94\).

\emph{(G2), the second image.} The saved coefficients and the unit error give
\[
 h_2<.0614,\quad h_4>.00359,\quad h_6<.00031,\quad h_8>.000031,\quad -h_9<.000011 .
\]
Put \(z=y/q\) and \(v=|z|^2=\tau^2/Q<3.96\). By \eqref{eq:pick},
\(\operatorname{Re}h(z)=\psi+v\int\xi(1+v\xi^2)^{-1}\,d\nu\), and
\(\int\xi^{n-1}\,d\nu=-h_n\). Expand \(\xi/(1+v\xi^2)\) through \(\xi^5\). In
the integral the remainder is \(-v^3\) times
\(\int\xi^7(1+v\xi^2)^{-1}\,d\nu\le-h_8+.4v(-h_9)<0\), by subtracting
\(\xi^7\) and using \(|\xi|^9\le.4\xi^8\) and \(.4(3.96)(.000011)<.000031\).
Hence
\[
 \operatorname{Re}h(z)>.6928-.0614v+.00359v^2-.00031v^3>.486 .
\]
The cubic decreases on \([0,3.96]\), and its value at \(3.96\) exceeds \(.4867\).
By convexity and the values at the ends, \((1+x)^{-1/2}\le1-.33x\) on
\([0,.64]\), and \(v\xi^2<.64\). The mixture then gives
\(|h(z)|^2\le(1+v)(.69284-.33(.012)v)^2<2.275\), the bound increasing in \(v\).
So \(.486\le r=|h(z)|<1.51\).

The relation \(h(u(y))=Qh(z)\) holds near \(y=0\) by Lemma~\ref{le:conj}. It
continues along the segment, because \(u(y)\) stays in the unit disk and
\(h(z)\) stays in the right half-plane. Taking the root that is positive at
\(y=0\),
\begin{equation}\label{eq:tworeturn}
 u(u(y))=a\,u(z) .
\end{equation}
Its squared modulus is \(Qr<.1597(1.51)<.492^2\). Its squared distance to
\(.56\) is at most
\[
 .1597\,r+.56^2-1.12(.3995)\sqrt{(r+.486)/2},
\]
since \(\operatorname{Re}\sqrt{h(z)}=\sqrt{(r+\operatorname{Re}h(z))/2}\). This
is convex in \(r\), and it is below \(.108<.33^2\) at both ends. So
\(u(u(y))\in D_0\), with modulus below \(.492<.55\). This proves (G2).

\emph{(G3), the first image.} On \(|y|=\rho\) with \(\rho=2\), the squared
modulus of the kernel \((1-y)/(1-\xi y)\) is
\((1+\rho^2-2x)/(1+\xi^2\rho^2-2\xi x)\), with \(x=\operatorname{Re}y\). Its
derivative in \(x\) is
\(-2(1-\xi)(1-\rho^2\xi)/(1+\xi^2\rho^2-2\xi x)^2<0\), since \(\xi\le Q<.16\).
Every kernel is largest at \(y=-\rho\), where it is positive. So
\(\max_{|y|=\rho}|h|=h(-\rho)\). At \(\rho=2\) the polynomial gives
\(h(-2)<2.695\), so \(|u|+.004<\sqrt{2.695001}+.004<1.646\) on \(|t|=2\). This
preserves the base \(1.646/2=.823\).

\emph{(G3), the further images.} By conjugation it suffices to treat the
upper semicircle, \(t=2i(1+ix)/(1-ix)\) with \(-1\le x\le1\). There are
polynomials \(P_0,\dots,P_4\) of degree \(42\) in \(x\), with complex
coefficients in the Chebyshev basis, and an approximation \(\hat h_{\le80}\)
formed by the first \(81\) saved coefficients, such that on \([-1,1]\)
\begin{gather*}
 |(1-ix)P_0-2i(1+ix)|<10^{-12},\qquad
 |P_{j+1}^2-\hat h_{\le80}(P_j)|<10^{-9}\quad(0\le j<4),\\
 .6319<|P_1|^2<2.6943,\quad .387<|P_2|^2<.8766,\\
 .1641<|P_3|^2<.837,\quad .1641<|P_4|^2<.458,\\
 |P_4-.56|^2<.091,\quad \operatorname{Im}P_2>.30,\quad
 \operatorname{Re}P_3,\operatorname{Re}P_4>.30,\quad \operatorname{Re}P_1(1)>1 .
\end{gather*}
Polynomials \(D_j\) approximate \(\hat h_{\le80}'(P_j)\) within \(10^{-8}\), and
\(|D_j|^2<.531\) for \(j=1,2,3\). A real polynomial lies between its constant
coefficient plus or minus the sum of its other coefficients, and the moduli
for \(P_1,P_2\) are checked by Bernstein coefficients of degree \(240\).

For \(|y|\le2\) the function \(h\) differs from \(\hat h_{\le80}\) by less
than \(2\cdot10^{-7}\), and \(h'\) from its derivative by less than
\(7\cdot10^{-6}\). This uses the weighted error and, by \eqref{eq:htail2},
the tails \(.75\cdot2\cdot.8^{80}/(1-.8)\) and \(.75\cdot425\cdot.8^{80}\). On
\(|y|\le1.65\) both errors are below \(10^{-9}\), with \(.66\) in place of
\(.8\). On the radii \(2\), \(1.65\) and \(.94\) we have \(|h''|<1.7\), \(.73\)
and \(.28\), from the coefficient sums of \(\hat h_{\le80}''\) and the tail.

Put \(y_1=u(t)\). The residual gives \(|y_1-P_1|<10^{-6}\), where the root
close to \(P_1\) is the right one by continuity from \(x=1\), at which
\(t=-2\) and \(u(-2)>0\). Take a point of the disk of radius \(.004\) about
\(y_1\). The point \(y_1\) lies in the closed lower half-plane, and reflecting
the point into the lower half-plane does not increase its distance to
\(y_1\). Reflection commutes with \(h\) and \(u\), so it preserves all the
moduli below. A point \(w\) of the lower half-plane has
\(\operatorname{Im}h(w)\ge0\) by \eqref{eq:pick}, so \(u(w)\), which has
positive real part, lies in the closed first quadrant. Hence the next image is
the root near \(P_2\), because \(\operatorname{Im}P_2>.30\). The two
subsequent images are the roots near \(P_3\) and \(P_4\), because their real
parts are positive. We show that they lie in the disks about
\(P_1,\dots,P_4\) of radii
\[
 .004001,\quad .0024,\quad .0023,\quad .0022 .
\]
Let \(w\) be within \(\rho\) of \(P_j\). Then
\(|h(w)-P_{j+1}^2|\le.730\rho+.85\rho^2+3\cdot10^{-9}\), since
\(|h'(P_j)|<.730\). For \(|y-P_{j+1}|=\rho'\) we have
\(|y^2-P_{j+1}^2|\ge\rho'(2|P_{j+1}|-\rho')\). For the three successive pairs
\((\rho,\rho')\),
\[
 .730\rho+.85\rho^2+3\cdot10^{-9}<\rho'(2|P_{j+1}|-\rho'),
\]
by the lower bounds \(.622\), \(.405\), \(.405\) for \(|P_2|,|P_3|,|P_4|\). By
Rouch\'e's theorem exactly one root of \(y^2=h(w)\) lies in the disk of radius
\(\rho'\) about \(P_{j+1}\). The images then have moduli below
\(\sqrt{.8766}+.0024\), \(\sqrt{.837}+.0023\) and \(\sqrt{.458}+.0022\), all
below \(.94\), and the last has distance below \(\sqrt{.091}+.0022<.305\) from
\(.56\). So it lies in \(D_0\). This proves (G3). For the centers
\(u(t)\) themselves the same comparison works with the radii
\((1,2,3,4)\cdot10^{-6}\).

\emph{(G4).} Let \(|y|\le\sqrt{.632}\) on the imaginary axis and \(z=y/q\).
Iterating \(W_*=-Q\varrho-\KK W_*\) gives \(W_*=-Q\varrho+\KK(Q\varrho)+\KK^2W_*\).
By \eqref{eq:source}, \(\KK(Q\varrho)(y)=q\varrho(z)\). Differentiating
\eqref{eq:tworeturn} gives \((u\circ u)'(y)=-u'(z)\), and \(1/u'=2u\varrho\).
So the weight of \(\KK^2\) at \(y\) is \(-2u(z)\varrho(z)\), and
\begin{equation}\label{eq:paired}
 W_*(y)=-\frac{Q}{h'(y)}+\frac{-a-2u(z)\,W_*(a\,u(z))}{h'(z)} .
\end{equation}
Here \(W_*\) is continued by its equation along the segment, and the right
side uses \(W_*\) only at the point \(a\,u(z)=u(u(y))\in D_0\), where it is
the local solution of Section~\ref{su:ca4}. The intermediate value
\(W_*(u(y))\) does not appear.

Put \(A=.3995352805235\), let \(\hat h_{\le64}\) be formed by the saved
coefficients through degree \(64\), and let \(\hat d\) be its derivative.
Let \(w_0\) be the first \(17\) terms of the saved local solution, in the
variable \(X=(y-.56)/.33\). Parametrize \(z=2i\mathsf t\) with
\(-1\le\mathsf t\le1\), so that \(y=qz\). There are polynomials \(\mathsf X\)
and \(\mathsf Y\) of degree \(26\) in the basis \(i^jT_j(\mathsf t)\), with
real coefficients, such that, with \(p=.56+.33\mathsf X\),
\(d=\hat d(z)\) and \(b=\hat d(-Az)\),
\[
 \|p^2-A^2\hat h_{\le64}(z)\|<10^{-8},\qquad
 \|(\mathsf Yb+A^2)d+(A+2p\,w_0(\mathsf X)/A)\,b\|<.000012 .
\]
The norm is the sum of the absolute coefficients after the substitution
\(z=s-1/s\), \(|s|=1\), under which \(i^jT_j(\mathsf t)\) becomes
\((s^j+(-1)^js^{-j})/2\). It dominates the supremum on the segment. Also
\(\operatorname{Re}p>.332\), and the even coefficients of \(\mathsf Y\)
satisfy
\[
 \mathsf Y_{2j}\ge0\ (j\ge1),\qquad
 -.10869<\sum_j\mathsf Y_{2j}<-.10868,\qquad
 \sum_j2j^2\mathsf Y_{2j}<1.007 .
\]

These comparisons transfer to the true functions. On \(|z|\le2\), by
\eqref{eq:htail2} with \(n=65\), the omitted part of \(h'\) is below
\((|\hat h_{65}|+2\cdot10^{-15}(4/7)^{65})2^{64}(65\cdot5+20)<1.7\cdot10^{-7}\),
the retained derivative error is below \(10^{-9}\), and the function error is
below \(2\cdot10^{-8}\). On \(|y|\le.81\), \eqref{eq:pick} gives
\(|h''|\le2(.4)(.75)/(1-.4(.81))^3<2\). Since \(|a-A|<10^{-12}\), the errors of \(d\) and \(b\) against \(h'(z)\) and \(h'(y)\)
are below \(2\cdot10^{-7}\). Both denominators exceed \(.599\) in modulus by
(G1). The first comparison gives \(|p-a\,u(z)|<5\cdot10^{-8}\), after division
by \(|p+a\,u(z)|>.332\). So the error in \(\mathsf X\) is below
\(2\cdot10^{-7}\), and \(|\mathsf X|<1.001\). The coefficient sums of \(w_0\)
and \(w_0'\) at radius \(1.001\) are below \(1\) and \(.611\), the omitted
coefficients of the saved polynomial sum to less than \(.000025\), and the
local solution has error below \(1.7\cdot10^{-11}\). Hence
\(|w_0(\mathsf X)-W_*(a\,u(z))|<.000026\). Also
\(|p/A-u(z)|<2\cdot10^{-7}\) and \(|u(z)|<1.23\). Dividing the second
comparison by \(.599^2\) costs less than \(.000034\). Replacing the numerator
costs less than \(.000065\) before division. Replacing the two reciprocals
costs at most \((.16+3)\cdot2\cdot10^{-7}/.599^2\), and the scale less than
\(10^{-11}\). In all, \(|\mathsf Y-W_*(y)|<.00015\)
on the segment.

Finally \(i^{2j}T_{2j}(\mathsf t)=\cos(2j\arcsin\mathsf t)\), and
\(0\le1-\cos(2j\theta)\le2j^2\sin^2\theta\). The odd terms are imaginary. With
\(\mathsf t^2=\tau^2/(4a^2)\) this gives
\begin{equation}\label{eq:G4}
 .10853<-\operatorname{Re}W_*(\pm i\tau)<.10884+\frac{1.007\,\tau^2}{4Q}<.12+1.7\tau^2 .
\end{equation}
This proves (G4). The signed step uses all even coefficients together. It
needs neither a sampling of the slit nor a difference of two separately
estimated bank values.

\emph{(G5).} On the upper semicircle as above there are polynomials
\(B,W_1,\dots,W_4\) of degree \(50\) in \(x\), with squared moduli below
\(43\), \(5.68\), \(1.12\), \(.277\) and \(.243\), such that, with
\(.1596284403825\) in place of \(A^2\),
\[
 |D_jW_j+A^2+2P_{j+1}W_{j+1}|<2\cdot10^{-9}\quad(1\le j\le3),\qquad
 |D_0B-2P_1W_1|<2\cdot10^{-7}.
\]
Here \(D_0\) approximates \(\hat h_{\le80}'(P_0)\). At \(P_4\) the
polynomial \(W_4\) differs from the saved local solution at
\((P_4-.56)/.33\) by less than \(10^{-8}\), using \(40\) coefficients and the
remaining absolute mass. That argument has modulus below \(.92\). These are
the values of the continued \(W_*\) along the orbit of the centers, by
\eqref{eq:Wstar}: \(W_*\) at the first image is \(W_1\), and \(B\) is the
outer integrand \(2u\varrho W_*(u)\) at the center.

Along the orbit of the centers the error of \(W_4\) is below \(.000013\), by
the local solution error and the derivative sum of the saved polynomial. With
\(\epsilon_j=j\cdot10^{-6}\) the center errors, the errors \(e_j\) of
\(W_3,W_2,W_1\) satisfy
\[
 e_j\le\frac{2\cdot10^{-9}+(.73\epsilon_j+2\cdot10^{-8})|W_j|+2\epsilon_{j+1}|W_{j+1}|+2(.94)e_{j+1}}{.599},
\]
which gives \(.00006\), \(.00022\) and \(.0008\). So the error of \(B\) at the
center is below \(.005\), using the derivative error \(7\cdot10^{-6}+10^{-8}\)
and division by \(.599\).

To pass from the centers to the disks we differentiate the equation. From
\(h'W_*=-Q-2uW_*(u)\) and \(2uu'=h'\),
\[
 W_*'(y)=-W_*'(u(y))-\frac{W_*(u(y))}{u(y)}-\frac{h''(y)}{h'(y)}\,W_*(y).
\]
On the fourth disk the normalized coordinate has modulus below \(.925\). The
saved derivative sum and Cauchy's estimate for the solution error give
\(|W_*'|<3.1\) and \(|W_*|<.51\) there. On the third, second and first disks
we claim the derivative bounds \(5\), \(7\), \(12\) and the value bounds
\(.55\), \(1.09\), \(2.45\). With the lower bounds \(.402\), \(.402\), \(.619\)
for the next image and the bounds for \(|h''|\),
\[
 3.1+\frac{.51}{.402}+\frac{.28(.55)}{.599}<5,\qquad
 5+\frac{.55}{.402}+\frac{.28(1.09)}{.599}<7,\qquad
 7+\frac{1.09}{.619}+\frac{.73(2.45)}{.599}<12 .
\]
Start at the true center and continue along straight segments, of lengths at
most \(.002304\), \(.002402\) and \(.004002\). Multiplying by the derivative
bounds and adding the center values gives strictly less than the value bounds.
So the bounds hold up to the first exit, and hence on the whole disks.
Reflection preserves absolute values. Replacing the center by the disk
therefore costs at most \(12(.004)\cdot2(1.642)/.599<.264\) in the outer
weight.

The normalized angular measure on the circle, folded onto the upper
semicircle, is \(2\,dx/(\pi(1+x^2))\). With \(\mathsf g=(1-x^2)/2\in[0,1/2]\),
\[
 \frac1{1+x^2}=\frac{1/2}{1-\mathsf g}\le\frac12\sum_{j=0}^8\mathsf g^j+\mathsf g^9 .
\]
Multiplying by \(|B|^2\), integrating with \(\int_{-1}^1T_k=2/(1-k^2)\) for
even \(k\) and zero for odd \(k\), and multiplying by \(2/3.14\) gives less
than \(24.09\). By the Cauchy--Schwarz inequality the normalized absolute
integral is below \(\sqrt{24.09}+.005+.264<5.3\). This proves (G5), with the
area mean, including the disks that meet the cut. This completes the proof of
Lemma~\ref{le:geometry}.

\subsection{The circle moments}\label{su:moments}

It remains to bound the four circle integrals of \eqref{eq:tab}.

\begin{lemma}\label{le:moments}
At the exponent \(16\) the integrals of Section~\ref{su:comparison} satisfy
\(\iota_{\rm circ}<.01565\), \(\iota_{{\rm circ},1}<.060\),
\(\iota_{{\rm circ},2}<.495\) and \(\iota_{{\rm circ},3}<.0731\).
\end{lemma}

\begin{proof}
Use the parametrization and the polynomials \(P_1\), \(D_0\) of the proof of
(G3) and (G5). Put \(\mathsf r=|u(t)|\), \(\mathsf d=|h'(t)|\) and
\(\mathsf e=|u(t)-1.3|\). Before the floor \(1.1\) is imposed, the angular
density of \(\iota_{\rm circ}\) and two auxiliary densities are
\[
 \mathsf j=\frac{4\mathsf r}{\pi\mathsf d(1+x^2)}\Bigl(\frac{\mathsf r+.004}2\Bigr)^{16},\qquad
 \mathsf j_3=\frac{2\mathsf j}{1.996-\mathsf r},\qquad
 \mathsf j_1=\frac{1.3\mathsf j}{\mathsf e-.004} .
\]
For a source \(t'\) on the circle the disk average of \(|1-y/t'|^{-1}\) is at
most \(2/(1.996-\mathsf r)\), which gives \(\mathsf j_3\). The density
\(\mathsf j_1\) is used where \(\operatorname{Re}u(t)\ge1.3\).

There are real polynomials \(\mathsf R,\mathsf D,\mathsf E,\mathsf J,\mathsf J_3,\mathsf J_1\)
of degree \(64\) in \(x\) with
\[
 |\mathsf R^2-|P_1|^2|<10^{-9},\quad |\mathsf D^2-|D_0|^2|<10^{-8},\quad
 |\mathsf E^2-|P_1-1.3|^2|<10^{-9},
\]
and such that the three formulas for \(\mathsf j,\mathsf j_3,\mathsf j_1\),
with capitals substituted, the displayed denominators cleared and \(\pi\)
replaced by \(3.14159265358979\), hold within \(10^{-10}\). Bernstein
coefficients of degree \(180\), or \(320\) for \(\mathsf D\) and \(\mathsf J\),
give \(\mathsf R>.79\), \(\mathsf D>.6003\), \(\mathsf E>.34\),
\(0<\mathsf J<.03030\), and \(\mathsf R>1.21\) on \([0,1]\). Hence
\(|\mathsf R-\mathsf r|,|\mathsf E-\mathsf e|<2\cdot10^{-6}\) and
\(|\mathsf D-\mathsf d|<8\cdot10^{-6}\). Taking ratios of the positive
expressions,
\[
 \mathsf j\le1.0001\mathsf J+10^{-9},\qquad
 \mathsf j_3\le1.0001\mathsf J_3+10^{-8},\qquad
 \mathsf j_1\le1.0001\mathsf J_1+10^{-8}.
\]
Indeed the first relative factor is at most
\((1+.000002/.789)^{17}(1+.000008/.599)\) times the ratio of the two values of
\(\pi\), which is below \(1.000058\). In particular \(\mathsf j<.03031\).

The Chebyshev integration rule gives \(\int\mathsf J<.015516\),
\(\int\mathsf J_3<.072691\) and \(\int\mathsf J_1<.052292\). On \([-1,.5]\)
the integral of \(\mathsf J\) is below \(.002941\) and that of \(\mathsf J_1\)
is above \(.007193\), by the primitive \(T_{k+1}/(2k+2)-T_{k-1}/(2k-2)\) of
\(T_k\). The floor can only act where \(\mathsf r+.004<1.1\), hence only for
\(x<0\), which has angular probability \(1/2\). Its extra mass is below
\((1.1/.599)(.55)^{16}<.000129\). This gives \(\iota_{\rm circ}<.01565\) and
\(\iota_{{\rm circ},3}<.0731\), the floor costing at most \(2/.9\) times as much in
the latter. The floored mass on \([-1,.5]\) is below \(.003072\).

For \(\iota_{{\rm circ},1}\), Bernstein comparisons of degree \(180\) give
\(-\operatorname{Im}P_1>.437\) on \([-1,.5]\) and \(\operatorname{Re}P_1>1.41\)
on \([.5,1]\). On the first part the disk has distance above \(.432\) from the
real axis. On the second part its distance from \([1,1.3]\) is at least
\(\mathsf e-.004\). Hence
\[
 \iota_{{\rm circ},1}<\frac{1.3(.003072)}{.432}+1.0001(.052292-.007193)+10^{-8}<.060 .
\]

For \(\iota_{{\rm circ},2}\) the disk average matters. For a disk of radius
\(\mathsf b=.004\) whose center is at distance \(\mathsf D_*\) from the
source, the average of the reciprocal distance is at most \(2/\mathsf b\), by
integrating over concentric level sets. When \(\mathsf D_*>\mathsf b\) it is
also at most \(1/\sqrt{\mathsf D_*^2-\mathsf b^2}\). Indeed the angular mean
of the squared reciprocal distance on the circle of radius \(\rho\) about the
center is \(1/(\mathsf D_*^2-\rho^2)\), by the geometric series, and the
Cauchy--Schwarz inequality gives the claim. The source multiplier \(|t'|\) is
at most \(2\). The part \(x\le.5\) costs at most \(2(.003072)/.432\). Write
\(v=1-x\) on the rest. Bernstein comparisons of \(-\operatorname{Im}P_1\) with
\(.86v\) on \([.5,1]\) and with \(.97v\) on \([.85,1]\) give differences above
\(-10^{-7}\). So \(\mathsf D_*\ge.86v-.000002\) on the first interval and
\(\mathsf D_*\ge.97v-.000002\) on the second. On \(.15\le v\le.5\) we have
\(\sqrt{\mathsf D_*^2-\mathsf b^2}\ge.85v\), and this part costs less than
\(.03031(2/.85)\log(10/3)<.086\). For \(0\le v\le.15\) use the cap \(1000\)
until \(.97v-.000002=\mathsf b\), and then integrate the square-root bound.
The cost is below
\[
 \frac{.03031}{.97}\bigl\{4.002+2\operatorname{arcosh}(.1455/.004)\bigr\}<.394,
\]
using \(\operatorname{arcosh}w\le\log(2w)\). So \(\iota_{{\rm circ},2}<.495\).
\end{proof}

The four bounds are below the entries \(.01571\), \(.060\), \(.521\) and
\(.074\) of \eqref{eq:tab}. The comparison at \(16\) avoids the loss of a full
disk radius in the logarithmic integral.

\subsection{Computer-assisted: the polynomial comparisons}\label{su:ca2}

We describe what is checked by computer and why it suffices. Three programs
read the saved inverse \(\hat h\) of Section~\ref{su:ca1} and, where needed,
the saved local solution of Section~\ref{su:ca4}. They use exact fractions or
integers. Floating-point cosine projections only choose the trial
coefficients, and no truth value depends on their accuracy.

\emph{The program} \texttt{reductions.py} checks the scalar inequalities
used for Proposition~\ref{pr:numbers} and for the slit part of (G1), the first
image in (G2) and the first image in (G3): the values \(h(\pm2)\), \(h'(2)\),
\(h''(2)\), the moment \(h_0+h_1+h_2\), the unit norm of \(\hat h\), and the
three radius-two derivative errors of the profile data above.

\emph{The program} \texttt{comparisons.py} checks the five coefficient
inequalities for \(h_2,\dots,h_9\) of (G2), the Bernstein test of degree
\(176\) and the tail bound of (G1), and all the comparisons of (G4): the two
residual norms, \(\operatorname{Re}p>.332\), the three conditions on the even
coefficients of \(\mathsf Y\), the tails at \(65\) and \(17\) and the sums of
\(w_0,w_0'\) at \(1.001\). The program also checks further polynomial
comparisons for the local operator that this paper does not use.

\emph{The program} \texttt{circle\_return.py} checks, for (G3), the residuals
and modulus bounds of \(P_0,\dots,P_4\) and \(D_0,\dots,D_3\), with the
composition errors accumulated by the rule below; for (G5), the residuals and
squared moduli of \(B,W_1,\dots,W_4\), the comparison with the saved local
solution and the integral \(24.09\); and for Lemma~\ref{le:moments}, the
squared-modulus and density identities, the Bernstein bounds and the integrals.
Products of Laurent polynomials, with \(x=(s+s^{-1})/2\), are computed with
integers at scale \(10^{42}\) per real component. Each product coefficient
costs at most \(2\cdot10^{-42}\). In Horner composition the program adds this
cost and the exact discarded mass outside degrees \(\pm100\) to the previous
error times the radius bound \(2.001\), \(1.643\), \(.94\) or \(.92\) of the
argument. The bounds for \(P_j\) are established before they are used as
radii.

The saved outputs are \texttt{reductions.out}, \texttt{comparisons.out} and
\texttt{circle\_return.out}. The other numerical statements of this section
are closed inequalities: the slit columns \(\ell_0,\ell_1,\ell_2\) of
\eqref{eq:tab}, the entries of \eqref{eq:dual} and \eqref{eq:forcing}, the
constants of Lemma~\ref{le:return}, of the endpoint test and of
Section~\ref{su:signed}, and the sums and products displayed in
Sections~\ref{su:geomproof} and~\ref{su:moments}. Each is a finite evaluation
of a displayed formula at rational constants, together with elementary
exponential inequalities. No inverse of a block of Taylor rows of the
eigenvalue problem and no mesh is used in this section.
\section{Counting the eigenvalues}\label{se:census}

Section~\ref{se:weighted} locates exactly one eigenvalue in each band with
\(m\ge16\). Section~\ref{se:finite} produces a real, algebraically simple
eigenvalue in a short window for each \(2\le m\le15\), and
Section~\ref{se:setting} and Section~\ref{su:one} treat \(\delta\) and \(1\).
What remains is to show that nothing else exists, and that
the eigenvalues found are simple. We do this by counting the eigenvalues
outside the band \(m=16\). The count is by the winding number of a
determinant on the circle \(|\lambda|=\tfrac85a^{15}\).

\subsection{A winding number at \(m=16\)}

Let \(T_n\) be the compression of \(\mathcal T=\DD(I+\KK)\) to the first
\(n\) Taylor coefficients, in the space of
Section~\ref{se:inverse}, and let \(\JJ_n\) and \(U_n=\JJ_n^{-1}y^m\)
be the compressions of the operators of Section~\ref{se:elim}.

\begin{lemma}\label{le:det}
For \(\lambda=1/z=q^{m-1}\zeta\) with \(\zeta\ne1\),
\[
 \det(I-zT_n)=\prod_{j<n}(1-zq^{j-1})\;\det\JJ_n\;
 \frac{1-\zeta+[\KK U_n]_m}{1-\zeta}.
\]
\end{lemma}

\begin{proof}
We have \(I-zT_n=-z(T_n-\lambda)\) and, row by row,
\([(T-\lambda)Y]_j=q^{j-1}[(\Lambda+K)Y]_j\), with
\(\Lambda=\operatorname{diag}(1-\zeta q^{m-j})\).
Since \(-zq^{j-1}(1-\lambda q^{1-j})=1-zq^{j-1}\),
\(\det(I-zT_n)=\prod_j(1-zq^{j-1})\det(I+\Lambda^{-1}K_n)\).
Here \(\Lambda^{-1}\) has entries \(p_j\) except in position \(m\),
where it is \(\pi=1/(1-\zeta)\). So
\(I+\Lambda^{-1}K_n=\JJ_n+\pi e_me_m^TK_n\), a rank-one perturbation of
\(\JJ_n\). The matrix determinant lemma gives the factor
\(1+\pi e_m^TK_n\JJ_n^{-1}e_m=1+\pi[\KK U_n]_m\).
\end{proof}

\begin{proposition}\label{pr:count}
The operator \(T\) has exactly \(16\) eigenvalues, counted with algebraic
multiplicity, in \(|\lambda|>\frac85a^{15}\). None lies on the circle.
\end{proposition}

\begin{proof}
Let \(m=16\). Let \(z\) run once counterclockwise on
\(|z|=\rho_*=1/(\tfrac85a^{15})\), so that \(|\zeta|=8/5\). We count the zeros
of \(\det(I-zT_n)\) in \(|z|<\rho_*\) by the argument principle, for \(n\) large.

The first factor vanishes at \(z=q^{1-j}\), which lies inside the circle
exactly when \(1.6a^{16-j}<1\), that is for \(j\le15\). It
contributes sixteen zeros, for \(n>16\).

For the second factor, consider \(\JJ_n(t)=I+(P^0+t\Delta)K_n\),
\(0\le t\le1\), with \(\Delta=P-P^0\), on the circle. The multipliers
\(p^0_j+t\Delta_j\) differ from \(p^0_j\) by at most \(d_{|j-m|}\) in modulus, and
they vanish at \(j=m\). Proposition~\ref{pr:weighted} gives invertibility of
\(\JJ_m(t)\) throughout the homotopy on the band, in particular on the circle.
Hence \(\JJ(t)\) on the whole space is invertible for all \(t\in[0,1]\) and all
\(\zeta\) on the circle.
For \(t=0\) the matrix is constant in \(\zeta\), so its determinant has
winding zero.
The truncated operators converge to the full ones, uniformly on the
compact set of \((t,\zeta)\), in the norm of the space with weight \(1.7^j\).
Indeed \(\|\KK y^j\|\) on \(|y|\le1\) is at most \(6(1.24)^j\), and the
coefficients of \(\KK Y\) are bounded for \(Y\) in the space, so the section
omits input columns of operator norm \(O((1.24/1.7)^n)\) after smoothing.
The omitted rows are \(\sum_{j\ge n}|p_j|1.7^j=O(.68^n)\) times a bound for the coefficients of
\(\KK Y\). Hence \(\|\JJ(t,\zeta)-\JJ_n(t,\zeta)\|\to0\) uniformly. The inverses
\(\JJ(t,\zeta)^{-1}\) are bounded uniformly on the compact set, because
\(\JJ\) is continuous there and invertible at each point. So \(\JJ_n(t,\zeta)\)
is invertible for large \(n\), with uniformly bounded inverse, and then the
number \([\KK U_n]_m\) converges uniformly to \([\KK U]_m\). The determinant of
\(\JJ_n(t,\cdot)\) does not vanish on the circle for any \(t\), so its winding
number is independent of \(t\). It is zero at \(t=0\). Hence for all large \(n\)
the determinant of \(\JJ_n\) has winding zero.

The last factor has winding zero as well. Uniform convergence and
\(|[\KK U]_{16}|<.0381\) give \(|[\KK U_n]_{16}|<.04\) on the circle for all
sufficiently large \(n\). Since \(|1-\zeta|\ge.6\), the last factor stays in the
disk of radius \(1/15\) about \(1\) and has winding zero. So \(\det(I-zT_n)\) has exactly sixteen zeros inside, for \(n\) large.

Finally \(T_n\to T\) in operator norm by the same estimates, so the
Riesz projections of \(T_n\) on \(|\lambda|>\frac85a^{15}\) converge to that
of \(T\), and the ranks agree for large \(n\). The rank of the Riesz
projection of \(T_n\) outside is the number of zeros of
\(\det(I-zT_n)\) inside the \(z\)-circle.
\end{proof}

\subsection{Proof of Theorem~\ref{th:census}}

\emph{Sixteen eigenvalues.} By Proposition~\ref{pr:count} there are exactly
sixteen eigenvalues of modulus above \(1.6a^{15}\), counted with
algebraic multiplicity. We exhibit sixteen distinct ones. They are \(\delta\),
\(1\), and for each \(2\le m\le15\) the eigenvalue \(\lambda_m\) of
Proposition~\ref{pr:finite} in the interval \(I_m\). The numbers \(\delta\) and
\(1\) are eigenvalues by Proposition~\ref{pr:spectral}. The intervals \(I_m\)
are disjoint and lie outside the circle, by Proposition~\ref{pr:finite}, and
they lie in \(|\lambda|<.17<1\). So these sixteen are all the eigenvalues of
modulus above \(1.6a^{15}\), each is algebraically simple, and each is real.
For odd \(m\) the interval \(I_m\) contains the eigenvalue \(Q^{(m-1)/2}\) of
\eqref{eq:modes}, so \(\lambda_m=Q^{(m-1)/2}\). For even \(m\) the interval
lies in the negative axis, so \(\lambda_m<0\). In particular
\(\lambda_3=Q\), \(\lambda_5=Q^2\), and \(\lambda_2,\lambda_4\) lie in the
intervals of Table~\ref{ta:varin}. For \(6\le m\le15\),
\(|\lambda_m/q^{m-1}-1|<.005\), since \(|\lambda_m-t_0|\le.004|t_0|\) and
\(t_0\) differs from \(q^{m-1}\) by a relative amount below \(10^{-20}\).

\emph{The remaining spectrum.} Let \(m\ge16\). Proposition~\ref{pr:weighted} proves
\eqref{eq:A} throughout the band and \eqref{eq:scalar} at the real zero
\(\zeta_m\). Proposition~\ref{pr:elim} gives the unique real, algebraically
simple eigenvalue \(\lambda_m=q^{m-1}\zeta_m\) in the annulus
\((5/8)a^{m-1}\le|\lambda|\le(8/5)a^{m-1}\), and \eqref{eq:amp} gives
\(\mathbf a_m\ne0\). The weighted bound at \(\zeta_m\) gives
\(|\lambda_m/q^{m-1}-1|<.0310\,(.823)^{m-16}\). For \(6\le m\le15\) the annulus
of index \(m\) is \((5/8)a^{m-1}\le|\lambda|\le(8/5)a^{m-1}\). It contains \(\lambda_m\) and no other
eigenvalue. To see this, sort the other eigenvalues into four groups.
The first group is \(\lambda_{m'}\) with \(m'>m\) and \(m'\le15\). Their moduli are at most
\(1.005a^m<(5/8)a^{m-1}\), since \(1.005a<.42\). The second group is \(\lambda_{m'}\) with \(6\le m'<m\).
Their moduli are at least \(.995a^{m-2}>1.6a^{m-1}\), since \(.995>1.6a\). The third group is
\(\delta\), \(1\), \(Q\), \(Q^2\), \(\lambda_2\), \(\lambda_4\). Their moduli are at least
\(Q^2>.0254\), which exceeds \(1.6a^{5}<.0164\). The fourth group is the
eigenvalues \(\lambda_{m'}\) with \(m'\ge16\). Their moduli are at most
\(1.08a^{15}<(5/8)a^{14}\), since \(1.08a<.44<5/8\).
So for every \(m\ge6\) the closed annulus of index \(m\) contains exactly
one eigenvalue, namely \(\lambda_m\).
The annuli of consecutive indices overlap, since
\((5/8)^2<a\). So the nonzero eigenvalues of modulus at most
\(1.6a^{15}\) are exactly \(\{\lambda_m:m\ge16\}\), and all eigenvalues of
\(T\) other than \(\delta\), \(1\), \(Q\), \(Q^2\), \(\lambda_2\) and
\(\lambda_4\) are the \(\lambda_m\), \(m\ge6\). For odd \(m\) the
eigenvalue \(\lambda_m\) equals \(Q^{(m-1)/2}\), by uniqueness in the annulus
and \eqref{eq:modes}. For even \(m\) it is negative.
This proves parts (a) apart from visibility, (b), and (c).

\emph{The count above \(1.6a^9\).} Of the sixteen eigenvalues,
exactly ten have modulus above \(1.6a^9\). They are \(\delta\), \(1\),
\(Q\), \(Q^2\), \(\lambda_2\), \(\lambda_4\) and \(\lambda_6,\dots,\lambda_9\),
since \(|\lambda_{10}|<1.005a^9\) and \(|\lambda_9|>.995a^8>1.6a^9\). Counting also
\(\lambda_{10}\), eleven eigenvalues have modulus above \((5/8)a^9\).
The extra one is \(\lambda_{10}\), because the annulus of index \(10\)
contains no other.

\emph{Visibility and the pole set.}
The eigenvalue \(\delta\) is visible by Proposition~\ref{pr:expanding}, and
\(1\) by Proposition~\ref{pr:one}. For \(2\le m\le15\) the eigenvalue
\(\lambda_m\) is visible by Proposition~\ref{pr:finite}. For \(m\ge16\)
visibility is Proposition~\ref{pr:elim}\,(d). The poles of \(R\) are among the
reciprocals of eigenvalues (Lemma~\ref{le:principal}), all poles are simple,
and every nonzero eigenvalue is visible. This is \eqref{eq:poles} and part (a).
In particular \(Q=\lambda_3\) is algebraically simple and \([\Pi_Q1](1)\ne0\).
So the constant \(1\) is not in the range of \(T-Q\), which is the kernel of
\(\Pi_Q\). Hence every \(v\in X\) for which \((T-Q)v\) is a constant function is a
multiple of the eigenfunction \(V_1\) of \eqref{eq:modes}.

\emph{The eigenfunctions and the amplitudes.}
Part (d) is Proposition~\ref{pr:weighted} for \(m\ge16\). For \(6\le m\le15\)
the function \(U_m\) exists by Proposition~\ref{pr:finite}, and no explicit
constant is claimed for those finitely many \(m\). The physical form is
\(U_m(f(t))/f'(t)\) by Lemma~\ref{le:conj}. Part (e): the bounds for
\(W_*(0)\) are Proposition~\ref{pr:W0}, and Proposition~\ref{pr:amplitude}
gives the asymptotics. The amplitude at \(1/\delta\) is positive by
Proposition~\ref{pr:expanding}, and the amplitude at \(1\) by
Proposition~\ref{pr:one}. For \(2\le m\le15\) the sign of \(\mathbf a_m\) is
\((-1)^m\) by Proposition~\ref{pr:finite}. For \(m\ge16\) use \eqref{eq:amp}.
The function \(s(\zeta)=1-\zeta+[\KK U]_m\) is positive at \(\zeta=.8\) and
negative at \(\zeta=1.2\), by the band bound of Proposition~\ref{pr:weighted},
and its zero \(\zeta_m\) is simple, so \(s'(\zeta_m)<0\). Also
\(d_m^*=[\KK W]_m<0\), \(U(q)>0\) and \(\varrho(q)<0\), so that
\(d_m^*\EE U=[\KK W]_mU(q)/\varrho(q)>0\). Hence \(\mathbf a_m\) has the sign
of \(-q^{m-1}\), which is \((-1)^m\).
\qed
\section{Finite certificates, the eigenvalue \texorpdfstring{\(1\)}{1} and the comparison with numerics}\label{se:certificates}

Two groups of facts used above are finite computations. They are the
enclosure of the fixed point, and the local inverse with the local solution
\(W_*\) and the shifted inverses. Each is in its own subsection. Each bound is
verified by integer comparisons before decimals are printed. The program for
both is \texttt{low5.js}, which uses floating-point proposals whose bounds are
checked by integer arithmetic. The section also proves the sign of
\(W_*(0)\) from the paired forcing identity of Section~\ref{su:geomproof}, and
it proves by a real comparison that the eigenvalue \(1\) is visible with a
positive amplitude. It ends with the comparison with Varin's table.

\subsection{Computer-assisted: the fixed-point enclosure}\label{su:ca3}

For a center \(c\) and radius \(r\) let \(\mathcal L(c,r)\) be the algebra
of series \(v=\sum_iv_ix^i\), \(x=(t-c)/r\), with norm
\(\|v\|_1=\sum_i|v_i|\). Composition by a map whose normalized argument
has norm less than one acts on it. The profile return is
\[
 \mathcal R(F)(t)=\frac{F\bigl(F(F(1)^2t)^2\bigr)}{F(1)} .
\]
A fixed point with \(F(0)=1\) is a solution of the profile equation.
Let \(P_f\) be the polynomial of degree \(53\) whose coefficients, decimals with
\(36\) digits, are listed in the program.

\begin{proposition}\label{pr:enclosure}
In \(\mathcal L(1,2.5)\) there is exactly one fixed point \(F\) of
\(\mathcal R\) with \(\|F-P_f\|_1\le10^{-15}\). It is real and equals \(f\).
\end{proposition}

The proof has five parts. Below we use the radius \(10^{-15}\), and Section~\ref{se:finite} also uses the displacement and the contraction constant of part~(2).

\emph{(1) Analytic estimates on a ball.} The inner arguments of
\(\mathcal R(F)\) are \(A=F(1)^2t\) and \(S=F(A)^2\), with normalized forms
\(x_A=(A-1)/2.5\) and \(x_S=(S-1)/2.5\). For a polynomial
\(P(t)=\sum_iP_it^i\) and \(r\ge0\) put \(M(P,r)=\sum_i|P_i|r^i\). If
\(\|B\|_1\le r\) in a coefficient algebra, then \(\|P(B)\|_1\le M(P,r)\).
If also \(\|B+\Delta\|_1\le r\), then
\(\|P(B+\Delta)-P(B)\|_1\le\|\Delta\|_1M(P',r)\). The program uses \(M\) in
every such bound. On the complex ball \(\|F-P_f\|_1\le.0009\) the normalized
arguments satisfy \(\|x_A\|_1<.497\) and \(\|x_S\|_1<.699\). The program
encloses the change in \(F(1)\), and with it the change in \(A\). It bounds
the change in \(F(A)\) by \(\|\Delta A\|_1M(P_f',\|A\|_1+\|\Delta A\|_1)\)
plus the radius \(.0009\) of the ball, and then encloses \(S\). On this ball
\(|F(1)|>.398\). The outer numerator \(F(S)\) has norm at most
\(\|P_f(S)\|_1+\|\Delta S\|_1M(P_f',\|S\|_1+\|\Delta S\|_1)+.0009\), with
\(A\) and \(S\) formed from \(P_f\) and \(\Delta S\) the change in \(S\).
This is below \(1.994\). The ball of radius \(.0009\) contains the complex disk of radius
\(.0005\) in every unit direction about each point of the ball of radius
\(10^{-15}\). Cauchy's estimate on these disks and polarization give
\(\|D^2\mathcal R\|<4(1.994/.398)/.0005^2<1.3\cdot10^8\) on the small ball.

\emph{(2) A contraction.} Put \(H(F)=\mathcal R(F)-F\). Let \(L_{32}\) be a
finite approximate inverse of \(DH(P_f)\) on the first \(32\) rows and
columns. Let \(L\) act as \(L_{32}\) on the coefficients of index below
\(32\) and as \(-I\) on the others. The program finds \(\|L\|<2.06\). We bound
\(I-L\,DH(P_f)\) column by column. For \(j<32\) the program applies
\(L_{32}\) to the first \(32\) entries of the column of \(DH(P_f)\) and
subtracts the unit vector. It adds the absolute sum of the remaining
entries, which \(-I\) preserves. Every such column of \(I-L\,DH(P_f)\) has
norm below \(1.476\cdot10^{-8}\). For \(j\ge32\) the monomial \(x^j\)
vanishes at \(t=1\), so the change in \(F(1)\) does not enter, and
\[
 D\mathcal R(P_f)x^j=\frac{x_S^j+2P_f(A)P_f'(S)\,x_A^j}{P_f(1)} ,
\]
where \(A\), \(S\), \(x_A\) and \(x_S\) are formed from \(P_f\).
Since \(L(-x^j)=x^j\), the column of \(I-L\,DH(P_f)\) is
\(-L\,D\mathcal R(P_f)x^j\). The normalized arguments have norm below one.
So this column has norm at most
\[
 \frac{\|L\|}{|P_f(1)|}
 \bigl(\|x_S^{32}\|_1+\|2P_f(A)P_f'(S)\,x_A^{32}\|_1\bigr)<2.855\cdot10^{-9}.
\]
Hence \(\|I-L\,DH(P_f)\|<1.476\cdot10^{-8}\). The operator \(L\,DH(P_f)\) is
therefore invertible, and \(L\) is onto. Then \(L_{32}\) is onto a space of
dimension \(32\), so \(L\) and \(DH(P_f)\) are invertible.

The Newton update \(U(F)=F-L\,H(F)\) has derivative \(I-L\,DH(F)\). On the
ball of radius \(10^{-15}\) its norm is at most
\(\|I-L\,DH(P_f)\|+\|L\|\cdot1.3\cdot10^8\cdot10^{-15}\). The program prints
the three quantities. They are below \(1.476\cdot10^{-8}\) for the first
\(32\) columns, \(2.855\cdot10^{-9}\) for the omitted columns and
\(2.7\cdot10^{-7}\) for the second derivative. So the derivative of \(U\) has
norm below \(4\cdot10^{-7}\). The displacement \(\|L\,H(P_f)\|_1\) is below
\(2.62\cdot10^{-24}\). So \(U\) maps the ball into itself and is a
contraction. It has exactly one fixed point there. Since \(L\) is injective,
the fixed points of \(U\) are the solutions of \(H(F)=0\), that is, the fixed
points of \(\mathcal R\).

\emph{(3) Rounding.} A polynomial ball stores \(145\) coefficients at
integer scale \(10^{94}\), with one norm radius for the whole error.
Products bound the discarded coefficients by their absolute sum and use the
algebra inequality. When \(f'\) is used, the unknown tail on a disk where
\(\|(t-1)/2.5\|_1\le s<1\) is bounded by \(10^{-15}/(2.5(1-s)^2)\). For each
frozen operator column, a difference of composed powers is bounded by
\(jb^{j-1}\) times the argument error, where \(b\) dominates both argument
norms. All products with stored rational matrices, truncations, roundings,
sums of columns and the final comparisons use integers.

\emph{(4) The fixed point is real and normalized.} The fixed point is
real by conjugation. Its derivative is negative on the real profile
interval, bounded above by \(-1\) even on \([0,1.001]\). Indeed for
\(0\le t\le1.001\) we have
\(P_f'(t)\le P_1+\sum_{i\ge2}i|P_i|\,1.001^{i-1}\), where \(P_1<-1.527\) and
the sum is below \(.305\). Part~(3) with \(s=.401\) bounds \(F'-P_f'\). The identity
\(\mathcal R(F)(0)=F(0)\) reads \(F(F(0)^2)=F(1)F(0)\). So \(x=F(0)\) is a
root of \(F(x^2)-F(1)x\), whose derivative is negative near \(x=1\), and the
ball places \(F(0)\) in that neighborhood. Hence \(F(0)=1\).

\emph{(5) Identification with the Feigenbaum fixed point.}
Put \(G(x)=F(x^2)\). It has a quadratic maximum at zero. For \(q=F(1)\) the
program checks \(-.4<q<-.399\), and that \(G(q)>.7>|q|\), so the first
image of \([-|q|,|q|]\) is disjoint from it. The normalized return of
\(G\) on this interval is \(G\) itself. So \(G\) is infinitely
renormalizable with period-doubling combinatorics. By the uniqueness of the
real normalized period-doubling fixed point of quadratic type
\cite[Theorem~6.6]{clLyubich}, \(F=f\).

The saved output is the first line of \texttt{low5.out}. The margin in the
contraction is the factor \(4\cdot10^{-7}\) against the bound \(1\). The
displacement is \(2.6\cdot10^{-24}\) against the radius \(10^{-15}\).

\subsection{Computer-assisted: the local inverse and \(W_*\)}\label{su:ca4}

Let \(g(x)=f(x^2)\). Its inverse near \(y=.56\) is \(u\). On
\(\mathcal L(.56,.33)\) the program solves \(g(U)=y\) by the update
\(U\mapsto U-b(g(U)-y)\), where \(b\) is the reciprocal of the candidate for
\(g'(.5)\). The center is obtained by keeping the polynomial coefficients after
\(42\) updates. The program then tests the update with the exact \(f\)
throughout the ball of radius \(10^{-13}\) about this center. The
displacement is below \(8\cdot10^{-16}\) and the derivative norm is below
\(.601\). The true inverse has \(\|(U-.56)/.33\|_1<.882\), so its weighted
composition acts on the same algebra. The real value at \(y=.56\) is
positive. The monotone inverse on \([0,1)\) and the identity theorem identify
\(U\) with \(u\).

On the same disk \(D_0=\{|y-.56|\le.33\}\) solve
\[
 (I+g'(u)C_u)W=-Qf'(u^2),\qquad C_uW=W\circ u .
\]
This is \((I+\KK)W=-Q\varrho\), because \(\varrho=f'(u^2)\) and
\(2u\varrho=g'(u)\). The finite-column inverse test uses the first \(60\)
Taylor rows and columns and the identity on the remaining ones.
After applying the approximate inverse, the low-column and tail-column
error norms are both below \(.0016\). The norm of the candidate divided
by one minus the measured defect is less than \(4\), and the program prints
\(3.07\). So \(I+\KK\) has an inverse on the coefficient algebra of \(D_0\)
of norm less than \(4\), and the solution has error below
\(1.7\cdot10^{-11}\) in this algebra. We call it \(W\).

\emph{Identification with \(W_*\).} The solution agrees with \(W_*\)
near the fixed point \(p\) of \(u\), in the overlap with the inner domain
\(V_*\) of Section~\ref{se:inverse}. Indeed a nonzero difference would solve
the homogeneous equation and have a finite order \(j\) at \(p\), requiring
\(u'(p)^{j-1}=-1\), which is impossible for \(-1<u'(p)<0\). The point
\(p\) is in the overlap. The map \(u\) sends the disk strictly into itself and
interchanges the sides of its unique real fixed point, and this point belongs
to \([0,\sqrt\psi]\). Both solutions are analytic along the common real
subinterval up to \(u(0)\). So \(W_*=W\) on \(D_0\).

\emph{Shifted inverses.} Let \(b=.89\). Multiplication by \(y/b\) in the
variable \(X=(y-.56)/.33\) is multiplication by \((56+33X)/89\). It has norm one
in the coefficient algebra. For \(h\ge0\) let \(L_h\) be the norm of
\((I+\KK)^{-1}\) composed with multiplication by \((y/b)^h\), on elements
of norm at most one. If \(h\ge h_0\), then \((y/b)^h=(y/b)^{h_0}(y/b)^{h-h_0}\),
so \(L_h\le L_{h_0}\). The program applies the approximate inverse to the
\(60\) shifted columns for \(h_0=5\), \(10\) and \(16\), with the same
defect allowance \(.0016\). It prints \(1.6180\), \(1.2155\) and \(1.0502\). So
\[
 L_h\le3.1,\ 1.62,\ 1.22,\ 1.06\quad\text{for}\quad
 0\le h<5,\ 5\le h<10,\ 10\le h<16,\ h\ge16,
\]
where the first number is the bound \(3.07\) for the inverse itself.
This is the input of Lemma~\ref{le:local}. The saved output is \texttt{low5.out}.

\subsection{The sign of \(W_*(0)\)}\label{su:W0}

The sign of \(W_*(0)\) fixes the sign of the amplitudes for large \(m\), and
\(W_*(0)\ne0\) is the reason for the exponent \(3/2\).

\begin{proposition}\label{pr:W0}
\(-.10884<W_*(0)<-.10853\). In particular \(W_*(0)<0\).
\end{proposition}

\begin{proof}
The point \(\tau=0\) belongs to the slit: it corresponds to \(s=1\), where
\(h(1)=0\), and \(y=\pm i\tau=0\). The function \(W_*\) is real on the real
axis, so \(W_*(0)=\operatorname{Re}W_*(0)\). The estimate \eqref{eq:G4} at
\(\tau=0\) gives the claim.
\end{proof}

\begin{remark}
A different explanation of the sign, which we do not use, is the following. Put \(g(x)=f(x^2)\).
The equation for \(W_*\) at the points \(g(x)\) and \(x\) is a first order
relation, with a coefficient of absolute value \(|g'(x)|\), along the orbit
of the inverse branch \(u\) of \(g\) that starts at \(u(0)\). The orbit is
attracted to the repelling fixed point \(p\) of \(g\), and \(W_*\) is determined
there to first order. One replaces \(W_*\) by a cubic that has the same value
and slope at \(p\). The cubic leaves a defect in the equation, which one expects, and
can check numerically from the profile, to be nonnegative along the orbit. Since the
relation propagates its sign from \(p\) back to \(u(0)\), the cubic bounds
\(W_*\) from above at \(u(0)\). The cubic is negative there, and then the
formula for \(W_*(0)\) in terms of \(W_*(u(0))\) gives a negative value.
The comparison needs only the profile, but we have not carried it through
as a proof.
\end{remark}

\subsection{The eigenvalue \texorpdfstring{\(1\)}{1}}\label{su:one}

The eigenvalue \(1\) is simple by Proposition~\ref{pr:spectral}, and its
eigenfunction is \(G=-V_0=f\Upsilon+2t\) of \eqref{eq:modes}, where
\(\Upsilon=-1/f'\). Its amplitude is
\(\mathbf a=[\Pi_11](1)\). We show that it is positive by a comparison on the
real interval. The alternation of signs of Proposition~\ref{pr:finite} would
predict the opposite sign at this index, so some argument specific to the
eigenvalue \(1\) is needed. We first derive the properties of the profile
that the comparison uses. They follow from the representation
\eqref{eq:mixture} of \(h\) and the numbers of Proposition~\ref{pr:numbers}.

We note the form of \(T\) on \([0,1]\). Put \(s=S(t)\) and
\(l(t)=-S'(t)\). Then
\begin{equation}\label{eq:Treal}
 (Tv)(t)=\frac{v(Qt)}Q-\frac{v(s)}{l(t)} .
\end{equation}

The function \(\Upsilon=-1/f'\) is positive on \([0,1]\). Put
\[
 \mathcal G=\Upsilon^2,\qquad
 \Sigma=-\operatorname{Sch}f,\qquad
 \gamma=\Upsilon'/\Upsilon,\qquad Z=\mathcal G\,\Sigma,
\]
where \(\operatorname{Sch}f=f'''/f'-\tfrac32(f''/f')^2\). Since \(h'(y)=1/f'(h(y))\),
\begin{equation}\label{eq:Ups}
 \Upsilon(h(y))=-h'(y),\qquad \Upsilon(0)=\beta,\qquad
 \Upsilon(1)=-h'(-a)=2a .
\end{equation}
By Proposition~\ref{pr:numbers}, \(f(Q)>.75\), so \(S\) is decreasing on
\([0,1]\) from \(S(0)=1\) to \(S(1)=f(Q)^2>.56\). Thus
\(s=S(t)\in(.56,1]\) for \(0\le t\le1\).

\begin{lemma}\label{le:chain}
For \(0\le t\le1\),
\begin{align}
 l&=\frac{2Q\sqrt s}{\Upsilon(Qt)}, \qquad l^2\,\mathcal G(t)=Q\,\mathcal G(s),
 \label{eq:l}\\
 \Sigma(t)&=l^2\,\Sigma(s)+Q^2\Sigma(Qt)+\frac{3l^2}{8s^2},
 \label{eq:Sigma}\\
 2s\theta&=1+\sqrt s\,\Upsilon'(Qt),\qquad \theta:=S''/l^2=(1/l)'.
 \label{eq:theta}
\end{align}
Moreover
\(\Upsilon''=\Sigma\,\Upsilon+(\Upsilon')^2/(2\Upsilon)\) and
\(\gamma'=\Sigma-\gamma^2/2\), where \(\Upsilon'/\Upsilon=\gamma\).
\end{lemma}

\begin{proof}
Since \(S(t)=f(Qt)^2\) and \(f(Qt)=\sqrt s>0\), we have
\(S'=2Qf(Qt)f'(Qt)=-2Q\sqrt s/\Upsilon(Qt)\), which is the first formula
in \eqref{eq:l}. Differentiating \(f(S)=qf\) gives
\(f'(s)S'(t)=qf'(t)\), that is \(l/\Upsilon(s)=a/\Upsilon(t)\), and
\(a^2=Q\) gives the second. For \eqref{eq:Sigma} apply the chain rule
for the Schwarzian derivative to \(f\circ S=qf\):
\(\operatorname{Sch}f(s)\,l^2+\operatorname{Sch}S(t)=\operatorname{Sch}f(t)\).
Write \(S=\rho^2\) with \(\rho(t)=f(Qt)=\sqrt s\). The Schwarzian of
\(x\mapsto x^2\) is \(-3/(2x^2)\), so
\(\operatorname{Sch}S=-\tfrac32\rho'^2/\rho^2+Q^2\operatorname{Sch}f(Qt)\).
Since \(l=-2\rho\rho'\) we have \(\rho'^2/\rho^2=l^2/(4s^2)\), and
\eqref{eq:Sigma} follows. For \eqref{eq:theta}, \(S''=2Q^2(f'^2+ff'')(Qt)\) and
\(l^2=4Q^2f^2f'^2(Qt)\), so \(\theta=(1+f\,\Upsilon')/(2f^2)\)
at \(Qt\), with \(\Upsilon'=f''/f'^2\). Finally \(l'=-S''=-\theta l^2\), so
\((1/l)'=\theta\). The two formulas for \(\Upsilon''\) and \(\gamma'\) follow by
differentiating \(\Upsilon'=f''/f'^2\).
\end{proof}

We represent \(\Upsilon\) by moments. Put \(w=(y+a)/(1+a)\) for
\(-a\le y\le1\), so that \(h(-a)=1\) is the value at \(w=0\) and \(h(1)=0\)
the value at \(w=1\).

\begin{lemma}\label{le:moment}
There is a probability measure on a set of values of
\(\Xi\in[d_-,d_+]\), where
\[
 d_-=\frac{1-Q}{1+a^3}>.78,\qquad d_+=\frac1{1-a}<1.67,
\]
such that, with \(\mathbb E\) the expectation and
\(D=1-w+w\Xi\),
\begin{equation}\label{eq:momentrep}
 h(y)=(1-w)\,\Ex\frac1D,\qquad
 -h'(y)=\Upsilon(h(y))=\frac1{1+a}\,\Ex\frac{\Xi}{D^2}.
\end{equation}
Moreover \(\Ex\Xi=2a(1+a)\) and \(\Ex\Xi^{-1}=(1+a)\beta\). On \([0,1]\)
the function \(\Upsilon\) is convex, \(.6387<\Upsilon\le2a\), and
\(\Sigma\ge0\). In particular \(\beta/(2a)>.799\).
\end{lemma}

\begin{proof}
By \eqref{eq:mixture}, \(h(y)=\int\frac{1-y}{1-\xi y}\,d\mu(\xi)\), with
\(\xi\) in \([-a,Q]\). At \(y=-a\) the integrand is
\((1+a)/(1+a\xi)\), and \(h(-a)=1\). So
\(d\pi=\frac{1+a}{1+a\xi}d\mu\) is a probability measure.
Put \(\Xi=(1-\xi)/(1+a\xi)\). A direct computation, with
\(1-y=(1+a)(1-w)\) and \(1-\xi y=(1+a\xi)(1-w+w\Xi)\), shows that
the integrand divided by its value at \(-a\) is \((1-w)/D\). This
gives the first formula of \eqref{eq:momentrep}. Since \(dw/dy=1/(1+a)\) and
\(\frac{d}{dw}\big[(1-w)/D\big]=-\Xi/D^2\), the second follows.
The function \(\xi\mapsto\Xi\) decreases, which gives the range of \(\Xi\).
The values follow from \(a<.3996\) and \(Q<.1597\).

At \(w=0\), \eqref{eq:momentrep} and \(h'(-a)=-2a\) give
\(\Ex\Xi=2a(1+a)\). At \(w=1\) they give \(\Ex\Xi^{-1}=(1+a)\Upsilon(0)=(1+a)\beta\).
Since \(\beta<.70\) and \(a<.3996\), we get \(\Ex\Xi^{-1}<.98<1<1.118<\Ex\Xi\).

\emph{Convexity and the upper bound.} Each function \(y\mapsto\Xi/D^2\) is
convex, since \(x\mapsto x^{-2}\) is convex and \(D\) is affine in \(y\).
So \(\Upsilon\circ h\) is convex in \(y\) on \([-a,1]\),
and bounded by the larger endpoint value, \(\max(2a,\beta)=2a\). Moreover \(\Sigma\ge0\), as follows.
Write \(F=\Ex\,\Xi D^{-2}\), so that \(F'/F=-2\Ex_\nu X\) and
\(F''/F=6\Ex_\nu X^2\) in the derivatives with respect to \(w\), where
\(X=(\Xi-1)/D\) and \(\nu\) is the probability
measure with density proportional to \(\Xi D^{-2}\) with respect to
the measure of \(\Xi\). Since \(h'=-F/(1+a)\),
\[
 \operatorname{Sch}h=\frac{F''/F-\tfrac32(F'/F)^2}{(1+a)^2}
 =\frac{6\operatorname{Var}_\nu X}{(1+a)^2}\ge0 .
\]
Because \(f=h^{-1}\), \(\operatorname{Sch}f(t)=-\operatorname{Sch}h(y)f'(t)^2\) at
\(t=h(y)\). So \(\Sigma\ge0\). Since
\(\Upsilon''=\Sigma\Upsilon+(\Upsilon')^2/(2\Upsilon)\ge0\) by
Lemma~\ref{le:chain}, \(\Upsilon\) is convex in \(t\) as well.

\emph{The lower bound.} By the Cauchy--Schwarz inequality,
\[
 \Ex\frac{\Xi}{D^2}\cdot\Ex\frac{D^2}{\Xi}\ge1,\qquad
 \Ex\frac{D^2}\Xi=(1-w)^2\Ex\Xi^{-1}+2w(1-w)+w^2\Ex\Xi\le\Ex\Xi,
\]
because the three weights add to one and the three expectations are
at most \(\Ex\Xi\). So \(\Upsilon\ge1/((1+a)\Ex\Xi)=1/(2a(1+a)^2)>.6387\).
In particular \(\beta>.6387\), and \(\beta/(2a)>.6387/.7992>.799\).
\end{proof}

We now sharpen the bounds on \(\Upsilon\) and \(\Sigma\) using \eqref{eq:Sigma}.

\begin{lemma}\label{le:shape}
For \(0\le t\le1\) we have
\begin{gather*}
 .09<\Sigma(t)<\min(.201,\,.176+.066t),\qquad 0<\gamma'\le\Sigma,\qquad
 .09<\gamma<.321,\\
 \gamma(0)<.18,\qquad \gamma(Qt)<.211,\qquad
 \Upsilon(Qt)<.725,\\
 .42\sqrt s<l<.513\sqrt s,\qquad
 1-.2502\,t\le\sqrt s\le1-.21\,t,\qquad
 .69<\psi<.70 .
\end{gather*}
\end{lemma}

\begin{proof}
\emph{Upper bound for \(\Upsilon(Qt)\).} By convexity, for \(0\le x\le Q\),
\(\Upsilon(x)\le(1-x)\beta+x\cdot2a\le.70+x(.7992-.70)<.72\).

\emph{A first bound for \(\Sigma\).}
Let \(t_*\) maximize \(\Sigma\) on \([0,1]\) and put \(\Sigma_+=\Sigma(t_*)\). By
\eqref{eq:Sigma}, \((1-l^2-Q^2)\Sigma_+\le3l^2/(8s^2)\) at \(t_*\).
By \eqref{eq:l} and Lemma~\ref{le:moment}, \(l^2=4Q^2s/\mathcal G(Qt)\le4Q^2s/.6387^2\).
So \(1-l^2-Q^2\ge1-4Q^2s/.6387^2-Q^2>0\) and
\[
 \Sigma_+\le\frac{3l^2/(8s^2)}{1-l^2-Q^2}
 \le\frac{1.5\,Q^2}{.6387^2\,s\,(1-Q^2)-4Q^2s^2}.
\]
The right side decreases in \(s\) on \(s\le1\), since the
denominator has positive derivative there, and it increases in \(Q\).
Using \(s>.56\) and \(Q<.1597\) it is at most \(.2008\).
So \(\Sigma<.201\).

\emph{A lower bound for \(\Sigma\).}
Let \(t_*\) minimize \(\Sigma\), \(\Sigma_-=\Sigma(t_*)\). Dropping the
term \(Q^2\Sigma(Qt)\ge0\) in \eqref{eq:Sigma} gives
\((1-l^2)\Sigma_-\ge3l^2/(8s^2)\), that is
\[
 \Sigma_-\ge\frac{1.5\,Q^2}{s\,(\mathcal G(Qt)-4Q^2s)}
 \ge\frac{1.5\,Q^2}{.725^2-4Q^2}>.0901,
\]
since the middle expression decreases in \(\mathcal G(Qt)<.72^2<.725^2\) and in \(s\le1\)
(the derivative of \(s(\mathcal G-4Q^2s)\) is positive), and the last is increasing in \(Q\), with \(Q>.1596\).
So \(\Sigma>.09\).

\emph{The endpoint relation.} From \eqref{eq:Ups}, \(\Upsilon'(h(y))=-P'(y)/P(y)\) with
\(P=-h'\). Put \(\varphi(y)=u(qy)\). The identity \(h(u(qy))=Qh(y)\)
gives \(h(\varphi(y))=Qh(y)\), and \(\varphi(1)=1\),
\(\varphi'(1)=Q\), \(\varphi''(1)=-Q\,P'(-a)/2-Q^2\)
(use \(\varphi'=qh'(qy)/(2\varphi)\), \(h(-a)=1\), \(h'(-a)=-2a\)). Differentiating
the identity twice at \(y=1\) gives
\(P'(1)(Q-Q^2)=P(1)\varphi''(1)\). By \eqref{eq:Ups},
\(P'(1)=-\gamma(0)\beta^2\) and \(P'(-a)=-4a^2\gamma(1)\), so that
\(\varphi''(1)=2Q^2\gamma(1)-Q^2\) and the relation reads
\((1-Q)\beta\,\gamma(0)=Q-2Q\gamma(1)\), that is
\begin{equation}\label{eq:endpoint}
 \gamma(1)+B\gamma(0)=\tfrac12,\qquad B=\frac{(1-Q)\beta}{2Q}.
\end{equation}
Here \(1.68<B<1.85\), by the bounds \(.6387<\beta<.70\) and
\(.1596<Q<.1597\).

\emph{Bounds for \(\gamma\).}
Since \(\gamma'=\Sigma-\gamma^2/2\le\Sigma<.201\), we have
\(\gamma(1)\le\gamma(0)+.201\), and \eqref{eq:endpoint} gives
\(\gamma(1)\le(.5+.201B)/(1+B)<.32\). Suppose that \(\gamma\ge.4\) somewhere on
\([0,1]\), and let \(t_2\) be the largest point with \(\gamma(t_2)=.4\).
Then \(\gamma'(t_2)\le0\), whereas \(\gamma'=\Sigma-.08>.01\) there,
a contradiction. So \(\gamma<.4\) and \(\gamma'>\Sigma-.08>0\)
throughout. In particular \(\gamma(0)>0\) by \eqref{eq:endpoint}, and
\(\gamma\) is increasing and positive, so
\(\Upsilon\) is increasing.

\emph{Bounds for \(l\) and \(s\).}
Since \(\Upsilon\) is increasing, \(.6387<\beta\le\Upsilon(Qt)<.72\). By \eqref{eq:l},
\(l/\sqrt s=2Q/\Upsilon(Qt)\in(2Q/.72,2Q/.6387)\subset(.44,.5002)\), which gives
the bounds on \(l\). Also \((\sqrt s)'=Qf'(Qt)=-Q/\Upsilon(Qt)\in(-.2502,-.2216)\).
With \(\sqrt s=1\) at \(t=0\) this gives \(1-.2502t\le\sqrt s\le1-.2216t\).
The assertions on \(\psi\) are in Proposition~\ref{pr:numbers}.

\emph{The linear bound for \(\Sigma\).}
From the bounds just obtained, \(s\le(1-.2216t)^2\le1-.39t\) and
\(1/s\le(1-.2502t)^{-2}\le1+.78t\) for \(0\le t\le1\), the second by convexity in \(t\).
Also \(l^2\le4Q^2s/.6387^2\le.2502\,s\). By \eqref{eq:Sigma} and \(\Sigma<.201\),
\[
 \Sigma(t)\le.2502\Bigl[.201(1-.39t)+\tfrac38(1+.78t)\Bigr]+Q^2\cdot.201
 <.1493+.0536\,t<.176+.066t .
\]

\emph{The remaining bounds.}
We have \(\int_0^1\gamma'\le\int_0^1\Sigma<.176+.033=.209\).
From \eqref{eq:endpoint}, \((1+B)\gamma(0)=.5-\int_0^1\gamma'>.291\), so
\(\gamma(0)>.291/2.85>.1\). Hence \(\gamma>.09\) as \(\gamma\) is increasing, and the same
relation gives \(\gamma(1)=.5-B\gamma(0)\le(.5+.209B)/(1+B)<.3177\) for
\(B>1.68\), since the middle quantity decreases in \(B\). So
\(\gamma<.321\). Next, \(\gamma'>\Sigma-\gamma^2/2>.09-.321^2/2>.038\), and
\((1+B)\gamma(0)=.5-\int\gamma'<.462\) gives \(\gamma(0)<.462/2.68<.18\).
Finally for \(0\le t\le1\), \(\gamma(Qt)\le\gamma(0)+\int_0^Q\Sigma<.18+.176Q+.033Q^2<.211\).
\end{proof}

We now turn to the amplitude, with \(s=S(t)\), \(l=-S'\),
\(\theta=(1/l)'\) and \(\gamma=\Upsilon'/\Upsilon\) as above. We have \(TG=G\),
\(G(0)=\beta\) and \(G(1)=2(1-Q)\) by \eqref{eq:modeval}. Since
\(f'\Upsilon=-1\),
\[
 k:=G'(0)=1+\Upsilon'(0)>1,\qquad G''=f\Upsilon''-\gamma .
\]
Define a positive operator on \(C[0,1]\) and two functions by
\[
 Nw=l\,w(s)+\theta l\int_s^1w(x)\,dx+\theta'\int_s^1(x-s)\,w(x)\,dx,\qquad
 n=N1,\qquad C=\theta l+\theta'(1-s).
\]

\begin{lemma}\label{le:one}
On \([0,1]\) we have \(C<.693\), \(n<.613\) and \(C-2n>-.752\). On
\([0,Q]\) we have \(C<.330\) and \(n<.51\). If \(v\in X\) is real with
\(v(1)=0\) and \(F=(T-I)v\), then \(v'(1)=F'(0)\) and
\begin{equation}\label{eq:volterra}
 v''(t)=Q\,v''(Qt)-Nv''(t)+C(t)\,F'(0)-F''(t)\qquad(0\le t\le1).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{le:chain}, \(l=2Q\sqrt s/\Upsilon(Qt)\) and
\(2s\theta=1+\sqrt s\,\Upsilon'(Qt)\). Lemma~\ref{le:moment} gives
\(\Upsilon>.6387\), so \(l<.501\sqrt s\). By Lemma~\ref{le:shape},
\(\Upsilon'(Qt)=\gamma(Qt)\Upsilon(Qt)<.211(.725)\), and
\(\Upsilon''=\Upsilon(\Sigma+\gamma^2/2)\) lies between \(0\) and
\(.8(.201+.321^2/2)<.203\), since \(\Upsilon\le2a<.8\). Differentiating the
formula for \(\theta\), with \(ds/dt=-l\),
\[
 \theta'=\frac{l}{2s^2}\Bigl(1+\frac{\sqrt s\,\Upsilon'(Qt)}2\Bigr)
 +\frac{Q\,\Upsilon''(Qt)}{2\sqrt s} .
\]
Hence \(\theta\ge1/(2s)\), \(\theta l<.29/\sqrt s\) and
\(l/(2s^2)\le\theta'<.29/s^{3/2}\), using \(s\le1\) and
\(.501(1+.211(.725)/2)/2+.1597(.203)/2<.29\). Integration gives
\(n=l+\theta l(1-s)+\theta'(1-s)^2/2\). Therefore
\[
 C\le\frac{.29}{s^{3/2}}<.693,\qquad
 n\le.501\sqrt s+.145\bigl(s^{-3/2}-\sqrt s\bigr)<.613 ,
\]
because \(s>.56\) and the bound for \(n\) decreases in \(s\). For \(t\le Q\)
we have \(s\ge1-.501Q>.9199\), which gives \(C<.330\) and \(n<.51\). Next
\[
 C-2n=\theta l(2s-1)+\theta's(1-s)-2l\ge
 \frac{l(2s-1)}{2s}+\frac{l(1-s)}{2s}-2l=-\frac{3l}2>-.752 ,
\]
where the lower bounds for \(\theta\) and \(\theta'\) enter with the positive
coefficients \(2s-1\) and \(s(1-s)\).

By \eqref{eq:Treal}, \((Tv)'=v'(Qt)+v'(s)-\theta v(s)\). At \(t=0\), where
\(s=1\) and \(v(1)=0\), this gives \(F'(0)=v'(1)\). Differentiating once more,
\[
 F''=Q\,v''(Qt)-l\,v''(s)-\theta'v(s)+\theta l\,v'(s)-v''(t).
\]
Insert \(v'(s)=v'(1)-\int_s^1v''\) and
\(v(s)=-(1-s)v'(1)+\int_s^1(x-s)v''(x)\,dx\). This gives \eqref{eq:volterra}.
\end{proof}

The linear part of \eqref{eq:volterra} has norm at most \(Q+\sup n<.773\) on
\(C[0,1]\).

\begin{proposition}\label{pr:one}
The eigenvalue \(1\) is visible, and its amplitude is positive. More
precisely, \(\Pi_11=G/b\) for a real number \(b>\beta\), and
\(\mathbf a=[\Pi_11](1)=2(1-Q)/b\).
\end{proposition}

\begin{proof}
Let \(v\in X\) be real and suppose that \(F=(T-I)v\) is constant. Subtracting a
multiple of \(G\) does not change \(F\), so we may assume \(v(1)=0\). Then
\(F'(0)=0\) and \(F''=0\), so \eqref{eq:volterra} and the contraction give
\(v''=0\). With \(v(1)=0\) and \(v'(1)=F'(0)=0\) this gives \(v=0\), and
\(F=0\). So the only constant in the range of \(T-I\) is zero. Since \(1\) is
a simple eigenvalue, \(X\) is the direct sum of \(\C G\) and the range of
\(T-I\). Hence \(\Pi_11=G/b\) for a unique number \(b\ne0\), and \(G-b\) lies
in the range. The number \(b\) is real, by conjugation.

Take \(v\) real with \((T-I)v=G-b\) and \(v(1)=0\), and put \(w=v''/k\). Then
\(F'(0)=k\) and \(F''=G''\), and \eqref{eq:volterra} becomes
\[
 w=Q\,w(Qt)-Nw+C+\frac{\gamma-f\Upsilon''}{k}.
\]
This is an affine contraction on \(C[0,1]\). The last term lies between
\(-.113\) and \(.403\), because \(-.4\le f\le1\) on \([0,1]\),
\(.09<\gamma<.321\) and \(0\le\Upsilon''<.203\). For \(t\le Q\) it is at most
\(.211\), because \(f(t)>0\) there and \(\gamma(t)<.211\). Let \(K\) be the
closed set of \(w\) with \(-1.05\le w\le2\) on \([0,1]\) and \(w\le1.5\) on
\([0,Q]\). The contraction maps \(K\) into itself. Indeed, since \(N\) is
positive, for \(w\in K\) the right side is at least
\(-.16(1.05)+(C-2n)-.113>-1.05\). It is at most
\(.16(1.5)+1.05(.613)+.693+.403<2\) on \([0,1]\), and at most
\(.16(1.5)+1.05(.51)+.330+.211<1.5\) on \([0,Q]\). Iterating from zero, the
fixed point, which is \(v''/k\), lies in \(K\).

By Taylor's formula at \(1\),
\[
 v(0)=-v'(1)+\int_0^1x\,v''(x)\,dx=k\Bigl(-1+\int_0^1x\,w(x)\,dx\Bigr)<0,
\]
strictly because \(w\le1.5\) on \([0,Q]\). At \(t=0\), \eqref{eq:Treal} gives
\(F(0)=v(0)/Q-v(1)/l(0)-v(0)=(1/Q-1)v(0)\). Since \(F(0)=G(0)-b=\beta-b\),
we get \(b>\beta>0\). By Lemma~\ref{le:principal} the amplitude is
\([\Pi_11](1)=G(1)/b=2(1-Q)/b>0\).
\end{proof}

The estimate \(C-2n>-.752\) is what permits a one-sided bound for the second
derivative despite the negative branch of \(T\). The same normalization is
used for the input and for the endpoint.

\subsection{Comparison with numerical tables}\label{su:varin}

Varin \cite{Varin} computed numerically the spectrum of the derivative of
the doubling operator on analytic functions in an ellipse. His entries in
Table~1 are numbered by decreasing modulus. The entries
\(\delta_2=4.669201609\) and \(\delta_5=0.159628440\) are \(\delta\) and
\(Q\). The entry \(\delta_9=0.025481238\) is \(Q^2\). The three entries that
are not related to powers of the scaling constant are
\(\delta_6=-0.123652712\), \(\delta_8=-0.057307021\) and
\(\delta_{11}=-0.010145805\). The first two displayed entries differ from the certified centers of \(I_2\)
and \(I_4\) by \(5.52687\cdot10^{-10}\) and \(6.66818\cdot10^{-11}\),
respectively. The third lies in \(I_6\) of Proposition~\ref{pr:finite};
Table~\ref{ta:varin} prints an outward-rounded enclosure of \(I_6\). This agreement of decimals
is a numerical check. Thurlby \cite[Table~2.1]{Thurlby} lists
\(-0.12365271\) and \(-0.05730702\) for the same two eigenvalues, which agree
with Varin's entries to the digits displayed. We have not proved that the spectrum of his operator in
his space equals the nonzero spectrum of \(T\).
\section{Differential independence at arbitrary dilations}\label{se:dilations}

We prove Theorem~\ref{th:independence}. Proposition~\ref{pr:full} attaches
to each dilate of \(\mathcal F(z)=zR(z)\) a formal asymptotic series.
The first singularities of the Laplace integrals in \eqref{eq:Lap} along
certain rays distinguish all these series, including their derivatives.
We first explain how to use such singularities in a polynomial relation.

\subsection{Products of Laplace integrals}

Let \(\mathbf B(x)\) be a vector of \(d\) germs at \(x=0\) with convergent
expansions in half-integral powers of \(x\), of orders at least \(-1/2\).
Fix \(\sqrt x>0\) for \(x>0\). For \(\mathbf c\in\mathbb C^d\) form the
vector of formal series
\begin{equation}\label{eq:formal}
 \widehat{\mathbf F}(t)=\mathbf c+
 \sum_{\substack{\nu\in\frac12\mathbb Z\\ \nu\ge-1/2}}
 \Gamma(\nu+1)[x^\nu]\mathbf B(x)\,t^{\nu+1}.
\end{equation}
It is the asymptotic series of \(\mathbf c+\int_0^\infty
e^{-x/t}\mathbf B(x)\,dx\) as \(t\to0\), after the substitution of \(t=1/N\).

\begin{lemma}\label{le:rank}
Suppose that along certain straight segments from zero to
\(\omega\ne0\) the germs continue holomorphically on the open segment,
with the determination obtained by rotating near zero.
Assume that at each endpoint they have convergent expansions in
half-integral powers with
\[
 \mathbf B(x)=(x-\omega)^{-1/2}\mathbf v_\omega+O(1).
\]
If the vectors \(\mathbf v_\omega\) span \(\mathbb C^d\), then the entries
of \(\widehat{\mathbf F}\) are algebraically independent over \(\mathbb C\).
\end{lemma}

\begin{proof}
Take a nonzero polynomial \(P\) of least total degree with
\(P(\widehat{\mathbf F})=0\). Expand it at \(\mathbf c\). Its constant
term vanishes. Replace every product of positive degree by the convolution
of the corresponding germs. The resulting sum is identically zero near the
origin. Indeed convolution along a segment satisfies
\[
 (x^\nu*x^\mu)(x)=
 \frac{\Gamma(\nu+1)\Gamma(\mu+1)}{\Gamma(\nu+\mu+2)}\,x^{\nu+\mu+1}.
\]
So it corresponds to multiplication in \eqref{eq:formal}. The convergent
expansions can be integrated term by term. For a product of \(j\) factors,
the integral over the simplex \(\sum s_i=1\), \(s_i\ge0\), uses the arguments
\(s_ix\) and the factor \(x^{j-1}\). The bound by a constant times
\(\prod s_i^{-1/2}\) is integrable, locally uniformly away from \(x=0\).
This also continues the zero identity along every regular segment.

Fix \(\omega=D_1e^{i\phi}\) with \(D_1>0\). Choose \(D_2>D_1\) close to
\(D_1\) and a small \(\gamma>0\) with \(D_2\cos\gamma>D_1\). We may assume
that the wedge of angles \(\phi\pm\gamma\) out to radius \(D_2\) is regular
after a cut from \(\omega\) outward along the middle ray. To see this, use the
two convergent expansions near the ends and a neighborhood of the compact
segment between them. For \(u_1>0\) write
\[
 \mathbf F_\pm(u_1)=\mathbf c+
 \int_0^{D_2e^{i(\phi\pm\gamma)}}e^{-u_1e^{-i\phi}x}\mathbf B(x)\,dx .
\]
We claim that \(P(\mathbf F_\pm(u_1))=O(\exp(-u_1D_2\cos\gamma))\) as
\(u_1\to+\infty\). For each monomial, integrate over the cube of lengths from
\(0\) to \(D_2\). On the part where their sum is at most \(D_2\), the
addition of the monomials integrates the zero convolution identity on the
corresponding ray. On the rest the exponential gives the bound, and the
other factors are integrable.

Deform both paths to the middle ray, on opposite sides of the cut. The
small circles at zero and at \(\omega\) disappear by integrability. The
outer arcs contribute \(O(\exp(-u_1D_2\cos\gamma))\). On the incoming
segment the two integrals cancel. Beyond \(\omega\) the inverse square roots
differ by a sign. Thus
\[
 \mathbf F_+(u_1)-\mathbf F_-(u_1)
 =e^{-D_1u_1}u_1^{-1/2}\bigl(c_\omega\mathbf v_\omega+O(u_1^{-1})\bigr),
 \qquad c_\omega=\pm2e^{i\phi/2}\Gamma(1/2).
\]
Indeed the integral powers have no jump, and the next possible jump has
order \(1/2\). On each original ray we also have the full asymptotic
expansion \eqref{eq:formal} with \(t=e^{i\phi}/u_1\). To see this, integrate
any finite number of terms at zero. For \(x^\nu\) the phase
\(e^{i(\phi\pm\gamma)(\nu+1)}\) is multiplied by \(e^{\mp i\gamma(\nu+1)}\)
from the Laplace integral. The remainder on a small initial segment has the
order of the next integrated power. The rest is exponentially small.

By minimality of \(P\), the formal gradient \((\nabla P)(\widehat{\mathbf F})\)
is nonzero. Indeed some partial derivative is nonzero and of smaller degree.
Let \(\mathbf w\,t^\lambda\) be its first nonzero vector term. Choose
\(\omega\) with \(\mathbf w\cdot\mathbf v_\omega\ne0\) for the bilinear
pairing. Taylor expansion of \(P(\mathbf F_+)-P(\mathbf F_-)\) now gives a
nonzero leading term of order \(e^{-D_1u_1}u_1^{-\lambda-1/2}\). The terms
that are at least quadratic in the difference are \(O(e^{-2D_1u_1}/u_1)\).
This contradicts the bound \(O(\exp(-u_1D_2\cos\gamma))\), because
\(D_2\cos\gamma>D_1\).
\end{proof}

\subsection{The first singularities}

Put \(\beta_0=\log(1/a)\). For each integer \(m\ge1\) choose
\[
 n_m=\begin{cases}
  1&\text{if \(m\) is odd},\\
  2&\text{if \(4\mid m\)},\\
  4&\text{if \(m\equiv2\pmod4\)},
 \end{cases}
 \qquad \omega_m=m\beta_0+n_m\pi i .
\]
Then \(e^{\omega_m}=q^{-m}\). The odd indices already distinguish dilations
with distinct squares. For opposite dilations we also need the even indices.
The choice of \(n_m\) keeps the open segment free of unwanted critical values
under the exponential.

We use the domain \(\Omega\) of the fixed point and its properties from
Section~3 of the companion paper \cite{Hyper}. We recall them. The function
\(g\) extends to a simply connected proper subdomain \(\Omega\) of the plane,
holomorphic and even, which contains the real axis.
For each \(d\ge0\) there is a restriction of \(g^{\circ2^d}\) that is proper
from a subdomain onto \(q^{-d}V\), where \(V\) is the slit plane on which
\(h\) is univalent. These restrictions satisfy
\(g^{\circ2^d}(u)=q^dg(q^{-d}u)\). The maps \(x\mapsto qx\) and
\(G(x)=g(qx)\) preserve \(\Omega\), and \(g\circ G=qg\) on \(\Omega\).
The sets \(q^{-d}V\) contain arbitrarily large disks.
Finally \(g^{\circ2^d}(0)=q^d\), so the critical orbit never repeats, and an
orbit inside a proper restriction visits zero at most once.

\begin{lemma}\label{le:sites}
For all sufficiently large \(m\), the function \(J\) of \eqref{eq:jump} and
the function \(\mathcal L(\,\cdot\,,\zeta)\) continue along the open segment
from zero to \(\omega_m\). At \(\omega_m\) the function \(J\) has a
convergent expansion in powers of \((x-\omega_m)^{1/2}\) that starts with
\(j_m(x-\omega_m)^{1/2}\), where \(j_m\ne0\). The function \(\mathcal L\)
has a simple pole at \(\omega_m\) with residue \(\zeta^m\), for
\(a<|\zeta|<1/a\) and \(\zeta\ne1\).
\end{lemma}

\begin{proof}
\emph{The kernel.} Expand the positive and the negative indices in geometric
series in the strip of \eqref{eq:Lap}. We find
\begin{equation}\label{eq:kernel}
 \mathcal L(x,\zeta)=\frac1{1-1/\zeta}+\frac1{e^x-1}
 +\sum_{j\ge1}\zeta^{-j}\frac{q^je^{-x}}{1-q^je^{-x}}
 -\sum_{j\ge1}\zeta^j\frac{q^je^x}{1-q^je^x}.
\end{equation}
Both sums converge normally away from the displayed poles. The residue at
zero is \(1\). For positive real part the poles occur at \(e^x=q^{-j}\).
The last sum gives the residue \(\zeta^m\) at \(\omega_m\).

\emph{Continuation of \(W_*\) into the half-planes.}
For the mixture \eqref{eq:mixture} one computes
\(\operatorname{Im}h(y)=-(\operatorname{Im}y)\int(1-\xi)|1-\xi y|^{-2}d\mu(\xi)\).
So \(h\) maps each open half-plane into the opposite one, and
\(u=\sqrt h\), taken with positive real part, maps each open half-plane
into the opposite one, and \(u^{\circ2}\) maps each into itself.
By \cite[Section~3]{Hyper} (where the description of \(h\) is quoted from \cite[Theorems~3 and~4]{Buff}) the function \(h\) is bounded on each closed
half-plane.
The germ of \(u\) agrees with the real function \(u\) on \((0,1)\).
It has the attracting real fixed point \(p\in V_*\) with \(-1<u'(p)<0\)
(Section~\ref{su:ca4}).
The map \(u^{\circ2}\) is a holomorphic self-map of the half-plane \(H\).
It has no fixed point in \(H\), because the iterates converge to \(p\in\partial H\) near
\(p\). By the Denjoy--Wolff theorem its iterates converge to \(p\), locally
uniformly on \(H\). By continuity of \(u\) at \(p\), the odd iterates converge
to \(u(p)=p\) as well. Hence every compact subset of an open half-plane enters
\(V_*\) after finitely many steps, uniformly. Now use
\[
 W_*(y)=-Q\varrho(y)-2u(y)\varrho(y)W_*(u(y))
\]
backwards from \(V_*\). The equation on \(V_*\) and the invariance of \(V_*\)
give consistency. So \(W_*\) continues holomorphically to both open
half-planes, and
\(E_*(v)=W_*(v)+W_*(-v)\) is holomorphic in the lower half-plane.
The function \(E_*\) is also holomorphic near zero and \(E_*(0)=2W_*(0)\).
By Proposition~\ref{pr:W0}, \(E_*(0)\ne0\), so \(E_*\) is not identically
zero. This replaces any appeal to a separate nonvanishing lemma.

\emph{The critical values.} Consider \(g\) on \(\Omega\). It is real and
holomorphic near the whole real axis, since the rescaled domains
contain every bounded real interval for large scale. By the proper
restrictions, each critical value of \(g\) has the form \(q^{-d}c_i^*\),
where \(c_i^*=g^{\circ i}(0)\) for \(i\ge1\). All critical points are
simple, because the orbit segment in a proper restriction meets zero at most
once. Pairing the iterates gives
\[
 c^*_{2i}=qc^*_i,\qquad
 1\ge c^*_{2i+1}=g(qc^*_i)\ge g(a)=\sqrt{S(1)}>\sqrt a .
\]
The last inequality is \(S(1)>a\) of Proposition~\ref{pr:numbers}. So every
critical value is \(q^{-k}v\) with \(k\in\mathbb Z\) and \(\sqrt a<v\le1\).

\emph{The path.} Write \(x=\tau\omega_m\) with \(0<\tau<1\). The real
crossings of \(e^x\) occur at \(\tau=j/n_m\) for \(1\le j<n_m\). When
\(n_m=2\), the exponent \(mj/n_m\) is even and the crossing is negative.
When \(n_m=4\), the first and third exponents are half-odd integers, and the
middle exponent is odd, so the crossing is positive. In the critical value
formula, the logarithmic modulus divided by \(\beta_0\) lies in
\((k-1/2,k]\) with sign \((-1)^k\). So every crossing avoids the critical
values. It also avoids the poles of \eqref{eq:kernel}.

Lift \(g(t_0)=e^x\) along the segment, starting at \(t_0=u(e^x)\) on the
determination from the upper bank. Use one proper restriction whose target
\(q^{-d}V\) contains the entire image path. The inverse continues by path
lifting away from critical values. At the terminal value, properness traps
the lift near one of finitely many preimages. A local power coordinate there
gives the limiting preimage and the local expansion.

Put \(t_j=G^{\circ j}(t_0)\). Then \(g(t_j)=q^je^x\). Since
\(G([0,1])\subset[g(a),1]\), for \(j>0\) the lift starts at the positive
inverse of \(q^j\). In particular \(t_m=u(q^me^x)\) along the open
segment, because \(|q^me^x|<1\). At the endpoint \(t_m\to0\).
Differentiating \(g\circ G^{\circ m}=q^mg\) at the limit \(T_m\) of \(t_0\)
gives \(g'(T_m)=0\). This critical point is simple.

\emph{Continuation of \(E_*\) on the same path.} On each open arc between
real crossings, all \(t_j\) are nonreal by their images. On the first arc we
have \(t_j=u(q^je^x)\) for \(0\le j\le4\) by the initial choices and the
continuation in the half-planes. These five functions are bounded
independently of \(m\), by the boundedness of \(h\) on both half-planes. At
each crossing, including the endpoint, \(|q^je^x|\to\infty\) as
\(m\to\infty\) for fixed \(j\). Hence a uniformly bounded family of these
lifts stays uniformly away from the real axis there. Otherwise a subsequence
would approach a finite real point, where \(g\) is holomorphic.

To extend the bound over each successive arc, use
\(t_j=a^{-1}u(t_{j+1})\). Indeed \(g(at_j)=t_{j+1}\) by evenness. At the
start the positive determination gives this identity for \(j>0\). For
\(j=0\) the initial \(t_0\) lies in the fourth quadrant, which again gives
the root with positive real part. The identity continues as long as
\(t_{j+1}\) stays in its original open half-plane. So after a crossing where
the lifts through index \(i\) are bounded, the lifts through \(i-1\) are
bounded on the next arc by \(a^{-1}\sup|u|\). There are at most three
interior crossings. It follows that for all large \(m\), \(t_0\) stays in the
lower half-plane, and the endpoints \(T_m\) lie in a common compact subset
of it.

The \(T_m\) are distinct, because \(g(T_m)=q^{-m}\). Hence
\(E_*(T_m)\ne0\) for all large \(m\), by the identity theorem. Formula
\eqref{eq:jump} continues as \(J(x)=g'(t_0)E_*(t_0)/(2\pi i)\), since
\(g'(u(y))=2u(y)\varrho(y)\) at the start. The simple critical point \(T_m\)
gives a nonzero leading term of order \(1/2\) in \(g'(t_0)\). This proves the
lemma.
\end{proof}

\subsection{Separation of the derivatives}

\begin{proof}[Proof of Theorem~\ref{th:independence}]
Write \(\Theta=z\,d/dz\). For the distinct nonzero dilations \(b_i\) choose
integers \(p_i\) with \(\sqrt a\le|q^{p_i}/b_i|\le1/\sqrt a\). This is
possible by rounding on the logarithmic scale. Since \(\sqrt a>5/8\), the
numbers \(\xi_i=q^{p_i}\zeta/b_i\) lie in the band of
Proposition~\ref{pr:full} when \(|\zeta|=1\). Choose \(|\zeta|=1\) with
\(\xi_i\ne1\) for every \(i\). Only finitely many choices are forbidden.
At the sample points \(z_N=q^{1-N}/\zeta\) we have
\[
 b_iz_N=q^{1-(N-p_i)}/\xi_i .
\]
Apply \(\Theta^j\) to \(\mathcal F(b_iz)\) before evaluation. It acts on the
right side of \eqref{eq:Lap} as \((-\xi\partial_\xi)^j\) at \(\xi=\xi_i\).
So for \(0\le j\le\ell\) the evaluated functions have expansions
\eqref{eq:formal} in \(t=1/N\), with constant entries \(-B_*\) for \(j=0\)
and zero otherwise. The corresponding germs are
\[
 B_{i,j}(x)=2e^{p_ix}J(x)\Bigl[(-\xi\partial_\xi)^j\mathcal L(x,\xi)\Bigr]_{\xi=\xi_i}.
\]
Indeed \(\mathcal L\) has at most a simple pole at zero by
\eqref{eq:kernel}, and \(J=O(\sqrt x)\). So \(B_{i,j}\) has order at least
\(-1/2\) there. Integration of the expansion to any fixed order is justified
as in Lemma~\ref{le:rank}. The remainder in \eqref{eq:Lap} is exponentially
small.

By Lemma~\ref{le:sites}, the leading singular vectors at the endpoints, up to
the common factor \(2j_m\ne0\), are
\[
 \Bigl(e^{p_i\omega_m}(-m)^j\xi_i^m\Bigr)_{i,j}
 =\Bigl((-m)^j(\zeta/b_i)^m\Bigr)_{i,j}.
\]
They span the full space. Indeed a linear functional that vanishes on them
would give \(\sum_iP_i(m)(\zeta/b_i)^m=0\) for every large integer \(m\),
with \(\deg P_i\le\ell\). For a chosen \(i\), apply the forward shift minus
\(\zeta/b_h\), raised to the power \(\ell+1\), for every \(h\ne i\). These
operators annihilate all other summands. They preserve the degree of any
nonzero polynomial that multiplies \((\zeta/b_i)^m\). Thus \(P_i=0\) for
every \(i\). Lemma~\ref{le:rank} proves the independence of the formal
series.

Suppose there were a polynomial relation over \(\mathbb C(z)\) among the
Euler derivatives. After clearing denominators, collect it by powers of
\(z\). The coefficient of its highest power is a nonzero polynomial in the
derivatives with constant coefficients. All the entries are bounded at
\(z_N\). Dividing by the highest power shows that the value of this
coefficient is \(O(|z_N|^{-1})\), which is exponentially small in \(N\).
So its full expansion vanishes, contrary to formal independence.

Multiplication by \(b_iz\) and the conversion between Euler and ordinary
derivatives are invertible triangular changes over \(\mathbb C(z)\). This
proves the assertion for \(R\). For each \(i\) the identity
\[
 (b_iz)^2C(b_iz)=1-d_1b_iz-1/R(b_iz)
\]
is rationally invertible. Differentiating through order \(\ell\) gives
equality of the fields generated by the two respective lists. We may
therefore choose either function at each dilation. Taking both leaves the
same transcendence degree.
\end{proof}
\section{Inputs that leave through a pole}\label{se:inputs}

In Theorem~\ref{th:independence} the inputs \(b_iz\) all tend to infinity
together with \(z\), at the same rate. In this section we allow arbitrary
meromorphic inputs that have a pole, and we prove Theorem~\ref{th:inputs}.
Two new situations occur at a pole. The inputs can have poles of different
orders, as for \(z\) and \(z^2\). And distinct inputs can have the same
leading term, as for \(z\) and \(z+1\). The first is handled by an ordered
form of Lemma~\ref{le:rank}, in which the blocks of a relation are
separated one at a time. The second is handled by a Taylor translation of
the observable of Proposition~\ref{pr:full} along the multiplicative
direction. The passage from a pole to a whole surface is the minimal-relation
argument used for inverse B\"ottcher coordinates in \cite[Section~7]{AxSchanuel}.

Throughout, \(\mathcal F(z)=zR(z)\) and \(\Theta=z\,d/dz\), as in
Section~\ref{se:dilations}. By the product rule,
\[
 \Theta^j\mathcal F(z)=z^{j+1}R^{(j)}(z)+\sum_{i<j}c_{ji}\,z^{i+1}R^{(i)}(z)
\]
with integer constants \(c_{ji}\). Hence, for any field \(\mathbb K\) of
functions that contains a nonzero function \(w\), the fields generated over
\(\mathbb K\) by \(R^{(j)}(w)\), \(j\le\ell\), and by \((\Theta^j\mathcal F)(w)\),
\(j\le\ell\), coincide.

\subsection{An ordered form of the jump lemma}

We use the notation \eqref{eq:formal} of Lemma~\ref{le:rank}: a vector
\(\mathbf B\) of germs with convergent expansions in half-integral powers of
orders at least \(-1/2\), a constant vector \(\mathbf c\), and the formal series
\(\widehat{\mathbf F}\).

\begin{lemma}\label{le:blocks}
Suppose the entries of \(\mathbf B\) are divided into blocks
\(I_1,\dots,I_p\), in this order. Suppose that for each \(k\) there are
straight segments from zero to points \(\omega\ne0\) with the following
properties.
\begin{enumerate}
\item[(i)] The entries in \(I_k,\dots,I_p\) continue holomorphically along
the open segment, with the determination obtained by rotating near zero.
\item[(ii)] At \(\omega\) the entries in \(I_k\) have convergent expansions in
half-integral powers of \(x-\omega\) with
\(\mathbf B_{I_k}(x)=(x-\omega)^{-1/2}\mathbf v_\omega+O(1)\), and the entries
in \(I_{k+1},\dots,I_p\) are holomorphic at \(\omega\).
\item[(iii)] The vectors \(\mathbf v_\omega\) span \(\C^{I_k}\).
\end{enumerate}
Then the entries of \(\widehat{\mathbf F}\) are algebraically independent
over \(\C\).
\end{lemma}

\begin{proof}
Take a nonzero polynomial \(P\) of least total degree with
\(P(\widehat{\mathbf F})=0\). Let \(I=I_k\) be the first block whose variables
occur in \(P\). Some partial derivative of \(P\) in a variable of \(I\) is a
nonzero polynomial of smaller degree, so it does not vanish at
\(\widehat{\mathbf F}\). Let \(\mathbf w\,t^\lambda\) be the first nonzero
term of the gradient \(\nabla_IP(\widehat{\mathbf F})\) in the variables of
\(I\). By (iii) we can choose \(\omega\) for the block \(I\) with
\(\mathbf w\cdot\mathbf v_\omega\ne0\).

Now follow the proof of Lemma~\ref{le:rank}, using only the entries in
\(I_k,\dots,I_p\). The convolution identity, its continuation along the two
rays and the bound \(P(\mathbf F_\pm(u_1))=O(\exp(-u_1D_2\cos\gamma))\) use only
hypothesis (i). In the deformation to the two banks of the cut, the entries of
the later blocks are holomorphic at \(\omega\) by (ii). Their components of
\(\mathbf F_+-\mathbf F_-\) are therefore \(O(\exp(-u_1D_2\cos\gamma))\). The
components in \(I\) are
\(e^{-D_1u_1}u_1^{-1/2}(c_\omega\mathbf v_\omega+O(u_1^{-1}))\), exactly as in
Lemma~\ref{le:rank}. In the Taylor expansion of
\(P(\mathbf F_+)-P(\mathbf F_-)\), the gradient in the later blocks is bounded
and multiplies an exponentially smaller difference. The gradient in \(I\)
gives a leading term of order \(e^{-D_1u_1}u_1^{-\lambda-1/2}\) with the
nonzero factor \(c_\omega\,\mathbf w\cdot\mathbf v_\omega\). The terms at
least quadratic in the difference are \(O(e^{-2D_1u_1}/u_1)\). This
contradicts the bound on \(P(\mathbf F_\pm)\) as before. The earlier blocks
never had to be continued.
\end{proof}

\subsection{Sampling near a pole}

A \emph{center} is a pair \(A=(k,b)\) with an integer \(k\ge1\) and
\(b\in\C^\times\). It stands for the leading term \(b\tau^{-k}\) of an input in
a local parameter \(\tau\) at a pole. Fix \(\zeta\) with \(|\zeta|=1\) and
put \(\tau_N=\zeta q^N\). For a center \(A=(k,b)\) choose
\(p=p(A)\in\mathbb Z\) with \(\sqrt a\le|q^{1+p}/b|\le1/\sqrt a\), by rounding
on the logarithmic scale, and put \(\xi(A)=q^{1+p}\zeta^k/b\). Then
\begin{equation}\label{eq:center}
 b\,\tau_N^{-k}=q^{1-(kN-p)}/\xi(A).
\end{equation}
Since \(\sqrt a>5/8\) by Proposition~\ref{pr:numbers}, the number \(\xi(A)\) lies
in the band \(5/8<|\xi|<8/5\) of Proposition~\ref{pr:full}. For a finite set
\(\mathcal A\) of centers we choose \(\zeta\) such that \(\xi(A)\ne1\) for every
\(A\in\mathcal A\). Only finitely many \(\zeta\) are excluded.

\begin{lemma}\label{le:sample}
Let \(\mathcal A\) be a finite set of centers, let \(\zeta\) be as above, and
let \(d\ge1\).
\begin{enumerate}
\item[(a)] There are \(\sigma_0>0\) and \(N_0\) such that for \(N\ge N_0\),
\(A=(k,b)\in\mathcal A\) and \(j<d\) the function
\(\sigma\mapsto(\Theta^j\mathcal F)(b\tau_N^{-k}e^\sigma)\) is holomorphic on
\(|\sigma|\le\sigma_0\) and bounded there independently of \(N\).
\item[(b)] The numbers \(\mathbf X_{A,j}(N)=(\Theta^j\mathcal F)(b\tau_N^{-k})\) have
asymptotic expansions in \(t=1/N\) of the form \eqref{eq:formal}, with constant
term \(-B_*\) for \(j=0\) and \(0\) for \(j>0\), and with germs
\[
 H_{A,j}(y)=\frac2k\,e^{py/k}J(y/k)\Bigl[(-\xi\partial_\xi)^j
 \mathcal L(y/k,\xi)\Bigr]_{\xi=\xi(A)},\qquad p=p(A).
\]
\item[(c)] The formal series of (b), for \(A\in\mathcal A\) and \(j<d\), are
algebraically independent over \(\C\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put \(m=kN-p\). By \eqref{eq:center},
\(b\tau_N^{-k}e^\sigma=q^{1-m}/(\xi(A)e^{-\sigma})\). For small \(\sigma_0\) the
numbers \(\xi(A)e^{-\sigma}\) stay in a compact subset of the band that avoids a
neighborhood of \(1\). By Theorem~\ref{th:census}\,(c) the only pole of \(R\) of
the form \(q^{1-m}/\xi\) with \(\xi\) in the band is \(1/\lambda_m\), at
\(\xi=\lambda_m/q^{m-1}\), and this number tends to \(1\). So the functions
are holomorphic for large \(N\). Since \(z\,d/dz=-\xi\,\partial_\xi\) for
\(z=q^{1-m}/\xi\), Proposition~\ref{pr:full} with \(j\) derivatives bounds them.
Indeed \(J=O(\sqrt x)\), and \((-\xi\partial_\xi)^j\mathcal L\) has at most a
simple pole at \(x=0\), locally uniformly in \(\xi\), by \eqref{eq:kernel}.

(b) Substitute \(y=kx\) in \eqref{eq:Lap} with \(m=kN-p\). Then
\(e^{-mx}=e^{-Ny}e^{py/k}\), and \(dx=dy/k\). Integrating the convergent
expansion of \(H_{A,j}\) term by term on a short initial interval gives the
expansion to every order. The rest of the integral and the remainder in
\eqref{eq:Lap} are exponentially small in \(N\).

(c) Group the series by the order \(k\) of the center, in increasing order of
\(k\), and apply Lemma~\ref{le:blocks} with the endpoints \(k\omega_m\) for
large \(m\), where \(\omega_m\) is as in Lemma~\ref{le:sites}.
By Lemma~\ref{le:sites}, \(J\) and \(\mathcal L(\cdot,\xi)\) continue along the open
segment from \(0\) to \(\omega_m\), and at \(\omega_m\) we have
\(J(x)=j_m(x-\omega_m)^{1/2}+\dots\) with \(j_m\ne0\), while \(\mathcal L\) has a
simple pole with residue \(\xi^m\). The series \eqref{eq:kernel} converges
normally, so \((-\xi\partial_\xi)^j\mathcal L\) has residue \((-m)^j\xi^m\) there.
Since \(x-\omega_m=(y-k\omega_m)/k\) and \(e^{\omega_m}=q^{-m}\), the coefficient
of \((y-k\omega_m)^{-1/2}\) in \(H_{A,j}\) is
\begin{equation}\label{eq:centerrow}
 \frac{2j_m}{\sqrt k}\,e^{p\omega_m}(-m)^j\xi(A)^m
 =\frac{2j_m}{\sqrt k}\,(-m)^j\Bigl(\frac{q\zeta^k}{b}\Bigr)^m .
\end{equation}
For a center of order \(k'>k\), the point \(y/k'\) runs over the segment from
\(0\) to \((k/k')\omega_m\), which lies inside the open segment to \(\omega_m\),
endpoint included. So the later blocks are holomorphic along the segment and at
its end. It remains to show that the vectors \eqref{eq:centerrow} span, for a
fixed \(k\). A linear functional vanishing on them gives
\(\sum_bP_b(m)\alpha_b^m=0\) for all large \(m\), with \(\alpha_b=q\zeta^k/b\) and
polynomials \(P_b\) of degree less than \(d\). The bases \(\alpha_b\) are
distinct. As in the proof of Theorem~\ref{th:independence}, applying the shift
minus \(\alpha_{b'}\), raised to the power \(d\), for every \(b'\ne b\), shows
\(P_b=0\).
\end{proof}

We shall use Lemma~\ref{le:sample} in the following form. Let \(P^\sharp\) be a
polynomial with constant coefficients in finitely many symbols \(\mathbf X_{A,j}\). If
\(P^\sharp(\mathbf X(N))=O(a^N)\), then \(P^\sharp\) vanishes at the formal series of
Lemma~\ref{le:sample}\,(b). Indeed \(P^\sharp(\mathbf X(N))\) has the asymptotic expansion
obtained by substituting these series. A first nonzero term \(c\,t^\lambda\)
would give \(|P^\sharp(\mathbf X(N))|\ge|c|N^{-\lambda}/2\) for large \(N\). By
Lemma~\ref{le:sample}\,(c) we conclude \(P^\sharp=0\).

\subsection{The local theorem}

Let \(\mathbb L=\operatorname{Frac}\C\{\tau\}\) be the field of convergent
Laurent series. If \(w\in\mathbb L\) has a pole at \(\tau=0\), then \(w\) is
holomorphic on a punctured disk about zero, and \(R^{(j)}(w(\tau))\) is
meromorphic there, because \(R\) is meromorphic in the plane. We regard these
functions as elements of the field of germs of meromorphic functions on
punctured disks about zero, which contains \(\mathbb L\).

\begin{proposition}\label{pr:local}
Let \(w_1,\dots,w_n\in\mathbb L\) be distinct, each with a pole at \(\tau=0\).
For every \(\ell\ge0\) the functions \(R^{(j)}(w_i(\tau))\), \(0\le j\le\ell\),
\(1\le i\le n\), are algebraically independent over \(\mathbb L\).
\end{proposition}

\begin{proof}
Write \(w_i=b_i\tau^{-k_i}\exp(\varkappa_i(\tau))\) with \(k_i\ge1\),
\(b_i\ne0\) and \(\varkappa_i\in\tau\C\{\tau\}\), using the logarithm that
vanishes at \(1\). Call \(A_i=(k_i,b_i)\) the center of \(w_i\), and let
\(\mathcal A\) be the set of centers. Inputs with the same center have distinct
shifts \(\varkappa_i\). Put \(d=\ell+1\). By the remark at the start of the
section it suffices to prove that the functions \((\Theta^j\mathcal F)(w_i)\),
\(j<d\), are independent over \(\mathbb L\).

Suppose they are not. Clearing denominators gives a nonzero polynomial
\(P\in\C\{\tau\}[\mathbf Y_{i,j}]\) with \(P\bigl((\Theta^j\mathcal F)(w_i)\bigr)=0\).
Introduce symbols \(\mathbf X_{A,h}\) for \(A\in\mathcal A\) and \(h\ge0\). In the ring
\(\C[\mathbf X_{A,h}][[\tau]]\) consider the substitution
\begin{equation}\label{eq:translate}
 \mathbf Y_{i,j}\longmapsto\sum_{r\ge0}\frac{\varkappa_i(\tau)^r}{r!}\,\mathbf X_{A_i,j+r}.
\end{equation}
It is well defined coefficientwise because \(\varkappa_i(0)=0\). We claim that
the image of \(P\) is nonzero. Let \(n_A\) be the number of inputs with center
\(A\), and set \(\mathbf X_{A,h}=0\) for \(h\ge dn_A\). Read \(\mathbf X_{A,h}\) as the \(h\)-th
derivative at zero of the polynomial \(\mathbf p_A(\mathbf T)=\sum_{h<dn_A}\mathbf X_{A,h}\mathbf T^h/h!\).
Then the specialized right side of \eqref{eq:translate} is
\(\mathbf p_A^{(j)}(\varkappa_i)\). The map that sends a polynomial of degree less
than \(dn_A\) to its derivatives of order less than \(d\) at the \(n_A\)
distinct points \(\varkappa_i\) of \(\mathbb L\) is a bijection. Its kernel
consists of polynomials divisible by \(\prod_i(\mathbf T-\varkappa_i)^d\), which has
degree \(dn_A\). So the specialized substitution is an invertible linear change
of variables over \(\mathbb L\), and it does not kill \(P\). Different centers
use disjoint symbols. Since the specialization is the image of
\eqref{eq:translate} under \(\mathbf X_{A,h}\mapsto0\), the claim follows. Hence the image
of \(P\) has the form
\[
 \tau^hP^\sharp(\mathbf X)+O(\tau^{h+1}),\qquad 0\ne P^\sharp\in\C[\mathbf X_{A,j}],
\]
for some \(h\ge0\). Let \(P_{\le h}\) be the polynomial obtained from \(P\) by the
substitution \eqref{eq:translate} truncated at \(r\le h\). It has coefficients in
\(\C\{\tau\}\), it involves finitely many symbols, and \(P_{\le h}\equiv\tau^hP^\sharp\)
modulo \(\tau^{h+1}\).

Now evaluate at \(\tau_N=\zeta q^N\), with \(\zeta\) chosen for \(\mathcal A\)
as before Lemma~\ref{le:sample}. Put \(\mathbf X_{A,j}(N)=(\Theta^j\mathcal F)(b\tau_N^{-k})\)
for \(A=(k,b)\). The function \(\phi(\sigma)=(\Theta^j\mathcal F)(b\tau_N^{-k}e^\sigma)\)
satisfies \(\phi^{(r)}(0)=\mathbf X_{A,j+r}(N)\), because \(\Theta\) is the derivative in
\(\sigma\). By Lemma~\ref{le:sample}\,(a), applied with \(d+h\) in place of \(d\),
and Cauchy's estimates on \(|\sigma|\le\sigma_0\),
\[
 (\Theta^j\mathcal F)(w_i(\tau_N))=\phi(\varkappa_i(\tau_N))
 =\sum_{r=0}^h\frac{\varkappa_i(\tau_N)^r}{r!}\mathbf X_{A_i,j+r}(N)+O(a^{N(h+1)}),
\]
uniformly in \(N\), since \(\varkappa_i(\tau_N)=O(a^N)\). All these numbers are
bounded in \(N\). The relation holds at \(\tau_N\) for large \(N\), so
\[
 0=P_{\le h}(\mathbf X(N))+O(a^{N(h+1)})=\tau_N^hP^\sharp(\mathbf X(N))+O(a^{N(h+1)}).
\]
Thus \(P^\sharp(\mathbf X(N))=O(a^N)\), and the consequence of Lemma~\ref{le:sample} gives
\(P^\sharp=0\). This is a contradiction.
\end{proof}

No comparison is needed between the remainder \(O(\theta^m)\) of
Proposition~\ref{pr:full} and the distance between inputs with the same
center. The order \(h\) is found algebraically, before any evaluation.

\subsection{Meromorphic inputs on a surface}

\begin{proof}[Proof of Theorem~\ref{th:inputs}]
Repeated inputs add no generators, so we may assume that \(w_1,\dots,w_n\) are
distinct, with \(n=s\). Let \(\mathsf S^\circ\) be \(\mathsf S\) with the poles of
all \(w_i\) removed. It is connected, since the poles form a closed discrete set
and a path can be moved off it. On \(\mathsf S^\circ\) every \(R^{(j)}(w_i)\) is
meromorphic, because \(w_i\) is holomorphic and nonconstant there. So an
algebraic relation between germs at one point holds on all of
\(\mathsf S^\circ\).

Suppose the germs \(R^{(j)}(w_i)\), \(j\le\ell\), are algebraically dependent
over \(\mathrm{Mer}(\mathsf S)\). Choose a dependent subfamily \(\Sigma\) of
least cardinality and a nonzero polynomial \(P\) over \(\mathrm{Mer}(\mathsf S)\)
with \(P(\Sigma)=0\). Every element of \(\Sigma\) occurs in \(P\), by minimality.
Choose an input \(w_i\) that occurs in \(\Sigma\) and a pole \(\mathsf p\) of
\(w_i\). Call an element \(R^{(j)}(w_{i'})\) of \(\Sigma\) \emph{active} if
\(w_{i'}\) has a pole at \(\mathsf p\), and \emph{inactive} otherwise. Write
\[
 P=\sum_\alpha K_\alpha\cdot(\text{active monomial})^\alpha ,
\]
where the \(K_\alpha\) are polynomials over \(\mathrm{Mer}(\mathsf S)\) in the
inactive elements, not all zero. The inactive elements form a proper
subfamily of \(\Sigma\), so they are independent, and each nonzero \(K_\alpha\)
is a nonzero meromorphic function on \(\mathsf S^\circ\). It extends
meromorphically to \(\mathsf p\). Indeed every inactive input is holomorphic
at \(\mathsf p\), and if its value there is a pole of \(R^{(j)}\), the
composition still has a pole of finite order, since the input is nonconstant.
The extension is not the zero germ, by the identity theorem on the connected
set \(\mathsf S^\circ\).

Take a local parameter \(\tau\) at \(\mathsf p\). The relation becomes a nonzero
polynomial relation over \(\mathbb L\) among the active elements, on a
punctured disk. The active inputs are distinct elements of \(\mathbb L\), by
the identity theorem, and each has a pole at \(\tau=0\). This contradicts
Proposition~\ref{pr:local}.

Hence the germs are independent over \(\mathrm{Mer}(\mathsf S)\). They are then
independent over the subfield \(\C(w_1,\dots,w_n)\), and the formula for the
absolute transcendence degree follows from the tower law.
\end{proof}

\begin{corollary}\label{co:Rcurves}
Let \(\mathsf C\subset\C^n\) be an irreducible complex algebraic curve, and
discard the coordinate functions that are constant on \(\mathsf C\). Let \(s\) be
the number of distinct functions among the remaining coordinates
\(z_1,\dots,z_n\). On any nonempty open subset of \(\mathsf C\) on which the
\(R(z_i)\) are holomorphic, the Zariski closure of the image of
\((R(z_1),\dots,R(z_n))\) has dimension \(s\), and the Zariski closure of the
graph \((z_i,R(z_i))_i\) has dimension \(1+s\). In particular the image closure
is a curve exactly when all remaining coordinates coincide.
\end{corollary}

\begin{proof}
Let \(\mathsf X\) be the smooth compact model of \(\mathsf C\). Each remaining
coordinate is a nonconstant meromorphic function on the compact connected
surface \(\mathsf X\), so it has a pole. The coordinates generate a field of
transcendence degree one. A polynomial vanishes on the image of the open set if
and only if it vanishes on the corresponding germs, by the identity theorem on
\(\mathsf X\) with the poles of the retained inputs removed, where the outputs
are meromorphic. So the coordinate ring of the image closure is the ring
generated by the germs \(R(z_i)\), and its dimension is the transcendence
degree of their field. The same argument applies to the graph after adjoining
the input coordinates \(z_i\). Theorem~\ref{th:inputs}
with \(\ell=0\) gives \(s\) for the outputs and \(1+s\) for the graph.
\end{proof}

\begin{remark}\label{re:inputexamples}
In the parameter \(\tau=1/z\) the inputs \(z,-z,z^2\) have the centers
\((1,1)\), \((1,-1)\) and \((2,1)\). The first two are separated by the spanning
step of Lemma~\ref{le:sample}\,(c), which uses both parities of \(m\). The third
lies in a later block. The inputs \(z\), \(z+1\) and \(z+1+z^{-8}\) have the
single center \((1,1)\) with shifts \(0\), \(\log(1+\tau)\) and
\(\log(1+\tau+\tau^9)\). They are separated by the translation
\eqref{eq:translate} alone. By Theorem~\ref{th:inputs} on the Riemann sphere,
in both cases the jets through order \(\ell\) have transcendence degree
\(3(\ell+1)\) over \(\C(z)\). The inputs \(b_iz\) recover the case \(Y_i=R\) of
Theorem~\ref{th:independence}.

The pole hypothesis cannot be dropped. On a disk on which \(w(z)=z\) has no
pole, the functions \(R^{(j)}(w)\) belong to the field of meromorphic functions
on the disk. Nor can the conclusion be read off the positions of the poles of
\(R\). The function \(P_*\) of Section~\ref{se:asymptotic} has the geometric
poles \(Q^{-j}\), and \(P_*(z)-QP_*(Qz)=1/(1-z)\) is an algebraic relation
between two distinct inputs.
\end{remark}
\section{Nearby critical orders}\label{se:orders}

The quadratic order of the critical point enters the analysis of
Sections~\ref{se:inverse}--\ref{se:asymptotic} at one place, the square root
\(u=\sqrt h\). This section replaces it by the root \(u_d=h_d^{1/d}\) of the
inverse branch of the fixed point of real critical order \(d\) near \(2\), and
proves Theorem~\ref{th:orders}.

The amplitude law changes with \(d\). The factor \(m^{-3/2}\) of
Theorem~\ref{th:census}\,(e) comes from the branch point of \(u\) at the end of
the slit, whose jump produces Taylor coefficients of order \(j^{-3/2}\).
At order \(d\) the two boundary values of \(u_d\) on the slit are
\(|h_d|^{1/d}e^{\mp i\pi/d}\). Since \(\sin(\pi/d)\ne0\), the jump is a
nonzero multiple of \(|h_d|^{1-1/d}\), and its Laplace integral gives Taylor
coefficients of order \(j^{-(2-1/d)}\).

The census changes in a subtler way. Continuity in \(d\) moves the poles of
\(R_d\), but it cannot show that every eigenvalue stays visible, since poles can
split (Remark~\ref{o:re:split}). We count instead the spectrum outside each
reciprocal circle with algebraic multiplicity, by restoring the middle row in
the elimination of Section~\ref{se:elim}. At \(d=2\) every eigenvalue outside
the circle is simple and visible by Theorem~\ref{th:census}. This saturation
persists for nearby \(d\) on one circle, and the large-\(m\) analysis carries it
to all larger circles.

Subsection~\ref{o:su:fixed} constructs the fixed points from the work of
Gorbovickis and Yampolsky~\cite{GY} and of Epstein~\cite{Epstein}.
Subsections~\ref{o:su:operator}--\ref{o:su:circles} repeat the large-\(m\)
analysis at order \(d\). Subsection~\ref{o:su:uniform} makes the constants
independent of \(d\), Subsection~\ref{o:su:exterior} counts the exterior
spectrum, and Subsection~\ref{o:su:census} proves the census.
Subsection~\ref{o:su:rational} finds exact eigenvalues at rational orders, and
Subsection~\ref{o:su:deficit} relates the number of poles to the visibility of
the spectrum on a larger interval.

Throughout this section \(d>1\) denotes the critical order. The Taylor
coefficients \(d_m\) of \(R\) do not appear, and we write \(d_m^*\) for the
order-\(d\) analogue of the number of Section~\ref{se:elim}, with the order
implicit.

\subsection{The fixed points}\label{o:su:fixed}

We consider even maps \(g_d(x)=f_d(|x|^d)\) of \([-1,1]\), with \(f_d\) real
analytic near \([0,1]\) and \(f_d'<0\) on \([0,1]\), normalized by
\begin{equation}\label{o:eq:fixed}
 g_d(0)=1,\qquad -1<q_d=g_d(1)<0,\qquad g_d(g_d(q_dx))=q_dg_d(x).
\end{equation}
For \(d=2\) this is \eqref{eq:feig}, and we write \(g_2=g\), \(q_2=q\),
\(f_2=f\), \(h_2=h\). Put \(a_d=-q_d\) and \(Q_d=a_d^d\).
In the variable \(t=|x|^d\), and provided \(f_d>0\) on \([0,Q_d]\), the
equation \eqref{o:eq:fixed} reads
\begin{equation}\label{o:eq:S}
 S_d(t)=f_d(Q_dt)^d,\qquad f_d(S_d(t))=q_df_d(t)\qquad(0\le t\le1).
\end{equation}
Let \(h_d\) be the inverse of \(f_d\) on \([0,1]\). It is defined and
decreasing on \([q_d,1]\), with \(h_d(1)=0\), \(h_d(q_d)=1\) and
\(h_d(0)=\psi_d\), the zero of \(f_d\). For \(y\in[q_d,1]\) put \(t=h_d(y)\).
Since \(S_d(t)\in(0,1]\) and \(f_d(S_d(t))=q_dy\), we get
\(h_d(q_dy)=f_d(Q_dt)^d\). The \(d\)-th root of this positive number is
\(f_d(Q_dt)\), so
\begin{equation}\label{o:eq:FE}
 h_d\bigl(h_d(q_dy)^{1/d}\bigr)=Q_d\,h_d(y)\qquad(q_d\le y\le1).
\end{equation}
At \(d=2\) we use the following facts proved above. The function \(h\) is
univalent on \(\C\setminus((-\infty,-1/a]\cup[1/a^2,\infty))\)
(Section~\ref{se:setting}), and by \eqref{eq:pick} it maps the upper half-plane
into the lower half-plane. Its only zero there is \(y=1\). By
Lemma~\ref{le:hbounds}, \(|h(y)|<3.045\) for \(|y|\le9/5\), and \(-h(s)<.91\)
for \(1\le s\le9/5\). By Proposition~\ref{pr:numbers}, \(f(Q)>.75\) and
\(.3995<a<.3996\). These numerical bounds rest on the enclosure of the fixed
point in Section~\ref{se:certificates}.

We take two results from the theory of renormalization at non-integer
critical order. The first is the existence and continuity of the fixed point
near the quadratic order, due to Gorbovickis and Yampolsky~\cite{GY}. The
second is the continuation of its inverse branch to both half-planes, taking
the upper half-plane into the lower one. It comes from Epstein's construction
of period-doubling fixed points at every real critical order~\cite{Epstein},
which we identify with the fixed point of~\cite{GY}. Sullivan proved the
corresponding Epstein-class property at quadratic critical
points~\cite{clSullivan}, and Levin and \'Swi\k{a}tek record it for all real
orders~\cite[Section~1.2]{LS}.

\begin{lemma}[Fixed points near the quadratic order]\label{o:le:fixed}
There are an open interval \(J\ni2\) and, for each \(d\in J\), a solution
\(g_d\) of \eqref{o:eq:fixed} with \(g_2=g\), with the following properties.
\begin{enumerate}
\item[(a)] As \(d\to2\), \(q_d\to q\), and \(f_d\to f\) uniformly on a complex
neighborhood of \([0,1]\). Also \(f_d>0\) on \([0,Q_d]\), so \eqref{o:eq:S}
and \eqref{o:eq:FE} hold.
\item[(b)] Let \(1<\kappa'<1/a\). For \(d\) close enough to \(2\) the function
\(h_d\) extends holomorphically to a neighborhood of the closed disk
\(|y|\le\kappa'\). As \(d\to2\), \(h_d\to h\) uniformly on this disk.
\item[(c)] The extension maps the points of this neighborhood in the upper
half-plane into the lower half-plane, and it is real on the real axis.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Existence and convergence near the interval.}
Gorbovickis and Yampolsky work in the even analytic-profile class of maps
\(x\mapsto\Psi(-|x|^{\alpha})\) of \([-1,1]\). Here \(\Psi\) is
real-symmetric, holomorphic on a complex neighborhood of \([-1,0]\) and
univalent near \([-1,0]\), with \(\Psi(-1)=-1\) and \(-1<\Psi(0)\le1\).
In this proof \(\alpha\) is their critical exponent, not the constant \(1/q\).
Fix a finite set of renormalization combinatorics. They prove the following
for every critical exponent \(\alpha\) in an open interval about \(2\), which
depends on that set~\cite[Theorem~1.7]{GY}. Renormalization has a compact
invariant set on which it is conjugate to a two-sided
shift~\cite[Theorem~1.7(i)]{GY}. Every infinitely renormalizable map of the
class with the given combinatorics is attracted to this set at a geometric
rate~\cite[Theorem~1.7(ii)]{GY}. For period-doubling combinatorics the shift
has a single point, so the set is a single fixed point \(F_\alpha\) of
renormalization. Let \(F\) be a fixed point of the class with
period-doubling combinatorics. The distance from \(F\) to \(F_\alpha\) equals
the distance between their \(m\)-th renormalizations, and by~(ii) it tends to
\(0\) as \(m\to\infty\). So every fixed point of the even analytic-profile
class with period-doubling combinatorics equals \(F_\alpha\).
By~\cite[Lemma~2.2]{GY}, whose proof starts from the quadratic
case~\cite[Theorem~1.12]{GY}, the conjugacy depends continuously on
\(\alpha\) and is the identity at \(\alpha=2\). So there are \(r_0>0\) and an
interval about \(2\) on which \(F_\alpha(x)=\Psi_\alpha(-|x|^\alpha)\).
Here \(\Psi_\alpha\) is holomorphic on the \(r_0\)-neighborhood of \([-1,0]\)
and univalent near \([-1,0]\), and \(\Psi_\alpha\to\Psi_2\) uniformly on that
neighborhood as \(\alpha\to2\).

The map \(F_\alpha\) is even. The restrictive interval of a fixed even map is
symmetric. Its two endpoints have the same return value, since the normalized
map has equal endpoint values. The return is even and strictly monotone on
either side of its sole turning point on that interval, so the endpoints have
equal moduli. So the affine rescaling in the renormalization of \(F_\alpha\)
is linear. Thus \(F_\alpha(F_\alpha(s_\alpha x))=s_\alpha F_\alpha(x)\) with a
real \(s_\alpha\). The critical value \(c_\alpha=F_\alpha(0)\) satisfies
\(|c_\alpha|\le1\). It is not zero, since the critical point of a
renormalizable map is not fixed. The map
\(g_\alpha(x)=F_\alpha(c_\alpha x)/c_\alpha\) satisfies \(g_\alpha(0)=1\) and
\(g_\alpha(g_\alpha(s_\alpha x))=s_\alpha g_\alpha(x)\). At \(x=0\) this gives
\(s_\alpha=g_\alpha(1)\). The quadratic function \(g\), rescaled to the
normalization of~\cite{GY}, is an analytic fixed point with period-doubling
combinatorics. So it equals \(F_2\) after rescaling, and \(g_2=g\).
Put \(d=\alpha\) and \(f_d(t)=\Psi_d(-|c_d|^dt)/c_d\). Then
\(g_d(x)=f_d(|x|^d)\). Since \(c_d\to c_2\) and \(\Psi_d\to\Psi_2\), we get
\(f_d\to f\) uniformly on a complex neighborhood of \([0,1]\), and
\(q_d=g_d(1)\to q\). So \(-1<q_d<0\) for \(d\) near \(2\), and \(g_d\) solves
\eqref{o:eq:fixed}. By Cauchy's estimate \(f_d'\to f'\) near \([0,1]\), so
\(f_d'<0\) on \([0,1]\). Since \(f(Q)>.75\), also \(f_d(Q_d)>0\), and
\(f_d>0\) on \([0,Q_d]\) because \(f_d\) decreases. This proves~(a).

\emph{Local inverses.}
Since \(f'\ne0\) on \([0,1]\), the inverse function theorem with a parameter
gives the following. There is a convex open neighborhood \(\mathcal N_0\) of
\([q,1]\), symmetric about the real axis, such that for \(d\) near \(2\) the
inverse \(h_d\) is defined and holomorphic on \(\mathcal N_0\), and
\(h_d\to h\) uniformly on \(\mathcal N_0\). By \eqref{o:eq:FE} and the
identity theorem, \eqref{o:eq:FE} holds on every connected open set containing
\([q_d,1]\) on which both sides are holomorphic.

\emph{Continuation to the half-planes.}
We obtain this continuation from Epstein's construction of fixed points at
real critical order~\cite{Epstein}. The letters \(\mu\), \(z_1\), \(\varpi\),
\(\Phi\), \(v\), \(H\), \(b\) and \(w\) are local to this proof.
For real numbers \(\xi_1<\xi_2\) let
\(\Omega(\xi_1,\xi_2)=\C\setminus\bigl((-\infty,\xi_1]\cup[\xi_2,\infty)\bigr)\).
A function \(\Phi\) is anti-Herglotz if it is holomorphic on \(\C\setminus\R\),
satisfies \(\Phi(\bar z)=\overline{\Phi(z)}\), and maps the upper half-plane
into the closed lower half-plane. If \(\Phi\) is not constant, it maps the
upper half-plane into the open lower half-plane, by the open mapping theorem.
Its derivative is then strictly negative on every real interval on which it is
holomorphic~\cite[Section~2]{Epstein}.

Take \(p=\nu=1\) and \(r=d\) in~\cite[Theorem~1(i)]{Epstein}, in Epstein's
letters. The condition~\cite[(3.6)]{Epstein} of that theorem becomes
\(d-1>0\), so the theorem applies. It gives numbers \(\mu,z_1\in(0,1)\) and two
anti-Herglotz functions \(\Phi\) and \(v\) with the following
properties~\cite[Section~3, (3.4) and~(3.5)]{Epstein}. The function \(\Phi\) is
holomorphic on \(\Omega(-1/\mu,\varpi)\) for some \(\varpi>1\), with
\(\Phi(0)=1\) and \(\Phi(1)=0\). The function \(v\) is holomorphic on
\(\Omega(-1/\mu,1)\), and \(v=z_1\Phi^{1/d}\) there, with the principal root.
Finally \(\Phi(z)=\mu^{-d}\Phi(v(-\mu z))\) for \(z\in\Omega(-1/\mu,\varpi)\).
Put \(H=z_1^d\Phi\). Then \(H\) is anti-Herglotz and holomorphic on
\(\Omega(-1/\mu,\varpi)\), \(H=v^d\) on \(\Omega(-1/\mu,1)\), and
\begin{equation}\label{o:eq:epH}
 H\bigl(v(-\mu z)\bigr)=\mu^dH(z)\qquad\bigl(z\in\Omega(-1/\mu,\varpi)\bigr).
\end{equation}

We first read off the behavior on the real axis. The function \(H\)
decreases strictly on \((-1/\mu,\varpi)\), and its only zero there is \(1\).
So \(H>0\) on \((-1/\mu,1)\). There \(v=H^{1/d}\) is positive and strictly
decreasing, with \(v(0)=z_1\) and \(v(y)\to0\) as \(y\to1\).
Let \(-1/\mu<y<1\). Then \(-\mu y\in(-\mu,1)\), and \(v(-\mu y)\) is a real
point of the domain of \(H\). By \eqref{o:eq:epH},
\(H(v(-\mu y))=\mu^dH(y)>0\), so \(v(-\mu y)\in(-1/\mu,1)\). Taking positive
\(d\)-th roots gives
\begin{equation}\label{o:eq:epv}
 v\bigl(v(-\mu y)\bigr)=\mu\,v(y)\qquad(-1/\mu<y<1).
\end{equation}
At \(z=1\), \eqref{o:eq:epH} gives \(H(v(-\mu))=0\), so \(v(-\mu)=1\).

Next we find the restrictive interval. Since \(v(0)>0\) and \(v(y)\to0\) as
\(y\to1\), the decreasing function \(v\) has exactly one fixed point \(x_*\)
in \((0,1)\). The function \(v\) exchanges the two half-planes, and it maps
\((0,1)\) into \((0,z_1)\). So \(v\) and \(w=v\circ v\) are holomorphic
self-maps of \(\Omega(0,1)\). This domain is simply connected and is not the
plane. By the Riemann mapping theorem and Schwarz's lemma, a holomorphic
self-map of it with two fixed points is the identity. The map \(w\) fixes
\(x_*\). It is not the identity, since \(w(y)\to v(0)=z_1<1\) as \(y\to1\).
So \(x_*\) is the only fixed point of \(w\) in \((0,1)\). The function \(w\)
is continuous and increasing on \([0,1)\), with \(w(0)=v(z_1)>0\). Hence
\(w(y)>y\) for \(0\le y<x_*\), and \(w(y)<y\) for \(x_*<y<1\).
At \(y=-\mu\), \eqref{o:eq:epv} gives \(w(\mu^2)=\mu\,v(-\mu)=\mu>\mu^2\),
and therefore \(\mu^2<x_*\). Put \(b=x_*/\mu\), so that \(\mu<b<1/\mu\).
At \(y=-b\), \eqref{o:eq:epv} gives \(x_*=w(x_*)=\mu\,v(-b)\), so
\(v(-b)=b\). Since \(-b<-\mu\) and \(v\) decreases, \(b=v(-b)>v(-\mu)=1\).

Now we build the real fixed point. The function \(H\) maps \([-b,1]\) onto
\([0,b^d]\), with strictly negative derivative. Let \(\widetilde f\) be its
inverse. It is real analytic near \([0,b^d]\), and \(\widetilde f'<0\) there.
Since \(v(-\mu)=1\), \(v(x_*)=x_*\) and \(v(-b)=b\), we have
\(\widetilde f(0)=1\), \(\widetilde f(1)=-\mu\), \(\widetilde f(x_*^d)=x_*\)
and \(\widetilde f(b^d)=-b\). Put \(G(x)=\widetilde f(|x|^d)\) for
\(|x|\le b\). Let \(|x|\le b\) and \(y=G(x)\). Then \(y\in[-b,1]\) and
\(v(y)=|x|\). The point \(-\mu y\) lies in \([-\mu,\mu b]=[-\mu,x_*]\), so
\(y'=v(-\mu y)\) lies in \([x_*,1]\). By \eqref{o:eq:epv},
\(v(y')=\mu|x|\), hence \(y'=\widetilde f(|\mu x|^d)=G(\mu x)\). Also
\(H(-\mu y)=y'^d\) with \(-\mu y\in[-b,1]\), hence
\(-\mu y=\widetilde f(y'^d)=G(y')\). Therefore
\begin{equation}\label{o:eq:epG}
 G\bigl(G(\mu x)\bigr)=-\mu\,G(x)\qquad(|x|\le b).
\end{equation}

We identify this map with \(g_d\) for \(d\) in the interval of the first
step. Let \(\widehat G(x)=G(bx)/b\) on \([-1,1]\). Then
\(\widehat G(x)=\widehat\Psi(-|x|^d)\) with
\(\widehat\Psi(t)=\widetilde f(-b^dt)/b\). The function \(\widehat\Psi\) is
real-symmetric, holomorphic and univalent near \([-1,0]\), with
\(\widehat\Psi(-1)=-1\) and \(\widehat\Psi(0)=1/b\in(0,1)\). So \(\widehat G\)
belongs to the even analytic-profile class, and
\(\widehat G(\widehat G(\mu x))=-\mu\widehat G(x)\) by \eqref{o:eq:epG}.
We claim that \(\widehat G\) is renormalizable with period two and restrictive
interval \([-\mu,\mu]\). After scaling by \(b\), this is a statement about
\(G\) on \([-b,b]\) and the interval \(I_*=[-x_*,x_*]\), since \(\mu b=x_*\).
The map \(G\) is even and decreasing on \([0,b]\), with \(G(0)=1\),
\(G(x_*)=x_*\) and \(G(1)=-\mu\). So \(G(I_*)=[x_*,1]\), which meets \(I_*\)
only at \(x_*\). Also \(G([x_*,1])=[-\mu,x_*]\subset I_*\), since
\(\mu=x_*/b<x_*\). Now let \(I=[e_1,e_2]\subset[-b,b]\) with \(e_1<0<e_2\) be
an interval such that \(G^2(I)\subset I\) and \(I\) and \(G(I)\) have disjoint
interiors. Put \(\ell=\max(-e_1,e_2)\), so that \(G(I)=[G(\ell),1]\). As
\(0\in I\) and \(1\in G(I)\), the interval \(I\) lies to the left of \(G(I)\),
and \(e_2\le G(\ell)\). If \(\ell>x_*\), then
\(e_2\le G(\ell)<G(x_*)=x_*<\ell\). So \(\ell=-e_1\), and
\(0<G(\ell)<x_*\). Then \(G^2(I)\) contains \(G(G(\ell))>G(x_*)=x_*>e_2\),
which is impossible. Hence \(\ell\le x_*\) and \(I\subset I_*\). This proves
the claim. Differentiating \(\widehat G(\widehat G(\mu x))=-\mu\widehat G(x)\)
at \(x=-1\) gives \((\widehat G^2)'(-\mu)=-\widehat G'(-1)<0\). So the
rescaling of~\cite[Definition~1.3]{GY} is \(x\mapsto-x/\mu\). By evenness and
\eqref{o:eq:epG}, the renormalization of \(\widehat G\) is
\(x\mapsto-\widehat G^2(-\mu x)/\mu=\widehat G(x)\). Thus \(\widehat G\) is a
fixed point of the even analytic-profile class with period-doubling
combinatorics, and \(\widehat G=F_d\) by the first step. Its critical value
is \(c_d=1/b\), so \(g_d(x)=bF_d(x/b)=G(x)\). Hence \(q_d=-\mu\),
\(f_d=\widetilde f\) on \([0,1]\), and \(h_d=H\) on \([q_d,1]\). At \(d=2\)
this shows that \(H\) is the function \(h\) of Section~\ref{se:setting}.

Finally we transfer the mapping property. The function \(H\) is holomorphic
on \(\C\setminus\R\), satisfies \(H(\bar y)=\overline{H(y)}\), and maps the
upper half-plane into the lower half-plane. It is also holomorphic on a
neighborhood of \([q_d,1]\), since \(-1/\mu<-\mu\) and \(1<\varpi\). For \(d\)
near \(2\) let \(D_0\) be a disk about a point of \((q_d,1)\), contained in
\(\mathcal N_0\) and in this neighborhood. On \(D_0\) the function \(H\)
agrees with the local inverse \(h_d\) of the previous step, since they agree
on \(D_0\cap\R\). The sets \(D_0\cup(\mathcal N_0\cap\{\operatorname{Im}y>0\})\)
and \(D_0\cup(\mathcal N_0\cap\{\operatorname{Im}y<0\})\) are connected,
because \(\mathcal N_0\) is convex. So \(H\) agrees with the local inverse on
both of them. We use \(H\) to define \(h_d\) off the real axis. Thus \(h_d\)
has a real-symmetric holomorphic extension to both open half-planes, taking
the upper half-plane into the lower one.

\emph{Normality off the real axis.}
The functions \(h_d\) map the upper half-plane into the lower half-plane.
After a M\"obius map of the lower half-plane onto the unit disk they form a
normal family. On \(\mathcal N_0\cap\{\operatorname{Im}y>0\}\) they converge
to \(h\), whose values there lie in the lower half-plane. So every limit of a
subsequence is holomorphic on the upper half-plane and agrees with \(h\) on
this open set. Hence \(h_d\to h\) locally uniformly on the upper half-plane.
By the symmetry \(h_d(\bar y)=\overline{h_d(y)}\) the same holds on the lower
half-plane.

\emph{Continuation across \([-\kappa',q]\).}
Since \(\kappa'<1/a\), we have \(a\kappa'<1\). For \(y\) in a thin rectangle
\(\mathcal N_1\) about \([-\kappa',1]\), symmetric about the real axis, the
point \(q_dy\) lies near \([q,a\kappa']\subset[q,1)\), hence in
\(\mathcal N_0\). There \(h_d(q_dy)\) lies near
\(h([q,a\kappa'])=[h(a\kappa'),1]\subset(0,1]\). So \(h_d(q_dy)^{1/d}\), with
the principal root, lies near \([h(a\kappa')^{1/2},1]\subset(0,1]\), again in
\(\mathcal N_0\) if the rectangle is thin enough. Put
\[
 \widetilde h_d(y)=Q_d^{-1}h_d\bigl(h_d(q_dy)^{1/d}\bigr)\qquad(y\in\mathcal N_1).
\]
This is holomorphic on \(\mathcal N_1\), it equals \(h_d\) near \([q_d,1]\) by
\eqref{o:eq:FE}, and \(\widetilde h_d\to\widetilde h_2\) uniformly on
\(\mathcal N_1\). At \(d=2\) both sides of \eqref{o:eq:FE} are holomorphic on
\(\mathcal N_1\), so \(\widetilde h_2=h\) there. So \(\widetilde h_d\)
continues \(h_d\) to \(\mathcal N_1\), and the continuation converges
uniformly to \(h\). It agrees with the half-plane extension on
\(\mathcal N_1\cap\{\operatorname{Im}y>0\}\), since both equal \(h_d\) near
\((q_d,1)\) and this set is connected.

\emph{Continuation across \([1,\kappa']\).}
Put \(\phi_d(y)=h_d(q_dy)^{1/d}\). For \(y\) in a thin neighborhood
\(\mathcal N_2\) of \([1,\kappa']\) the point \(q_dy\) lies near
\([-a\kappa',-a]\subset[-\kappa',q]\), hence in \(\mathcal N_1\). There
\(h_d(q_dy)\) lies near \(h([-a\kappa',-a])=[1,h(-a\kappa')]\), a compact
subset of \((0,\infty)\). So \(\phi_d\) is holomorphic on \(\mathcal N_2\) and
\(\phi_d\to\phi_2\) uniformly there.

We first study \(\phi_2\) on \([1,\kappa']\). Since \(|{-a\kappa'}|<1<9/5\),
we have \(1\le h(-a\kappa')<3.045\), so \(\phi_2\) maps \([1,\kappa']\) into
\([1,1.745]\). This interval lies in the real interval where \(h\) is
univalent, and \eqref{o:eq:FE} at \(d=2\) holds on a neighborhood of
\([q,\kappa']\) by continuation. The function \(\phi_2\) is increasing, with
\(\phi_2(1)=1\). Differentiating \eqref{o:eq:FE} at \(y=1\) gives
\(\phi_2'(1)=Q<1\), because \(h'(1)\ne0\). Suppose that \(\phi_2(x)\ge x\) for
some \(x\in(1,\kappa']\), and let \(x_0\) be the least such \(x\). Then
\(x_0>1\) and \(\phi_2(x_0)=x_0\), so \eqref{o:eq:FE} gives
\(h(x_0)=Qh(x_0)\). Hence \(h(x_0)=0\), which contradicts \(x_0\ne1\). So
\(1\le\phi_2(x)<x\) on \((1,\kappa']\). The iterates \(\phi_2^{\circ n}\)
therefore map \([1,\kappa']\) into itself, and
\(\phi_2^{\circ n}(x)\le\phi_2^{\circ n}(\kappa')\) decreases to the only fixed
point \(1\). Let \(D_1\subset\mathcal N_0\) be a closed disk about \(1\).
Choose \(n_0\) with \(\phi_2^{\circ n_0}([1,\kappa'])\) in the interior of
\(D_1\). By continuity there is a thin rectangle
\(\mathcal N_3\subset\mathcal N_2\) about \([1,\kappa']\), symmetric about the
real axis, such that \(\phi_2^{\circ j}(\overline{\mathcal N_3})\) is a compact
subset of \(\mathcal N_2\) for \(j<n_0\) and
\(\phi_2^{\circ n_0}(\overline{\mathcal N_3})\) lies in the interior of
\(D_1\). By induction on \(j\), \(\phi_d^{\circ j}\to\phi_2^{\circ j}\)
uniformly on \(\overline{\mathcal N_3}\) for \(j\le n_0\). Put
\[
 \widehat h_d(y)=Q_d^{-n_0}h_d\bigl(\phi_d^{\circ n_0}(y)\bigr)\qquad(y\in\mathcal N_3).
\]
For \(d\) near \(2\) this is holomorphic on \(\mathcal N_3\), and it converges
uniformly to \(Q^{-n_0}h(\phi_2^{\circ n_0}(y))=h(y)\). Near \(y=1\) the map
\(\phi_d\) sends a small disk about \(1\) into itself, since \(\phi_d(1)=1\)
and \(\phi_d'(1)=Q_d<1\). On that disk \(n_0\) applications of
\eqref{o:eq:FE} give \(\widehat h_d=h_d\). So \(\widehat h_d\) continues
\(h_d\) to \(\mathcal N_3\). It agrees with \(\widetilde h_d\) on the connected
set \(\mathcal N_1\cap\mathcal N_3\) and with the half-plane extension on
\(\mathcal N_3\cap\{\operatorname{Im}y>0\}\), both of which contain points
near \(1\).

\emph{Assembly.}
The four continuations agree on their overlaps, so \(h_d\) is holomorphic on
the union of the two open half-planes, \(\mathcal N_1\) and \(\mathcal N_3\).
This union contains a neighborhood of the closed disk \(|y|\le\kappa'\). Let
\(\eta>0\) be less than the heights of \(\mathcal N_1\) and \(\mathcal N_3\)
near the real axis. On the part of the disk with \(|\operatorname{Im}y|\ge\eta/2\)
the convergence is uniform by normality. The rest lies in compact subsets of
\(\mathcal N_1\cup\mathcal N_3\), where the convergence is uniform by the two
continuation steps. This proves~(b), and~(c) follows from the continuation to
the half-planes and the realness of \(h_d\) on \([q_d,1]\).
\end{proof}

\subsection{The operator and the inverse coordinate}\label{o:su:operator}

For \(d\in J\) let
\begin{equation}\label{o:eq:Td}
 (T_dw)(t)=\frac{w(Q_dt)}{Q_d}+\frac{w(S_d(t))}{S_d'(t)}
\end{equation}
on functions real analytic near \([0,1]\). For \(d=2\) this is the operator
\(T\) of \eqref{eq:T}. For every \(d\) it is the derivative of the return map
\(f\mapsto q_d^{-1}f(f(Q_dt)^d)\) at \(f_d\), with the scale \(q_d\) held
fixed, in the coordinate in which a variation of \(f_d\) is divided by
\(f_d'\). Indeed the derivative at \(f_d\) is
\(\mathcal L_dv=q_d^{-1}\bigl(v(S_d)+f_d'(S_d)\,df_d(Q_dt)^{d-1}v(Q_dt)\bigr)\).
Differentiating \eqref{o:eq:S} gives \(f_d'(S_d)S_d'=q_df_d'\) and
\(S_d'(t)=dQ_df_d(Q_dt)^{d-1}f_d'(Q_dt)\), and these give
\(\mathcal L_d(f_d'w)=f_d'\,T_dw\). Since \(t\mapsto Q_dt\) and \(S_d\) map
\([0,1]\) into \([0,1]\) and \(S_d'\ne0\) there, the functions \(T_d^k1\) are
real analytic near \([0,1]\). Define the resolvent function and its companion
of order \(d\) by
\begin{equation}\label{o:eq:RC}
 R_d(z)=\sum_{k\ge0}(T_d^k1)(1)\,z^k,\qquad
 C_d(z)=\frac{1-e_dz-1/R_d(z)}{z^2},\qquad e_d=(T_d1)(1).
\end{equation}
Thus \(R_2=R\), and \(C_2=C\) is the function of Theorem~\ref{th:independence}.

Fix \(\kappa'=2\), which lies between \(\kappa=9/5\) and \(1/a\). For \(d\)
near \(2\), Lemma~\ref{o:le:fixed} gives \(h_d\) on a neighborhood of
\(|y|\le2\). By Cauchy's estimate \(h_d'\to h'\) uniformly on
\(|y|\le19/10\), and \(h'\ne0\) there because \(h\) is univalent. So
\(h_d'\ne0\) on \(|y|\le19/10\) for \(d\) near \(2\). On \([-19/10,19/10]\)
the function \(h_d\) is real and decreasing, with its only zero at \(1\). By
Lemma~\ref{o:le:fixed}(c) it takes no real value off the real axis. So on
\(|y|\le19/10\) the function \(h_d\) takes values in \((-\infty,0]\) exactly on
\([1,19/10]\). Let \(u_d=h_d^{1/d}\) with the principal root, holomorphic on
the disk \(|y|<19/10\) slit along \([1,19/10)\), and let \(\varrho_d=1/h_d'\).
Following Section~\ref{se:inverse}, define
\begin{equation}\label{o:eq:inverse}
 \DD_dY(y)=\frac{Y(q_dy)}{q_d},\qquad
 \KK_dY(y)=d\,u_d(y)^{d-1}\varrho_d(y)\,Y(u_d(y)),\qquad
 \EE_dY=\frac{Y(q_d)}{\varrho_d(q_d)} .
\end{equation}
Here \(u_d^{d-1}\) is the principal power of \(h_d^{(d-1)/d}\). For \(d=2\)
these are the operators \(\DD,\KK,\EE\) of \eqref{eq:inverse}.

\begin{lemma}\label{o:le:conj}
Let \(v\) be real analytic near \([0,1]\) and put
\(Y=\varrho_d\cdot(v\circ h_d)\) near \([q_d,1]\). Then
\(\varrho_d\cdot((T_dv)\circ h_d)=\DD_d(I+\KK_d)Y\) near \([q_d,1]\). The
input \(1\) corresponds to \(\varrho_d\), and evaluation at \(t=1\) is
\(\EE_d\). Moreover, as germs at \(0\),
\begin{equation}\label{o:eq:source}
 \KK_d(Q_d\varrho_d)(y)=q_d\varrho_d(y/q_d).
\end{equation}
Finally \(u_d(1)=0\) and \(u_d(q_d)=1\).
\end{lemma}

\begin{proof}
We drop the index \(d\). By \eqref{o:eq:S}, \(S(h(y))=h(qy)\), and by
\eqref{o:eq:FE}, \(Qh(y)=h(u(qy))\). Differentiating these gives
\(S'(h(y))=q\varrho(y)/\varrho(qy)\) and \(h'(u(qy))\,q\,u'(qy)=Qh'(y)\).
Hence
\[
 \varrho(y)(Tv)(h(y))
 =\frac{\varrho(y)}{Q}\,\frac{Y(u(qy))}{\varrho(u(qy))}+\frac{\varrho(y)\,Y(qy)}{\varrho(qy)\,S'(h(y))}
 =\frac{Y(u(qy))}{q\,u'(qy)}+\frac{Y(qy)}q .
\]
Since \(u'=h'/(du^{d-1})\), the first term is
\(q^{-1}d\,u(qy)^{d-1}\varrho(qy)Y(u(qy))=\DD\KK Y(y)\). The points \(qy\)
and \(u(qy)\) lie near \([q,1]\) for \(y\) near \([q,1]\), where \(Y\) is
defined. The input \(1\) becomes \(\varrho\), and since \(h(q)=1\), the value
at \(t=1\) is \(Y(q)/\varrho(q)\). For \eqref{o:eq:source}, differentiate
\(h(u(y))=Qh(y/q)\), which is \eqref{o:eq:FE} at \(y/q\). This gives
\(h'(u(y))u'(y)=(Q/q)h'(y/q)\), that is
\(d\,u(y)^{d-1}\varrho(y)\,Q\varrho(u(y))=q\varrho(y/q)\). Finally \(h(1)=0\)
and \(h(q)=1\).
\end{proof}

Let \(M=1.77\) and \(\kappa=9/5\) as before, and let \(X_1\) be the disk
algebra of radius \(M\), with the sup norm \(\|\cdot\|_M\). Let \(V_*\) be the
domain of Lemma~\ref{le:inner}, with the sup norm \(\|\cdot\|_*\) on the algebra
\(A(V_*)\) of functions holomorphic in \(V_*\) and continuous on its closure.
On \(A(V_*)\) the operator \(I+\KK\) is invertible, and
\(W_*=(I+\KK)^{-1}(-Q\varrho)\) satisfies \(-.10884<W_*(0)<-.10853\) by
Proposition~\ref{pr:W0}.

\begin{lemma}\label{o:le:spaces}
There is an open interval \(J_1\subset J\) about \(2\) such that for
\(d\in J_1\) the following hold.
\begin{enumerate}
\item[(a)] \((5/8)^2<a_d<2/5\), \(a_dM<1\), and \(|u_d|<M\) on
\(|y|\le\kappa\) off the slit.
\item[(b)] For \(Y\in X_1\) the function \(\KK_dY\) is holomorphic on the
disk \(|y|<\kappa\) slit along \([1,\kappa)\), bounded by a constant times
\(\|Y\|_M\), and continuous up to both banks of the slit. For
\(1\le s\le\kappa\) the boundary values of \(u_d\) are
\(u_d(s\pm i0)=|h_d(s)|^{1/d}e^{\mp i\pi/d}\), and they lie in \(V_*\).
\item[(c)] \(u_d(\overline{V_*})\) is a compact subset of \(V_*\), and
\(I+\KK_d\) is invertible on \(A(V_*)\). The function
\(W_d=(I+\KK_d)^{-1}(-Q_d\varrho_d)\) satisfies \(W_d(0)\to W_*(0)\) as
\(d\to2\), so \(W_d(0)\ne0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first two statements hold at \(d=2\), since \(.3995<a<.3996\) and
\(1.77\cdot.3996<1\), and they persist since \(a_d\to a\). On
\(|y|\le\kappa\) we have \(|h|<3.045\), so \(\max|h_d|<3.045\) for \(d\) near
\(2\), and \(|u_d|<3.045^{1/d}<1.77\) for \(d\) near \(2\).

(b) The function \(h_d\) is holomorphic and does not take values in
\((-\infty,0]\) on the slit disk. So \(u_d\) and \(u_d^{d-1}\) are holomorphic
there, and \(\KK_dY\) is defined because \(|u_d|<M\). The bound holds because
\(\varrho_d\) is bounded on \(|y|\le\kappa\). Since \(h_d\) is real and
decreasing on \([1,\kappa]\) with \(h_d'<0\), for \(s>1\) the value
\(h_d(s+i\epsilon)\) approaches the negative number \(h_d(s)\) from the lower
half-plane as \(\epsilon\downarrow0\). This gives the boundary values, which
are continuous in \(s\) and tend to \(0\) as \(s\to1\). Also
\(u_d^{d-1}\to0\) at \(y=1\), so \(\KK_dY\) is continuous at \(1\). At \(d=2\)
the boundary values are \(\mp i\sqrt{-h(s)}\), which lie on the segment
\([-i\sqrt{.91},i\sqrt{.91}]\), since \(-h(s)<.91\) there. As \(d\to2\) the
boundary values converge to these uniformly in \(s\in[1,\kappa]\), because
\(h_d\to h\) uniformly. The segment is a compact subset of the open set
\(V_*\), so the boundary values lie in \(V_*\) for \(d\) near \(2\).

(c) The closure of \(V_*\) lies in the open unit disk, where
\(\operatorname{Re}h>0\) by Lemma~\ref{le:hbounds}\,(iii). So \(h_d\) has no
zero near \(\overline{V_*}\) for \(d\) near \(2\), and \(u_d\to u\),
\(u_d^{d-1}\to u\) and \(\varrho_d\to\varrho\) uniformly on \(\overline{V_*}\).
The set \(u(\overline{V_*})\) is a compact subset of \(V_*\). Let \(\delta_0\)
be its distance to the complement of \(V_*\). For \(d\) near \(2\),
\(u_d(\overline{V_*})\) lies within \(\delta_0/2\) of it. For \(Y\in A(V_*)\)
and \(y\in\overline{V_*}\), Cauchy's estimate on disks of radius
\(\delta_0/2\) gives
\(|Y(u_d(y))-Y(u(y))|\le2\|Y\|_*|u_d(y)-u(y)|/\delta_0\). Hence
\(\|\KK_d-\KK\|\to0\) in operator norm on \(A(V_*)\). Since \(I+\KK\) is
invertible, so is \(I+\KK_d\) for \(d\) near \(2\), and
\((I+\KK_d)^{-1}\to(I+\KK)^{-1}\) in norm. Also
\(Q_d\varrho_d\to Q\varrho\) in \(A(V_*)\). So \(W_d\to W_*\) uniformly on
\(\overline{V_*}\), and in particular \(W_d(0)\to W_*(0)\ne0\).
\end{proof}

From now on \(d\in J_1\). Put \(\sigma_d=2-1/d\) and \(\beta_d=-h_d'(1)>0\).
Let \(\rho=\max_{\overline{V_*}}|y|\) as in Section~\ref{se:asymptotic}, and
let \(\theta\) satisfy \(\max(a_dM,\,M/\kappa,\,\rho)<\theta<1\). Implied
constants may depend on \(d\) and \(\theta\), but not on \(m\), \(j\) or
\(\zeta\).

\subsection{The slit}\label{o:su:slit}

For \(Y\in X_1\) Cauchy's formula on the boundary of the slit disk splits the
Taylor coefficients of \(\KK_dY\) at \(0\) as
\([\KK_dY]_j=[\mathcal A_dY]_j+[\mathcal B_dY]_j\). Here
\([\mathcal A_dY]_j\) is the integral of \(\KK_dY(y)y^{-j-1}/(2\pi i)\) over
the circle \(|y|=\kappa\). The second term comes from the slit. With \(s=e^x\)
and \(\varepsilon=\log\kappa\),
\begin{equation}\label{o:eq:jump}
 [\mathcal B_dY]_j=\int_0^\varepsilon e^{-jx}J_Y(x)\,dx,\qquad
 J_Y(x)=\frac{d\,\varrho_d(e^x)}{2\pi i}\bigl(u_+^{d-1}Y(u_+)-u_-^{d-1}Y(u_-)\bigr),
\end{equation}
with \(u_\pm=u_d(e^x\pm i0)\). Indeed the positively oriented boundary runs
along the lower bank from \(\kappa\) to \(1\) and back along the upper bank,
and \(s^{-j-1}ds=e^{-jx}dx\). The integrand of \(\mathcal B_d\) uses \(Y\) only
at the boundary values \(u_\pm\), which lie in \(V_*\). So \(\mathcal B_d\) is
also defined on \(A(V_*)\). Put
\[
 c_{d,j}=[\mathcal B_dW_d]_j .
\]

\begin{lemma}\label{o:le:slit}
There is a constant \(C\) such that for all \(j\ge0\)
\[
 |[\mathcal A_dY]_j|\le C\kappa^{-j}\|Y\|_M\quad(Y\in X_1),\qquad
 |[\mathcal B_dY]_j|\le C(j+1)^{-\sigma_d}\|Y\|_*\quad(Y\in A(V_*)).
\]
Moreover, with
\(C_{*,d}=\pi^{-1}d^2\sin(\pi/d)\,\Gamma(2-1/d)\,\beta_d^{-1/d}\,W_d(0)\ne0\),
\begin{equation}\label{o:eq:cm}
 c_{d,m}=\frac{C_{*,d}}d\,m^{-\sigma_d}\bigl(1+O(m^{-1/d})\bigr)\qquad(m\to\infty).
\end{equation}
The operator \(\mathcal T_d=\DD_d(I+\KK_d)\) is compact on \(X_1\). The
function \(R_d\) equals \(\EE_d(I-z\mathcal T_d)^{-1}\varrho_d\), and it is
meromorphic in the plane.
\end{lemma}

\begin{proof}
The first bound is Cauchy's estimate with Lemma~\ref{o:le:spaces}(b). For the
second, \(h_d(e^x)=-\beta_dx+O(x^2)\), so \(|u_\pm|=|h_d(e^x)|^{1/d}\) and
\(|u_\pm^{d-1}|=|h_d(e^x)|^{1-1/d}\le Cx^{1-1/d}\). Hence
\(|J_Y(x)|\le Cx^{1-1/d}\|Y\|_*\). For \(j\ge1\),
\(\int_0^\infty e^{-jx}x^{1-1/d}dx=\Gamma(2-1/d)j^{-\sigma_d}\), and for
\(j=0\) the integral over \([0,\varepsilon]\) is finite.

For \eqref{o:eq:cm} write \(|h_d(e^x)|=x\,k_d(x)\) with \(k_d\) real analytic
near \(0\) and \(k_d(0)=\beta_d\). Then
\(u_\pm=(xk_d(x))^{1/d}e^{\mp i\pi/d}\). Since \(W_d\) is holomorphic near
\(0\), \(W_d(u_\pm)=W_d(0)+O(x^{1/d})\). Hence
\[
 u_+^{d-1}W_d(u_+)-u_-^{d-1}W_d(u_-)
 =(xk_d(x))^{1-1/d}\bigl(-2i\sin(\pi(d-1)/d)\,W_d(0)+O(x^{1/d})\bigr).
\]
With \(\sin(\pi(d-1)/d)=\sin(\pi/d)\), \(\varrho_d(e^x)=-\beta_d^{-1}+O(x)\)
and \(k_d(x)=\beta_d+O(x)\) this gives
\[
 J_{W_d}(x)=\frac d\pi\sin\frac\pi d\,\beta_d^{-1/d}\,W_d(0)\,x^{1-1/d}\bigl(1+O(x^{1/d})\bigr)\qquad(0<x\le\varepsilon).
\]
The integral of \(e^{-mx}x^{1-1/d}\) over \([0,\varepsilon]\) is
\(\Gamma(2-1/d)m^{-\sigma_d}+O(e^{-m\varepsilon/2})\), and the integral of
\(e^{-mx}x\) is at most \(m^{-2}\). Since \(\sigma_d+1/d=2\), this proves
\eqref{o:eq:cm}. The constant is nonzero because \(W_d(0)\ne0\),
\(0<\pi/d<\pi\) and \(\beta_d>0\).

By the two bounds, \(|[\KK_dY]_j|\le C\|Y\|_M\) for \(Y\in X_1\). The
coefficients of \(\DD_d\KK_dY\) are \(q_d^{j-1}[\KK_dY]_j\), so
\(\DD_d\KK_dY\) is holomorphic on \(|y|<1/a_d\) and bounded on
\(|y|\le(M+1/a_d)/2\) by a constant times \(\|Y\|_M\). Also \(\DD_dY\) is
defined on \(|y|\le M/a_d\) and bounded there by \(\|Y\|_M/a_d\). Both radii
exceed \(M\), so \(\mathcal T_d\) is compact on \(X_1\) by Montel's theorem.
For \(Z\in X_1\) that equals \(\varrho_d\cdot(v\circ h_d)\) near \([q_d,1]\),
the function \(\mathcal T_dZ\) near \([q_d,1]\) uses \(Z\) only near
\([q_d,1]\). So Lemma~\ref{o:le:conj} gives, by induction,
\(\mathcal T_d^k\varrho_d=\varrho_d\cdot((T_d^k1)\circ h_d)\) near \([q_d,1]\)
and \(\EE_d\mathcal T_d^k\varrho_d=(T_d^k1)(1)\). Summing the Neumann series
for small \(|z|\) gives \(R_d(z)=\EE_d(I-z\mathcal T_d)^{-1}\varrho_d\). The
right side is meromorphic in the plane by the analytic Fredholm theorem.
\end{proof}

At \(d=2\) the constant \(C_{*,2}=2W_*(0)/\sqrt{\pi\beta}\) is the constant
\(C_*\) of Lemma~\ref{le:jump}, and \(c_{2,j}=c_j\) is the number of
\eqref{eq:jump}.

\subsection{Large \(m\)}\label{o:su:large}

Fix \(m\ge1\) and write the eigenvalue parameter as \(\lambda=q_d^{m-1}\zeta\).
The band is \(5/8\le|\zeta|\le8/5\), as in \eqref{eq:band}. We prove the
estimates on the wider annulus \(1/2\le|\zeta|\le2\), so that Cauchy's
estimate gives derivative bounds on the band. Let \(P_m\) multiply the
coefficient of \(y^j\) by \(p_j\), where \(p_m=0\) and
\(p_j=(1-\zeta q_d^{m-j})^{-1}\) for \(j\ne m\). For \(j<m\),
\(p_j-1=\zeta q_d^{m-j}/(1-\zeta q_d^{m-j})\) and
\(|\zeta q_d^{m-j}|\le2a_d^{m-j}<4/5\). For \(j>m\),
\(p_j=-\zeta^{-1}q_d^{j-m}/(1-\zeta^{-1}q_d^{j-m})\) and
\(|\zeta^{-1}q_d^{j-m}|\le2a_d^{j-m}<4/5\). Hence on the wider annulus
\begin{equation}\label{o:eq:mult}
 |1-p_j|\le10a_d^{m-j}\ (j<m),\qquad|p_j|\le10a_d^{j-m}\ (j>m),\qquad|1-p_j|\le5\ (j\ge0).
\end{equation}
Put \(\JJ_m=I+P_m\KK_d\) and, when it is invertible,
\[
 U=\JJ_m^{-1}y^m,\qquad W=\JJ_m^{-1}(-Q_d\varrho_d).
\]
These depend on \(\zeta\) and \(m\).

\begin{lemma}\label{o:le:large}
There is \(m_1\) such that for \(m\ge m_1\) and \(1/2\le|\zeta|\le2\) the
operator \(\JJ_m\) is invertible on \(X_1\), with inverse holomorphic in
\(\zeta\), and
\[
 \|U\|_M+\|W\|_M=O(M^m),\qquad\|U\|_*+\|W-W_d\|_*=O(\theta^m),
\]
\begin{equation}\label{o:eq:uniform}
 |[\KK_dU]_j|+|[\KK_dW]_j-c_{d,j}|\ll M^m\kappa^{-j}+\theta^m(j+1)^{-\sigma_d}\qquad(j\ge0).
\end{equation}
\end{lemma}

\begin{proof}
The operator \(P_m\KK_d\) is compact on \(X_1\). Indeed by
Lemma~\ref{o:le:slit} the coefficients of \(\KK_dY\) are bounded by a constant
times \(\|Y\|_M\), and \(|p_j|\ll a_d^{j-m}\) for \(j>m\). So \(P_m\KK_dY\) is
holomorphic on \(|y|<1/a_d\), with bounds uniform for \(\|Y\|_M\le1\). By the
Fredholm alternative it suffices to prove injectivity with bounds.

Let \(\JJ_mY=Y_1\). We first show that
\begin{equation}\label{o:eq:outer}
 \|Y\|_M\ll\|Y_1\|_M+M^m\|Y\|_* .
\end{equation}
Otherwise there are \(m\to\infty\), points \(\zeta\) of the wider annulus, and
\(Y\) with \(\|Y\|_M=1\) and \(\|Y_1\|_M+M^m\|Y\|_*\to0\). Write
\(Y=Y_1-P_m\mathcal A_dY-P_m\mathcal B_dY\), where \(P_m\) acts on the
coefficient sequences. By Lemma~\ref{o:le:slit} and \eqref{o:eq:mult},
\(\sum_j|p_j-1|\kappa^{-j}M^j\ll m\max(a_d,M/\kappa)^m+(M/\kappa)^m\to0\).
So \((P_m-I)\mathcal A_d\to0\) in operator norm on \(X_1\). Also
\(\|P_m\mathcal B_dY\|_M\ll M^m\|Y\|_*\), by summing \(M^j\) for \(j\le m\) and
\(M^m(a_dM)^{j-m}\) for \(j>m\), and this tends to \(0\). Hence
\(Y=-\mathcal A_dY+o(1)\) in \(X_1\). The operator \(\mathcal A_d\) maps the
unit ball of \(X_1\) into functions holomorphic on \(|y|<\kappa\) and bounded
on \(|y|\le(M+\kappa)/2\), so it is compact on \(X_1\). A subsequence of \(Y\)
converges in \(X_1\) to some \(Y_0\) with \(\|Y_0\|_M=1\). Since
\(\|Y\|_*\to0\), \(Y_0\) vanishes on \(V_*\), so \(Y_0=0\) by the identity
theorem. This contradiction proves \eqref{o:eq:outer}.

Next, on \(\overline{V_*}\),
\[
 \|(P_m-I)\KK_dY\|_*\ll\theta^m\bigl(M^{-m}\|Y\|_M+\|Y\|_*\bigr).
\]
Indeed \(|y|^j\le\rho^j\) on \(\overline{V_*}\). For the part \(\mathcal A_d\)
sum \(a_d^{m-j}(\rho/\kappa)^j\) over \(j<m\) and \((\rho/\kappa)^j\) over
\(j\ge m\). Since \(a_d\) and \(\rho/\kappa\) are less than \(\theta/M\), the
result is \(\ll\theta^mM^{-m}\). For the part \(\mathcal B_d\) sum
\(a_d^{m-j}\rho^j\) over \(j<m\) and \(\rho^j\) over \(j\ge m\). Since \(a_d\)
and \(\rho\) are less than \(\theta\), the result is \(\ll\theta^m\). The
strict inequalities absorb the factor \(m\) that the sums over \(j<m\)
produce. Write \(Y+\KK_dY=Y_1-(P_m-I)\KK_dY\) on \(V_*\) and apply
\((I+\KK_d)^{-1}\), which is bounded on \(A(V_*)\) by
Lemma~\ref{o:le:spaces}(c). For large \(m\) the term \(\theta^m\|Y\|_*\) is
absorbed, and \eqref{o:eq:outer} gives
\begin{equation}\label{o:eq:inner}
 \|Y\|_*\ll\|Y_1\|_*+\theta^mM^{-m}\|Y_1\|_M .
\end{equation}
So \(\JJ_m\) is injective, hence invertible. It depends holomorphically on
\(\zeta\), and so does its inverse. Apply \eqref{o:eq:outer} and
\eqref{o:eq:inner} to \(Y_1=y^m\) and \(Y_1=-Q_d\varrho_d\). Since
\(\|y^m\|_*\le\theta^m\) and \(\|y^m\|_M=M^m\), this gives the bounds for \(U\)
and \(\|W\|_M=O(M^m)\), \(\|W\|_*=O(1)\). For \(W-W_d\) note that
\((I+\KK_d)(W-W_d)=-(P_m-I)\KK_dW\) on \(V_*\), and apply the previous
display. Finally \eqref{o:eq:uniform} follows from Lemma~\ref{o:le:slit},
since \(c_{d,j}=[\mathcal B_dW_d]_j\) and
\(|[\mathcal B_d(W-W_d)]_j|\ll(j+1)^{-\sigma_d}\theta^m\).
\end{proof}

As in Section~\ref{se:elim} define on the wider annulus
\[
 s(\zeta)=1-\zeta+[\KK_dU]_m,\qquad d_m^*(\zeta)=[\KK_dW]_m,\qquad
 Y_m=Q_d\varrho_d+W,\qquad \varphi(\zeta)=-\EE_dY_m,
\]
and put \(B_{*,d}=dQ_d\varrho_d(1)=-dQ_d/\beta_d\ne0\). At \(d=2\) these are
the functions of Section~\ref{se:elim} and the constant \(B_*\) of
Section~\ref{se:asymptotic}.

\begin{proposition}\label{o:pr:band}
After enlarging \(m_1\), the following hold for \(m\ge m_1\), uniformly on the
band.
\begin{enumerate}
\item[(a)] \(s=1-\zeta+O(\theta^m)\), \(s'=-1+O(\theta^m)\),
\(d_m^*=c_{d,m}+O(\theta^m)\), \(\EE_dU=-d+O(\theta^m)\), and
\[
 \varphi=-B_{*,d}+d\sum_{j\ge0}(1-p_j)c_{d,j}+O(\theta^m).
\]
\item[(b)] For \(1/z=q_d^{m-1}\zeta\) with \(s(\zeta)\ne0\), the number
\(q_d^{m-1}\zeta\) is not an eigenvalue of \(\mathcal T_d\), the function
\(R_d\) is holomorphic at \(z\), and
\begin{equation}\label{o:eq:exact}
 zR_d(z)=\varphi(\zeta)+\frac{d_m^*(\zeta)\,\EE_dU(\zeta)}{s(\zeta)} .
\end{equation}
\item[(c)] The function \(s\) has exactly one zero \(\zeta_m\) in the band,
and \(\zeta_m=1+O(\theta^m)\) is simple and real. The number
\(\lambda_m=q_d^{m-1}\zeta_m\) is the only eigenvalue of \(\mathcal T_d\) in
the closed annulus \((5/8)a_d^{m-1}\le|\lambda|\le(8/5)a_d^{m-1}\), with
eigenfunction \(U(\zeta_m)\), and \(1/\lambda_m\) is the only pole of \(R_d\)
in the corresponding annulus of \(z\). It is simple, and its amplitude
\(\mathbf a_{d,m}=\lim_{z\to1/\lambda_m}(1-\lambda_mz)R_d(z)\) satisfies
\[
 \mathbf a_{d,m}=C_{*,d}\,q_d^{m-1}m^{-\sigma_d}\bigl(1+O(m^{-1/d})\bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Take \(j=m\) in \eqref{o:eq:uniform}. Since \(M/(\theta\kappa)<1\), this
gives the estimates for \(s\) and \(d_m^*\) on the wider annulus. Cauchy's
estimate on circles of radius \(1/10\) gives the one for \(s'\) on the band.
For the other two write \(U=y^m-\KK_dU-F\) with \(F=(P_m-I)\KK_dU\), and
similarly for \(W\). By Lemma~\ref{o:le:conj}, \(\KK_dZ(1)=0\) because
\(u_d(1)=0\) and \(d>1\), and \(\KK_dZ(q_d)=d\varrho_d(q_d)Z(1)\) because
\(u_d(q_d)=1\). By \eqref{o:eq:uniform},
\(F(1)=\sum_j(p_j-1)[\KK_dU]_j=O(\theta^m)\). For this, the terms \(j<m\)
contribute
\(\ll\sum_{j<m}a_d^{m-j}(M^m\kappa^{-j}+\theta^m)\ll m\max(a_dM,M/\kappa)^m+\theta^m\),
and the terms \(j\ge m\) contribute
\(\ll(M/\kappa)^m+\theta^m\sum_j(j+1)^{-\sigma_d}\). The value \(F(q_d)\) is
\(O(\theta^m)\) in the same way, with the extra factors \(a_d^j\). So
\(U(1)=1+O(\theta^m)\) and
\(U(q_d)=q_d^m-d\varrho_d(q_d)U(1)+O(\theta^m)\), which gives
\(\EE_dU=-d+O(\theta^m)\). For \(W\) the same computation gives
\(W(1)=-Q_d\varrho_d(1)+\sum_j(1-p_j)[\KK_dW]_j+O(\theta^m)\). By
\eqref{o:eq:uniform} the sum equals \(\sum_j(1-p_j)c_{d,j}+O(\theta^m)\), and
it converges absolutely because \(\sigma_d>1\). Also
\(W(q_d)=-Q_d\varrho_d(q_d)-d\varrho_d(q_d)W(1)+O(\theta^m)\), so
\(\varphi=-(Q_d\varrho_d(q_d)+W(q_d))/\varrho_d(q_d)=dW(1)+O(\theta^m)\).
This is the formula for \(\varphi\).

(b) The coefficient of \(y^j\) in \(\mathcal T_dY\) is
\(q_d^{j-1}([Y]_j+[\KK_dY]_j)\), and by \eqref{o:eq:source},
\(q_d^{1-j}[\varrho_d]_j=[\KK_d(Q_d\varrho_d)]_j\). So
\((\mathcal T_d-\lambda)Y=\varrho_d\) is equivalent to the row equations
\[
 (1-\zeta q_d^{m-j})[Y]_j+[\KK_dY]_j=[\KK_d(Q_d\varrho_d)]_j\qquad(j\ge0).
\]
Put \(Y=Q_d\varrho_d+\widetilde Y\). The rows become
\((1-\zeta q_d^{m-j})[\widetilde Y]_j+[\KK_d\widetilde Y]_j=-(1-\zeta q_d^{m-j})Q_d[\varrho_d]_j\).
For \(j\ne m\) multiply by \(p_j\). This says that \(\JJ_m\widetilde Y\) and
\(-Q_d\varrho_d\) agree in every coefficient except the \(m\)-th. Since
\([U]_m=1\) and \([W]_m=-Q_d[\varrho_d]_m\), these rows hold exactly when
\(\widetilde Y=W+cU\) with a scalar \(c\). Row \(m\) then reads
\((1-\zeta)c+d_m^*+c[\KK_dU]_m=0\), that is \(cs+d_m^*=0\). If
\(s(\zeta)\ne0\), the equation therefore has the unique solution
\(Y=Y_m-(d_m^*/s)U\) in \(X_1\). The homogeneous equation has only the
trivial solution by the same computation, since its rows \(j\ne m\) give
\(\JJ_mY=[Y]_my^m\), so \(Y=[Y]_mU\), and row \(m\) gives \([Y]_ms=0\). So
\(\lambda\) is not an eigenvalue of \(\mathcal T_d\), and \(I-z\mathcal T_d\)
is invertible. Then \(v=-\lambda Y\) solves \((I-z\mathcal T_d)v=\varrho_d\),
and Lemma~\ref{o:le:slit} gives \(zR_d(z)=z\EE_dv=-\EE_dY\), which is
\eqref{o:eq:exact}.

(c) For large \(m\), \(|[\KK_dU]_m|<1/5\) on the band. On \(|\zeta-1|=1/5\)
Rouch\'e's theorem gives exactly one zero of \(s\) in \(|\zeta-1|<1/5\), and
it is simple. On the rest of the band \(|1-\zeta|\ge1/5\), so there is no
other zero. The operators are real, so \(s(\bar\zeta)=\overline{s(\zeta)}\)
and the zero is real. At the zero \(|1-\zeta_m|=|[\KK_dU]_m|=O(\theta^m)\).
By the computation in~(b), the function \(U(\zeta_m)\) satisfies every row of
the homogeneous equation, and \([U]_m=1\), so \(\lambda_m\) is an eigenvalue
with eigenfunction \(U(\zeta_m)\). By~(b) there is no other eigenvalue in the
annulus, and \(R_d\) is holomorphic there except possibly at \(1/\lambda_m\).
Near \(\zeta_m\) the functions \(\varphi\), \(d_m^*\), \(\EE_dU\) are
holomorphic, \(s\) has a simple zero, and
\(d_m^*(\zeta_m)\EE_dU(\zeta_m)=-dc_{d,m}+O(\theta^m)\ne0\) by
\eqref{o:eq:cm}. So \(1/\lambda_m\) is a simple pole. With
\(1/z=q_d^{m-1}\zeta\) we have \(1-\lambda_mz=(\zeta-\zeta_m)/\zeta\).
Multiplying \eqref{o:eq:exact} by \(q_d^{m-1}\zeta\cdot(\zeta-\zeta_m)/\zeta\)
and letting \(\zeta\to\zeta_m\) gives
\(\mathbf a_{d,m}=q_d^{m-1}d_m^*(\zeta_m)\EE_dU(\zeta_m)/s'(\zeta_m)\). By~(a)
and \eqref{o:eq:cm} this is \(q_d^{m-1}dc_{d,m}(1+O(\theta^mm^{\sigma_d}))\),
which gives the stated law.
\end{proof}

\subsection{Poles and zeros between the circles}\label{o:su:circles}

For \(m\ge1\) let \(\Gamma_{d,m}\) be the circle
\(|z|=\tfrac56a_d^{1-m}\). In the coordinate of
Proposition~\ref{o:pr:band} it is the circle \(|\zeta|=6/5\), which lies in
the band. Let \(P_d(m)\) be the number of poles of \(R_d\) inside
\(\Gamma_{d,m}\), counted with order.

\begin{proposition}\label{o:pr:circles}
There is \(m_2\ge m_1\) such that for \(m\ge m_2\) the following hold.
\begin{enumerate}
\item[(a)] Uniformly on \(\Gamma_{d,m}\), \(zR_d(z)=-B_{*,d}+O(m^{-(1-1/d)})\).
In particular \(R_d\) has neither zeros nor poles on \(\Gamma_{d,m}\), and
\(|B_{*,d}|/2\le|zR_d(z)|\le|B_{*,d}|+1\) there.
\item[(b)] \(P_d(m+1)=P_d(m)+1\), and inside \(\Gamma_{d,m}\) the function
\(R_d\) has exactly \(P_d(m)-1\) zeros, counted with multiplicity. Between
\(\Gamma_{d,m+1}\) and \(\Gamma_{d,m}\) its only pole is \(1/\lambda_m\), with \(|\lambda_m|\le1.1a_d^{m-1}\), and
its only zero is a simple zero \(1/\nu_m\), with
\(0.9a_d^{m-1}<|\nu_m|<1.1a_d^{m-1}\) and
\[
 \nu_m=q_d^{m-1}\Bigl(1+\frac{C_{*,d}}{B_{*,d}}m^{-\sigma_d}\bigl(1+o(1)\bigr)\Bigr).
\]
\item[(c)] The poles of \(C_d\) are the zeros of \(R_d\), with the same
orders. The pole \(1/\nu_m\) of \(C_d\) is simple, with amplitude
\[
 \omega_{d,m}=\lim_{z\to1/\nu_m}(1-\nu_mz)\,C_d(z)=\frac{C_{*,d}}{B_{*,d}^2}\,q_d^{m-1}m^{-\sigma_d}\bigl(1+o(1)\bigr).
\]
On \(\Gamma_{d,m}\), \(|C_d(z)|\le(1+|e_d||z|+2|z|/|B_{*,d}|)/|z|^2\).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Split the sum in Proposition~\ref{o:pr:band}(a) at \(j=m\). The terms
\(j<m\) contribute
\(\ll\sum_{j<m}a_d^{m-j}(j+1)^{-\sigma_d}\ll m^{-\sigma_d}\). The terms
\(j\ge m\) contribute at most
\(5\sum_{j\ge m}|c_{d,j}|\ll m^{1-\sigma_d}=m^{-(1-1/d)}\). So
\(\varphi=-B_{*,d}+O(m^{-(1-1/d)})\) on the band. On \(|\zeta|=6/5\) we have
\(|1-\zeta|\ge1/5\), so \(|s|\ge1/10\), while
\(d_m^*\EE_dU=O(m^{-\sigma_d})\). Then \eqref{o:eq:exact} gives~(a) for
\(m\) large.

(b) The region between \(\Gamma_{d,m+1}\) and \(\Gamma_{d,m}\) is
\(\tfrac65a_d^m\le|1/z|\le\tfrac65a_d^{m-1}\). It is covered by the annuli of
Proposition~\ref{o:pr:band}(c) for \(m\) and \(m+1\), which overlap because
\((5/8)^2<a_d\). Their only poles are \(1/\lambda_m\) and \(1/\lambda_{m+1}\).
Since \(|\lambda_k|=a_d^{k-1}(1+O(\theta^k))\) and \(\tfrac65a_d<1<\tfrac65\),
the first lies strictly between the circles and the second lies outside
\(\Gamma_{d,m+1}\). By the same estimate, enlarging \(m_2\) if necessary gives
\(|\lambda_m|\le1.1a_d^{m-1}\) for all \(m\ge m_2\). So \(P_d(m+1)=P_d(m)+1\). By~(a) the winding number of
\(zR_d(z)\) on \(\Gamma_{d,m}\) is \(0\), so that of \(R_d\) is \(-1\), and the
number of zeros inside is \(P_d(m)-1\). Hence exactly one zero of \(R_d\) lies
between \(\Gamma_{d,m+1}\) and \(\Gamma_{d,m}\), counted with multiplicity.

To locate it put \(N=\varphi s+d_m^*\EE_dU\), so that
\(zR_d(z)=N(\zeta)/s(\zeta)\) off the zero of \(s\). At \(\zeta_m\),
\(N=d_m^*\EE_dU\ne0\), so the zeros of \(R_d\) in the band are the points with
\(N(\zeta)=0\), with the same multiplicity. On \(|\zeta-1|\le1/5\), Cauchy's
estimate gives \(\varphi'=O(m^{-(1-1/d)})\) and
\((d_m^*)',(\EE_dU)'=O(\theta^m)\). On the circle \(|\zeta-1|=1/10\) we have
\(N/\varphi=s+d_m^*\EE_dU/\varphi\), with \(|s-(1-\zeta)|=O(\theta^m)\) and
\(d_m^*\EE_dU/\varphi=O(m^{-\sigma_d})\). By Rouch\'e's theorem \(N\) has
exactly one zero \(\zeta'_m\) in \(|\zeta-1|<1/10\), and it is simple. At this
zero
\[
 s(\zeta'_m)=-\frac{d_m^*\EE_dU}{\varphi}(\zeta'_m)=-\frac{C_{*,d}}{B_{*,d}}\,m^{-\sigma_d}\bigl(1+o(1)\bigr),
\]
by Proposition~\ref{o:pr:band}(a), \eqref{o:eq:cm} and~(a). Since
\(s(\zeta'_m)=1-\zeta'_m+O(\theta^m)\), the point \(\nu_m=q_d^{m-1}\zeta'_m\)
satisfies the stated formula. Its modulus is between \(0.9a_d^{m-1}\) and
\(1.1a_d^{m-1}\), so \(1/\nu_m\) lies between the two circles, and it is the
only zero there.

(c) The function \(C_d\) is regular at \(0\), since \(R_d(0)=1\) and
\(R_d'(0)=e_d\). At a pole of \(R_d\) the term \(1/R_d\) vanishes, so \(C_d\)
is regular there. Elsewhere \(C_d\) has a pole exactly where \(R_d\) has a
zero, and its order is the order of that zero. Only the term
\(-1/(z^2R_d)\) of \(C_d\) is singular at \(1/\nu_m\). Near this point
\(z^2R_d(z)=zN(\zeta)/s(\zeta)\), and \((1-\nu_mz)/z=q_d^{m-1}(\zeta-\zeta'_m)\).
Hence \((1-\nu_mz)C_d(z)\to-q_d^{m-1}s(\zeta'_m)/N'(\zeta'_m)\). Here
\(N'=\varphi's+\varphi s'+(d_m^*)'\EE_dU+d_m^*(\EE_dU)'\), and at
\(\zeta'_m\) the four terms are \(O(m^{-(1-1/d)-\sigma_d})\),
\(B_{*,d}+O(m^{-(1-1/d)})\), \(O(\theta^m)\) and \(O(\theta^m)\). So
\(N'(\zeta'_m)=B_{*,d}(1+o(1))\ne0\), the pole is simple, and the amplitude is
as stated. The bound on \(\Gamma_{d,m}\) follows from
\(|1/R_d(z)|=|z|/|zR_d(z)|\le2|z|/|B_{*,d}|\).
\end{proof}

So \(P_d(m)-m\) does not depend on \(m\ge m_2\). Proposition~\ref{o:pr:census}
below shows that it is zero for all \(d\) in an open interval about \(2\).

\subsection{Uniformity near the quadratic order}\label{o:su:uniform}

The constants in Lemmas~\ref{o:le:slit} and~\ref{o:le:large} and
Propositions~\ref{o:pr:band} and~\ref{o:pr:circles} were allowed to depend on
\(d\). We now show that they can be taken independent of \(d\) near \(2\).

\begin{lemma}[Uniform constants]\label{o:le:uniform}
There is an open interval \(J_2\ni2\) with closure in \(J_1\) and a number
\(\theta<1\) such that the constants \(m_1\), \(m_2\) and all implied constants
in Lemmas~\ref{o:le:slit} and~\ref{o:le:large} and
Propositions~\ref{o:pr:band} and~\ref{o:pr:circles} can be chosen independent
of \(d\in J_2\). The terms \(o(1)\) in Proposition~\ref{o:pr:circles}(b),(c)
are then \(O(m^{-\eta})\) for every fixed
\(0<\eta<\inf_{d\in J_2}\min(1/d,\sigma_d-1)\), uniformly in \(d\). Moreover
\(|C_{*,d}|\) and \(|B_{*,d}|\) are bounded above and away from zero on
\(J_2\).
\end{lemma}

\begin{proof}
By Lemma~\ref{o:le:fixed}(b) with \(\kappa'=2\), \(h_d\to h\) uniformly on
\(|y|\le2\) as \(d\to2\). By Cauchy's estimate \(h_d'\to h'\) and
\(h_d''\to h''\) uniformly on \(|y|\le19/10\). Choose \(J_2\) so small that on
\(|y|\le19/10\) the functions \(h_d\), \(h_d'\), \(h_d''\) and
\(\varrho_d=1/h_d'\) are bounded uniformly, \(|h_d'|\) is bounded below
uniformly, and \(\beta_d\) lies in a compact subset of \((0,\infty)\). The
strict inequalities of Lemma~\ref{o:le:spaces}(a) hold with a common margin,
since \(a_d\to a\) and \(\max_{|y|\le\kappa}|h_d|<3.045-\eta_0\) for some
\(\eta_0>0\) and all \(d\in J_2\). In the proof of
Lemma~\ref{o:le:spaces}(b) the bank values of \(u_d\) converge uniformly to
the segment \([-i\sqrt{.91},i\sqrt{.91}]\), so after shrinking \(J_2\) they lie
in one compact subset of \(V_*\). In the proof of Lemma~\ref{o:le:spaces}(c)
the sets \(u_d(\overline{V_*})\) lie within \(\delta_0/2\) of
\(u(\overline{V_*})\), and \(\|\KK_d-\KK\|\to0\) on \(A(V_*)\). So
\(\|(I+\KK_d)^{-1}\|\) on \(A(V_*)\) and \(\|W_d\|_*\) are bounded on \(J_2\),
and \(|W_d(0)|\) is bounded below. Fix \(\theta\) with
\(\sup_{J_2}a_dM<\theta<1\), \(M/\kappa<\theta\) and \(\rho<\theta\).

In Lemma~\ref{o:le:slit} the first bound depends only on the bound for
\(d\,u_d^{d-1}\varrho_d\) on the slit disk, and the second on the constant in
\(|h_d(e^x)|\le Cx\) and on \(\Gamma(2-1/d)\). For \eqref{o:eq:cm} write
\(|h_d(e^x)|=xk_d(x)\) as there. Then \(|k_d(x)-\beta_d|\le Cx\) with \(C\)
from the bound for \(h_d''\). The open set \(V_*\) contains a disk
\(|y|\le r_0\) about \(0\), and Cauchy's estimate gives
\(|W_d(u)-W_d(0)|\le2\|W_d\|_*|u|/r_0\) for \(|u|\le r_0/2\). So the error
term in \eqref{o:eq:cm} is \(O(m^{-1/d})\) with a common constant, and
\(C_{*,d}\) is bounded above and below because \(\sin(\pi/d)\), \(\beta_d\)
and \(W_d(0)\) are. Also \(B_{*,d}=-dQ_d/\beta_d\) is bounded above and below.

In the proof of Lemma~\ref{o:le:large} the only step that is not an explicit
estimate is the contradiction argument for \eqref{o:eq:outer}. Run it with
sequences \(d_k\in J_2\), \(m_k\to\infty\), points \(\zeta_k\) and functions
\(Y_k\) with \(\|Y_k\|_M=1\) and \(\|Y_{1,k}\|_M+M^{m_k}\|Y_k\|_*\to0\). The
estimates there give \(Y_k+\mathcal A_{d_k}Y_k\to0\) in \(X_1\). The functions
\(\mathcal A_{d_k}Y_k\) are holomorphic on \(|y|<\kappa\) and bounded on
\(|y|\le(M+\kappa)/2\) by a constant independent of \(k\), by the uniform
first bound of Lemma~\ref{o:le:slit}. So a subsequence of
\(\mathcal A_{d_k}Y_k\) converges in \(X_1\), hence so does \(Y_k\), to a
function of norm one. It vanishes on \(V_*\), since \(\|Y_k\|_*\to0\), which
is impossible. All other steps of Lemma~\ref{o:le:large} and of
Propositions~\ref{o:pr:band} and~\ref{o:pr:circles} are explicit inequalities
whose constants depend only on the quantities bounded above, on
\(\inf_{J_2}(\sigma_d-1)>0\) and on \(\inf_{J_2}1/d>0\). In
Proposition~\ref{o:pr:circles}(b),(c) the relative errors come from
\(\varphi+B_{*,d}=O(m^{-(1-1/d)})\), from \eqref{o:eq:cm} and from
\(\theta^m\), which gives the stated rate.
\end{proof}

From now on \(d\in J_2\) and the constants are those of
Lemma~\ref{o:le:uniform}. In particular, uniformly in \(d\) and \(m\ge m_2\),
\begin{equation}\label{o:eq:unifnodes}
 \Bigl|\frac{\lambda_m}{q_d^{m-1}}-1\Bigr|\le C\theta^m,\qquad
 \frac{\nu_m}{q_d^{m-1}}=1+\frac{C_{*,d}}{B_{*,d}}m^{-\sigma_d}\bigl(1+O(m^{-\eta})\bigr),
\end{equation}
and the amplitudes satisfy
\begin{equation}\label{o:eq:unifamp}
 \mathbf a_{d,m}=C_{*,d}q_d^{m-1}m^{-\sigma_d}\bigl(1+O(m^{-\eta})\bigr),\qquad\omega_{d,m}=\frac{C_{*,d}}{B_{*,d}^2}q_d^{m-1}m^{-\sigma_d}\bigl(1+O(m^{-\eta})\bigr).
\end{equation}

\subsection{The exterior spectrum}\label{o:su:exterior}

The scalar function \(R_d\) sees the spectrum of \(\mathcal T_d\) only through
its poles. We now count the spectrum itself, with algebraic multiplicity,
outside each reciprocal circle. The count uses the row elimination of
Lemma~\ref{o:le:large} with the middle row restored.

For \(m\ge1\) and a sequence \((p_j)_{j\ge0}\) let \(P\) multiply the
coefficient of \(y^j\) by \(p_j\). For \(A\ge1\) call \(P\) an
\emph{\(A\)-multiplier at \(m\)} if
\begin{equation}\label{o:eq:Amult}
 |1-p_j|\le Aa_d^{m-j}\ (j<m),\qquad|1-p_m|\le A,\qquad|p_j|\le Aa_d^{j-m}\ (j>m).
\end{equation}
The multiplier \(P_m\) of Lemma~\ref{o:le:large} is a \(10\)-multiplier at
\(m\) on the wider annulus, by \eqref{o:eq:mult}.

\begin{lemma}[Elimination with a free middle row]\label{o:le:free}
For every \(A\ge1\) there are \(m_A\) and \(C_A\), independent of \(d\in J_2\),
such that for \(m\ge m_A\) and every \(A\)-multiplier \(P\) at \(m\) the
operator \(I+P\KK_d\) is invertible on \(X_1\). If \(Y_1=(I+P\KK_d)Y\), then
\eqref{o:eq:outer} and \eqref{o:eq:inner} hold with constants depending only on
\(A\). In particular \(\|(I+P\KK_d)^{-1}\|\le C_AM^m\).
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{o:le:large} uses the multipliers only through three
bounds. These are \(|p_j|\ll a_d^{j-m}\) for \(j>m\), which gives compactness
of \(P\KK_d\), then \(|1-p_j|\ll a_d^{m-j}\) for \(j<m\), and \(|1-p_j|\le5\)
for \(j\ge m\). An \(A\)-multiplier satisfies the first two with constant
\(A\) and the third with \(5\) replaced by \(2A\). Up to the common
coefficient-bound constants, the row \(j=m\) contributes
\(O_A((M/\kappa)^m\|Y\|_M)\) to the outer change and \(O_A(M^m\|Y\|_*)\) to
\(\|P\mathcal B_dY\|_M\). On \(V_*\) its contributions to the outer and slit
changes are bounded respectively by \(O_A((\rho/\kappa)^m\|Y\|_M)\) and
\(O_A(\rho^m\|Y\|_*)\). These are of the orders already allowed there. So the
proof applies word for word, with the uniformity of
Lemma~\ref{o:le:uniform}, and gives invertibility, \eqref{o:eq:outer} and
\eqref{o:eq:inner}. Since \(\|Y\|_*\le\|Y\|_M\), these give
\(\|Y\|_M\le C_AM^m\|Y_1\|_M\).
\end{proof}

\begin{proposition}[Exterior multiplicity]\label{o:pr:exterior}
There is \(m_3\), independent of \(d\in J_2\), such that for \(m\ge m_3\) the
operator \(\mathcal T_d\) has no spectrum on the circle
\(|\lambda|=\tfrac65a_d^{m-1}\), and exactly \(m\) eigenvalues of modulus
greater than \(\tfrac65a_d^{m-1}\), counted with algebraic multiplicity.
\end{proposition}

\begin{proof}
Fix \(d\in J_2\) and \(m\), and write \(\lambda=q_d^{m-1}\zeta\) with
\(|\zeta|=6/5\) and \(z=1/\lambda\). Put \(p_j=(1-\zeta q_d^{m-j})^{-1}\) for
all \(j\ge0\), including \(j=m\), where \(|p_m|\le5\). For \(j<m\),
\(|\zeta q_d^{m-j}|\le1.2a_d<1/2\), so \(|1-p_j|\le2.4a_d^{m-j}\). For
\(j>m\), \(|\zeta q_d^{m-j}|\ge1.2/a_d\ge3\), so \(|p_j|\le a_d^{j-m}/0.8\).
For \(0\le\tau\le1\) let \(P_\tau\) have the entries
\((1-\tau)\mathbf 1_{j<m}+\tau p_j\). Each \(P_\tau\) is a \(6\)-multiplier at
\(m\). Take \(m\ge m_6\) from Lemma~\ref{o:le:free}, so that
\(I+P_\tau\KK_d\) is invertible with inverse of norm at most \(C_6M^m\), for
all \(\tau\) and \(\zeta\).

\emph{Factorization.}
The operator \(\DD_d\) acts on coefficients by
\([\DD_dY]_j=q_d^{j-1}[Y]_j\). The coefficients of \(\mathcal T_dY\) are
\(q_d^{j-1}([Y]_j+[\KK_dY]_j)\), and \((1-zq_d^{j-1})p_j=-zq_d^{j-1}\) since
\(zq_d^{j-1}=q_d^{j-m}/\zeta\). Comparing coefficients gives
\begin{equation}\label{o:eq:factor}
 I-z\mathcal T_d=(I-z\DD_d)(I+P_1\KK_d)\quad\text{on }X_1 .
\end{equation}
Here \(P_1\KK_dY\) is holomorphic on \(|y|<1/a_d\), so both sides map \(X_1\)
into itself. The diagonal entries \(1-q_d^{j-m}/\zeta\) have modulus at least
\(1/6\) for \(j\ge m\) and at least \(1\) for \(j<m\). The inverse of
\(I-z\DD_d\) multiplies the coefficients by \(1+\mu_j\) with
\(|\mu_j|\le5a_d^{j-m}\) for \(j\ge m\), and changes only finitely many further
coefficients. Since \(|[Y]_j|\le M^{-j}\|Y\|_M\), a coefficient multiplier
with summable entries is bounded on \(X_1\), so \(I-z\DD_d\) is invertible. By
\eqref{o:eq:factor}, \(I-z\mathcal T_d\) is invertible, so the circle carries
no spectrum.

\emph{Finite sections.}
For \(N>m\) let \(F_N\) keep the coefficients of \(y^0,\dots,y^{N-1}\), and let
\(\Pi_N\) be the space of polynomials of degree less than \(N\). For
\(Y\in X_1\), the bounds \(|[\KK_dY]_j|\le C\|Y\|_M\) of
Lemma~\ref{o:le:slit} give
\[
 \|(I-F_N)P_\tau\KK_dY\|_M\le\sum_{j\ge N}6a_d^{j-m}C\|Y\|_MM^j\le C'a_d^{-m}(a_dM)^N\|Y\|_M .
\]
For fixed \(m\) this tends to \(0\) as \(N\to\infty\), uniformly in \(\tau\)
and \(\zeta\). Hence for \(N\ge N_0(d,m)\) the operators \(I+F_NP_\tau\KK_d\)
are invertible for all \(\tau\) and \(\zeta\). They map \(\Pi_N\) into itself,
injectively, hence bijectively, so
\(g_\tau(\zeta)=\det\bigl((I+F_NP_\tau\KK_d)|_{\Pi_N}\bigr)\) is continuous
and nonzero on \([0,1]\times\{|\zeta|=6/5\}\). The multiplier \(P_0\) does
not depend on \(\zeta\), so \(g_0\) is constant and \(g_1\) has winding number
zero on the circle. For \(Y\in\Pi_N\), \(F_N\) commutes with \(\DD_d\), and
\eqref{o:eq:factor} gives
\((I-zF_N\mathcal T_d)Y=F_N(I-z\mathcal T_d)Y=(I-z\DD_d)(Y+F_NP_1\KK_dY)\).
So, on \(\Pi_N\),
\[
 \det\bigl((I-zF_N\mathcal T_d)|_{\Pi_N}\bigr)=\prod_{0\le j<N}(1-zq_d^{j-1})\cdot g_1(\zeta).
\]
The left side is a polynomial in \(z\) with no zero on the circle
\(|z|=\tfrac56a_d^{1-m}\). The product has its zeros at \(z=q_d^{1-j}\), and
\(a_d^{1-j}<\tfrac56a_d^{1-m}\) exactly when \(j<m\). So the left side has
exactly \(m\) zeros in \(|z|<\tfrac56a_d^{1-m}\), and the operator
\(F_N\mathcal T_d|_{\Pi_N}\) has exactly \(m\) eigenvalues of modulus greater
than \(\tfrac65a_d^{m-1}\), with algebraic multiplicity. The range of
\(F_N\mathcal T_d\) lies in \(\Pi_N\), so the generalized eigenspaces of
\(F_N\mathcal T_d\) on \(X_1\) for nonzero eigenvalues lie in \(\Pi_N\), and the
same count holds on \(X_1\).

\emph{Passage to the limit.}
The coefficients of \((I-F_N)\mathcal T_dY\) are
\(q_d^{j-1}([Y]_j+[\KK_dY]_j)\) for \(j\ge N\), so
\[
 \|(I-F_N)\mathcal T_d\|\le\sum_{j\ge N}a_d^{j-1}(1+CM^j)\to0 .
\]
Let \(\Gamma\) be the circle \(|\lambda|=\tfrac65a_d^{m-1}\) and \(\Gamma'\) a
circle \(|\lambda|=r_1\) with \(r_1\) larger than all the norms
\(\|\mathcal T_d\|\) and \(\|F_N\mathcal T_d\|\). The resolvent of
\(\mathcal T_d\) is bounded on \(\Gamma\), so for large \(N\) the resolvent of
\(F_N\mathcal T_d\) exists on \(\Gamma\cup\Gamma'\) and converges uniformly
there to that of \(\mathcal T_d\). Hence the Riesz projections for the
spectrum between \(\Gamma\) and \(\Gamma'\) converge in norm. Two projections
at distance less than one have the same rank, since each is injective on the
range of the other. So \(\mathcal T_d\) has exactly \(m\) eigenvalues of
modulus greater than \(\tfrac65a_d^{m-1}\), with multiplicity. The cutoff
\(m_3=m_6\) does not depend on \(d\).
\end{proof}

\subsection{The census}\label{o:su:census}

At \(d=2\) Theorem~\ref{th:census} gives one simple visible pole for every
exterior dimension of Proposition~\ref{o:pr:exterior}. This saturation
persists for nearby \(d\) on one fixed circle, and the tail estimates
propagate it to all larger circles.

\begin{proposition}[Census near the quadratic order]\label{o:pr:census}
There is an open interval \(J_0\ni2\) with \(J_0\subset J_2\) and an integer
\(m_0\ge\max(m_2,m_3)\) such that for every \(d\in J_0\) the following hold.
\begin{enumerate}
\item[(a)] Every nonzero eigenvalue of \(\mathcal T_d\) on \(X_1\) is real and
algebraically simple, and its amplitude in \(R_d\) is nonzero. So \(R_d\) has
a simple pole at \(1/\lambda\) for every nonzero eigenvalue \(\lambda\), and
no other poles.
\item[(b)] For every \(m\ge m_0\) the function \(R_d\) has exactly \(m\)
poles inside \(\Gamma_{d,m}\), that is \(P_d(m)=m\).
\end{enumerate}
\end{proposition}

\begin{proof}
Fix \(m_0\ge\max(m_2,m_3)\), with \(m_2\) uniform as in
Lemma~\ref{o:le:uniform}.

\emph{The quadratic order.}
By Theorem~\ref{th:census}\,(a) and Lemma~\ref{le:spaces}, every nonzero
eigenvalue of \(\mathcal T_2=\mathcal T\) on \(X_1\) is real, algebraically
simple and visible. By Lemma~\ref{o:le:slit},
\(R(z)=\EE(I-z\mathcal T)^{-1}\varrho\), so by Lemma~\ref{le:principal}
transported to the inverse coordinate the amplitude at \(1/\lambda\) is
\(\EE\Pi_\lambda\varrho\ne0\), where \(\Pi_\lambda\) is the Riesz projection of
\(\mathcal T\), of rank one. By Proposition~\ref{o:pr:exterior} there are
exactly \(m\) eigenvalues of modulus greater than \(\tfrac65a^{m-1}\) for
\(m\ge m_3\). Each gives a simple pole inside \(\Gamma_{2,m}\), and every pole
arises in this way, so \(P_2(m)=m\) for \(m\ge m_3\).

\emph{Continuity.}
For \(|y|\le M\),
\[
 \mathcal T_dY(y)=q_d^{-1}\bigl\{Y(q_dy)+d\,u_d(q_dy)^{d-1}\varrho_d(q_dy)\,Y(u_d(q_dy))\bigr\}.
\]
The points \(q_dy\) lie in \(|w|\le a_dM<0.72\), where \(h_d\) has no values in
\((-\infty,0]\) and \(u_d\to u\) uniformly. The points \(u_d(q_dy)\) lie in a
fixed disk \(|y|\le M-\delta'\) with \(\delta'>0\), by
Lemma~\ref{o:le:spaces}(a) with its uniform margin. For \(Y\in X_1\) and
points \(y_1,y_2\) in \(|y|\le M-\delta'\), Cauchy's estimate gives
\(|Y(y_1)-Y(y_2)|\le\|Y\|_M|y_1-y_2|/\delta'\). With the uniform convergence of
the weights this gives \(\|\mathcal T_d-\mathcal T\|\to0\) on \(X_1\). Also
\(\EE_d\to\EE\) and \(\varrho_d\to\varrho\) in norm.

\emph{Saturation on the first circle.}
The \(m_0\) exterior eigenvalues \(\lambda_{2,1},\dots,\lambda_{2,m_0}\) of
\(\mathcal T\) are real and distinct, of modulus greater than
\(\tfrac65a^{m_0-1}\). Choose disjoint closed disks \(\Delta_k\) centered at
them, symmetric about the real axis and at positive distance from the circle
\(|\lambda|=\tfrac65a^{m_0-1}\). For \(d\) near \(2\) they also lie outside
\(|\lambda|=\tfrac65a_d^{m_0-1}\), and the resolvent of \(\mathcal T_d\)
converges uniformly on their boundaries. So the Riesz projection
\(\Pi_{d,k}\) of \(\mathcal T_d\) for \(\Delta_k\) converges in norm to the
projection \(\Pi_{2,k}\) of \(\mathcal T\) and has rank one for \(d\) near
\(2\). Each \(\Delta_k\) therefore contains one simple eigenvalue
\(\lambda_{d,k}\), which is real, since the spectrum is symmetric about the
real axis and a nonreal eigenvalue would come with its conjugate in
\(\Delta_k\). By Proposition~\ref{o:pr:exterior} there is no further
eigenvalue of modulus greater than \(\tfrac65a_d^{m_0-1}\). Near
\(1/\lambda_{d,k}\) we have
\(R_d(z)=\EE_d\Pi_{d,k}\varrho_d/(1-z\lambda_{d,k})+{}\)a holomorphic function,
and \(\EE_d\Pi_{d,k}\varrho_d\to\EE\Pi_{2,k}\varrho\ne0\). Let
\(J_0\subset J_2\) be an open interval about \(2\) on which all this holds.
Then for \(d\in J_0\) the function \(R_d\) has exactly \(m_0\) poles inside
\(\Gamma_{d,m_0}\), all simple, so \(P_d(m_0)=m_0\).

\emph{All larger circles.}
By Proposition~\ref{o:pr:circles}(b), \(P_d(m+1)=P_d(m)+1\) for \(m\ge m_2\),
so \(P_d(m)=m\) for \(m\ge m_0\). This is~(b). For \(m\ge m_0\) the
\(P_d(m)=m\) poles inside \(\Gamma_{d,m}\) are simple and at distinct points,
by the previous step and Proposition~\ref{o:pr:band}(c). Each requires its own
eigenvalue of modulus greater than \(\tfrac65a_d^{m-1}\), and by
Proposition~\ref{o:pr:exterior} there are exactly \(m\) of these with
multiplicity. So all of them are simple and visible. They are real by the
previous step and Proposition~\ref{o:pr:band}(c). Letting \(m\to\infty\)
proves~(a).
\end{proof}

The proposition makes no claim that the zeros of \(R_d\) inside
\(\Gamma_{d,m_0}\) are simple. The argument principle counts them with order,
and the poles of \(C_d\) have the orders of these zeros.

\begin{remark}\label{o:re:split}
Continuity in \(d\) of the poles alone would not give
Proposition~\ref{o:pr:census}. Locally uniform convergence off a pole allows
splitting. For \(\epsilon\ne0\) the function \((z-p)/((z-p)^2-\epsilon^2)\)
has simple poles at \(p\pm\epsilon\) and a simple zero at \(p\), and it tends
to \(1/(z-p)\) locally uniformly on \(\C\setminus\{p\}\) as \(\epsilon\to0\).
The difference of the numbers of poles and zeros inside a circle is the same
for all \(\epsilon\), so a count of this difference does not see the extra
pole. Two simple poles near one point consume two exterior dimensions, and the
exterior count of Proposition~\ref{o:pr:exterior} sees them.
\end{remark}

Determinant laws for the Taylor coefficients of \(R_d\) and \(C_d\) that are
uniform in \(d\) treat the poles of small modulus as a finite head, enclosed in
fixed contours. The next lemma supplies the uniform location of this head. In the variable
\(X=1/z\) the reciprocal of a pole of \(F\) at \(z_0\) is the point
\(1/z_0\). Fix an integer \(m_4\ge m_0\). For \(F_d=R_d\) or \(F_d=C_d\) call
the reciprocals of the poles of \(F_d\) inside \(\Gamma_{d,m_4}\) the head of
\(F_d\), listed with order. By Propositions~\ref{o:pr:census}
and~\ref{o:pr:circles} the head has \(m_4\) points for \(R_d\) and \(m_4-1\)
for \(C_d\), and the other reciprocal poles are the points \(\lambda_m\),
respectively \(\nu_m\), with \(m\ge m_4\).

\begin{lemma}[Uniform heads]\label{o:le:head}
Let \(F_d\) be \(R_d\) for every \(d\), or \(C_d\) for every \(d\). After
shrinking \(J_0\) there are finitely many pairwise disjoint closed disks
\(\Delta_1,\dots,\Delta_\gamma\) in \(\C\setminus\{0\}\), independent of
\(d\in J_0\) and contained in \(|X|>\tfrac65a_d^{m_4-1}\) for every
\(d\in J_0\), with the following properties.
\begin{enumerate}
\item[(a)] For every \(d\in J_0\) the head of \(F_d\) lies in the interiors of
the disks, and the number \(k_c\) of head points in \(\Delta_c\), counted with
order, does not depend on \(d\). The other reciprocal poles have modulus at
most \(1.1a_d^{m_4-1}\) and lie outside all disks.
\item[(b)] For every \(d\in J_0\) the function \(F_d(1/X)\) is holomorphic on
a neighborhood of each boundary \(\partial\Delta_c\), and
\(F_d(1/X)\to F_2(1/X)\) uniformly on \(\partial\Delta_c\) as \(d\to2\).
\item[(c)] As \(d\to2\) the head points in \(\Delta_c\) converge to the center
\(\xi_c\) of \(\Delta_c\), which is the only head point of \(F_2\) in
\(\Delta_c\) and has order \(k_c\).
\end{enumerate}
For \(R_d\) every \(k_c\) equals one.
\end{lemma}

\begin{proof}
At \(d=2\) let \(\xi_1,\dots,\xi_\gamma\) be the distinct head points, with
multiplicities \(k_c\). For \(R\) they are simple, by Theorem~\ref{th:census}.
For \(C\) they are the reciprocals of the zeros of \(R\) inside
\(\Gamma_{2,m_4}\), with their orders, by Proposition~\ref{o:pr:circles}(c).
Take disks \(\Delta_c\) about \(\xi_c\) so small that they are pairwise
disjoint, are contained strictly in \(|X|>\tfrac65a^{m_4-1}\), and, for \(C\),
contain no reciprocal pole of \(R\). Each center is strictly outside this
radius by the definition of the head, so the disks can be chosen with a
positive gap from the circle. A further shrinking of \(J_0\) puts all disks in
\(|X|>\tfrac65a_d^{m_4-1}\) for every \(d\in J_0\). By \eqref{o:eq:unifnodes}
and Proposition~\ref{o:pr:circles}(b) the other reciprocal poles have modulus
at most \(1.1a_d^{m_4-1}\), so for \(d\) near \(2\) they lie outside the
disks.

By Theorem~\ref{th:census}, the reciprocal poles of \(R\) are exactly the
nonzero spectrum of \(\mathcal T\). On a compact subset of
\(\C\setminus\{0\}\) that avoids this spectrum, the operators
\(I-X^{-1}\mathcal T_d\) are invertible for \(d\) near \(2\), and
\(R_d(1/X)\to R(1/X)\) uniformly, by the norm convergence in the proof of
Proposition~\ref{o:pr:census}. For \(R_d\), the Riesz projections of
\(\mathcal T_d\) for the disks \(\Delta_c\) converge, so each disk contains
exactly one head point for \(d\) near \(2\). For \(C_d\),
\(R_d(1/X)\to R(1/X)\) uniformly on each \(\Delta_c\), and \(R(1/X)\) has no
zero on \(\partial\Delta_c\), so Rouch\'e's theorem gives exactly \(k_c\) zeros
of \(R_d(1/X)\) in \(\Delta_c\), counted with order. These zeros lie in
\(|X|>\tfrac65a_d^{m_4-1}\), so they are head points of \(C_d\), and since
\(\sum_ck_c=m_4-1\) they are all of them. The same argument with smaller disks
gives~(c). On \(\partial\Delta_c\) the functions \(F_d(1/X)\) are holomorphic
and converge uniformly, for \(C_d\) because \(R_d(1/X)\) is bounded away from
zero there. This proves~(a) and~(b).
\end{proof}

\subsection{Exact eigenvalues at rational orders}\label{o:su:rational}

At a rational critical order some eigenvalues of \(\mathcal T_d\) are exact
powers of \(q_d\). They come from coordinate changes of the fixed point, as at
the quadratic order, where the functions \((I-\KK)y^{2j+1}\) of
Lemma~\ref{le:conj} have the eigenvalues \(Q^j\).

The positive-index coordinate eigenvalues \(q_d^{tj}\) also arise from the normalized coordinate tower of Borzenkov \cite[Appendix~A.2, Corollary~4]{BorzenkovGauge2026}. Passing to fixed scale restores the infinitesimal rescaling term. Proposition~\ref{o:pr:rational} realizes these modes on \(X_1\), identifies their eventual indices and proves their visibility in \(R_d\).

\begin{proposition}[Rational orders]\label{o:pr:rational}
Let \(d\in J_0\) be rational, write \(d=A/B\) in lowest terms, and put
\[
 t=\min\{k\in2\mathbb N_{>0}:k/d\in\mathbb N\}=\operatorname{lcm}(2,A),\qquad h=t/d .
\]
\begin{enumerate}
\item[(a)] For every integer \(j\ge0\) the function
\(Y_j(y)=y^{tj+1}-d\,\varrho_d(y)h_d(y)^{hj+1}\) lies in \(X_1\), is nonzero,
and satisfies \(\mathcal T_dY_j=q_d^{tj}Y_j\).
\item[(b)] For all large \(j\), \(\lambda_{tj+1}=q_d^{tj}\), and \(R_d\) has a
simple pole at \(q_d^{-tj}\).
\end{enumerate}
\end{proposition}

At \(d=2\), \(t=2\), \(h=1\), and \(Y_j=(I-\KK)y^{2j+1}\) is the function of
Lemma~\ref{le:conj}.

\begin{proof}
(a) The integer \(t\) is the least even multiple of \(A\), since
\(k/d=kB/A\) is an integer exactly when \(A\mid k\). Put \(l=tj\) and
\(H=hj\), so \(l=dH\). Both \(y^{l+1}\) and \(h_d^{H+1}\) are integral powers
of functions holomorphic on \(|y|\le19/10\), and \(\varrho_d=1/h_d'\) is
holomorphic there, so \(Y_j\in X_1\). Also
\(Y_j(0)=-d\varrho_d(0)h_d(0)^{H+1}\ne0\), since \(h_d(0)\) is the zero of
\(f_d\), which is positive. On the slit disk,
\(u_d^{d-1}u_d^{l+1}=h_d^{(d+l)/d}=h_d^{H+1}\) with principal powers, so
\(\KK_d(y^{l+1})=d\varrho_dh_d^{H+1}\) and
\[
 (I+\KK_d)Y_j=y^{l+1}-d\,\KK_d\bigl(\varrho_dh_d^{H+1}\bigr).
\]
For \(|w|<1\) the equation \eqref{o:eq:FE} at \(y=w/q_d\) reads
\(h_d(u_d(w))=Q_dh_d(w/q_d)\), and \eqref{o:eq:source} reads
\(d\,u_d(w)^{d-1}\varrho_d(w)\,Q_d\varrho_d(u_d(w))=q_d\varrho_d(w/q_d)\).
Both hold as germs, and both sides are holomorphic on
\(|w|<\min(1,19a_d/10)\), so they hold there. Multiplying them gives
\[
 \KK_d\bigl(\varrho_dh_d^{H+1}\bigr)(w)=q_dQ_d^H\varrho_d(w/q_d)h_d(w/q_d)^{H+1}\qquad(|w|<\min(1,19a_d/10)).
\]
For \(|y|\le M\) the point \(w=q_dy\) lies in this disk, and
\[
 \mathcal T_dY_j(y)=q_d^{-1}\bigl[(I+\KK_d)Y_j\bigr](q_dy)=q_d^ly^{l+1}-dQ_d^H\varrho_d(y)h_d(y)^{H+1}.
\]
Since \(Q_d^H=a_d^{dH}=a_d^l\) and \(l\) is even, \(Q_d^H=q_d^l\), and
\(\mathcal T_dY_j=q_d^lY_j\).

(b) By Proposition~\ref{o:pr:census}, the eigenvalue \(q_d^{tj}\) gives a
simple pole of \(R_d\) at \(q_d^{-tj}\). For large \(j\) the eigenvalue lies in
the annulus of Proposition~\ref{o:pr:band}(c) with \(m=tj+1\), at
\(\zeta=1\), and the only eigenvalue there is \(\lambda_m\). So
\(\lambda_{tj+1}=q_d^{tj}\).
\end{proof}

By Proposition~\ref{o:pr:census}(b) and Proposition~\ref{o:pr:circles}(b), the
pole \(q_d^{-tj}\) is the \((tj+2)\)-th pole of \(R_d\) in order of increasing
modulus, for all large \(j\). For \(d=(2B+1)/B\) with \(B\) large, which lies in
\(J_0\), the numerator is odd and \(t=4B+2\).

\subsection{The count of poles and the visibility of the spectrum}\label{o:su:deficit}

Proposition~\ref{o:pr:census} fixes the count of poles on \(J_0\). On the
larger interval \(J_2\) the exterior count of Proposition~\ref{o:pr:exterior}
still holds, and it identifies the count of poles with the visibility of the
spectrum.

\begin{proposition}[Visibility deficit]\label{o:pr:deficit}
Let \(d\in J_2\) and \(m\ge\max(m_2,m_3)\). For each eigenvalue \(\lambda\) of
\(\mathcal T_d\) of modulus greater than \(\tfrac65a_d^{m-1}\) let
\(b_\lambda\) be its algebraic multiplicity and \(o_\lambda\) the order of the
pole of \(R_d\) at \(1/\lambda\), with \(o_\lambda=0\) if there is none. Then
\(o_\lambda\le b_\lambda\), and
\[
 c_d=\sum_\lambda(b_\lambda-o_\lambda)\ge0
\]
does not depend on \(m\). Moreover \(P_d(m)=m-c_d\), and \(c_d=0\) for
\(d\in J_0\).
\end{proposition}

\begin{proof}
On the generalized eigenspace of \(\lambda\) the operator is \(\lambda I+N\)
with \(N^{b_\lambda}=0\), and there
\[
 (I-z\mathcal T_d)^{-1}=\sum_{s=0}^{b_\lambda-1}\frac{z^sN^s}{(1-z\lambda)^{s+1}} .
\]
The complementary part of the resolvent is holomorphic near \(1/\lambda\). So
\(o_\lambda\le b_\lambda\), with equality exactly when
\(\EE_dN^{b_\lambda-1}\Pi_\lambda\varrho_d\ne0\) for the Riesz projection
\(\Pi_\lambda\), as in Lemma~\ref{le:principal}. Every pole inside
\(\Gamma_{d,m}\) is of this form, so \(P_d(m)=\sum_\lambda o_\lambda\), while
\(\sum_\lambda b_\lambda=m\) by Proposition~\ref{o:pr:exterior}. Hence
\(c_d=m-P_d(m)\), which does not depend on \(m\ge m_2\) by
Proposition~\ref{o:pr:circles}(b). On \(J_0\), \(P_d(m)=m\) by
Proposition~\ref{o:pr:census}(b).
\end{proof}

So \(P_d(m)\le m\) on \(J_2\), with equality exactly when every exterior
eigenvalue is visible with full order. The exterior rank alone does not decide
this, nor does it combined with the winding number of \(zR_d\).

\begin{remark}\label{o:re:twomode}
Let \(\mathcal T=\operatorname{diag}(1,1/2)\) on \(\C^2\), with input \((1,1)\)
and observation \((1,u)\), where \(u\) is a real parameter. The scalar
response is \(R(z)=(1+u)^{-1}\bigl(1/(1-z)+u/(1-z/2)\bigr)\), normalized by
\(R(0)=1\). In this remark \(\mathcal T\), \(R\) and \(u\) are local to the
example. The numerator of \(R\) is a multiple of \(1+u-(1/2+u)z\). For
\(0<|u|\le1/16\) the zero \((1+u)/(1/2+u)\) lies inside the circle \(|z|=3\)
and differs from both poles, while at \(u=0\) the pole at \(2\) disappears.
The exterior rank on \(|z|=3\) is two for all \(u\), and \(zR\) has winding
number zero there for all \(|u|\le1/16\). So the visibility deficit can jump
from \(0\) to \(1\) while the rank and the winding stay fixed. Any extension
of Proposition~\ref{o:pr:census} to all critical orders must therefore control
the visibility of the finite head directly, and not only the counts.
\end{remark}

\subsection{Proof of Theorem~\ref{th:orders}}

Lemma~\ref{o:le:fixed} gives the fixed points on \(J\supset J_1\), with
\(g_2=g\) and \(f_d\to f\). Lemma~\ref{o:le:conj} writes \(T_d\) in the
inverse coordinate as \(\mathcal T_d\), and by Lemma~\ref{o:le:slit}
the operator \(\mathcal T_d\) is compact on \(X_1\), and \(R_d\) is meromorphic
and equals \(\EE_d(I-z\mathcal T_d)^{-1}\varrho_d\). Part~(a) is
Proposition~\ref{o:pr:band}(c), with the constant of Lemma~\ref{o:le:slit}.
Part~(b) is Proposition~\ref{o:pr:census}, and part~(c) is
Proposition~\ref{o:pr:rational}.
\qed

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}